\documentclass[10pt,reqno,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage[margin=1in]{geometry}
\usepackage{amssymb,mathtools,enumitem}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\allowdisplaybreaks[2]

\newcommand{\R}{\mathbf R}
\newcommand{\C}{\mathbf C}
\newcommand{\N}{\mathbf N}
\newcommand{\E}{\mathbb E}
\newcommand{\cD}{\mathcal D}
\newcommand{\ud}{\,\mathrm d}
\newcommand{\one}{\mathbf 1}
\DeclarePairedDelimiter{\abs}{\lvert}{\rvert}
\DeclarePairedDelimiter{\Norm}{\lVert}{\rVert}
\DeclarePairedDelimiter{\pair}{\langle}{\rangle}
\def\avint{\mathop{\mathchoice
  {\,\rlap{\raise.15em\hbox{$\scriptstyle-$}}\!\!\int}%
  {\rlap{\hbox{$\scriptscriptstyle-$}}\!\int}%
  {\rlap{\hbox{$\scriptscriptstyle-$}}\!\int}%
  {\rlap{\hbox{$\scriptscriptstyle-$}}\!\int}}\nolimits}
\DeclareMathOperator{\supp}{supp}
\title[Multilinear extrapolation of compactness]{Multilinear extrapolation of compactness for matrix weights and directional Banach function spaces}
\author{Spyridon Kakaroumpas}
\address{Institut f\"ur Mathematik, Julius-Maximilians-Universit\"at W\"urzburg, Emil-Fischer-Str. 41, 97074 W\"urzburg, Germany}
\email{spyridon.kakaroumpas@uni-wuerzburg.de}
\author{Stefanos Lappas}
\address{Mathematisches Institut, Rheinische Friedrich-Wilhelms-Universit\"at Bonn, Endenicher Allee 60, 53115 Bonn, Germany}
\email{lappas@math.uni-bonn.de; vlappas@hotmail.com}

\begin{document}
\begin{abstract}
Hyt\"onen and the second author proved the following: if a linear operator satisfies weighted bounds for scalar weights and is compact on one weighted Lebesgue space, then it is compact on all of them. We prove a multilinear version of this theorem for matrix weights. Let a multilinear operator on scalar functions be bounded for all tuples of scalar weights in a multilinear Muckenhoupt class and compact for one of them. Then its extension to vector valued functions is compact between matrix weighted Lebesgue spaces, for all tuples of matrix weights in the corresponding class, and, more generally, between directional Banach function spaces that satisfy a maximal condition. We show that this condition is necessary, and that compactness on one tuple of such spaces implies compactness on all of them. Limited ranges, off-diagonal estimates and quasi-Banach target spaces are included. One step is of independent interest: for multilinear operators, bounds for all tuples of scalar weights in such a class imply sparse domination and bounds for all tuples of matrix weights in the corresponding class. For linear operators in the full range, and with bounds that depend only on the weight constant, this was observed by Laukkarinen and Lorist and it will be part of a work in preparation by Laukkarinen, Lorist, Pott and Rule. We apply the results to iterated commutators, with functions in $\operatorname{CMO}$, of multilinear singular integrals, also with rough kernels, and of multilinear fractional integrals. Finally we show that in the full range the conditions on the weights and on the spaces are also necessary for commutators: they hold if the commutators of one non-degenerate Calder\'on--Zygmund operator with all functions in $\operatorname{CMO}$ are compact.
\end{abstract}

\maketitle

\tableofcontents

\section{Introduction}
\subsection{Background}
Let $T$ be a linear operator that is bounded on $L^{p_1}_w$ for one exponent $p_1\in(1,\infty)$ and all weights $w\in A_{p_1}$. By Rubio de Francia's theorem \cite{RdF} it is then bounded on $L^p_w$ for all $p\in(1,\infty)$ and $w\in A_p$. Suppose that $T$ is compact on one of these spaces. Is it compact on all of them? Hyt\"onen and the second author \cite{HL} gave a positive answer. In many cases compactness is known without weights, for instance for commutators of singular integrals with functions in $\operatorname{CMO}$, the closure of $C_c^\infty(\R^d)$ in $\operatorname{BMO}(\R^d)$, by a theorem of Uchiyama \cite{Uch}, and then only weighted bounds are needed. Limited ranges and off-diagonal estimates are also considered in \cite{HL}, and bilinear operators in \cite{HL2}; for linear operators and two different scalar weights see \cite{LWY}.

For scalar functions there are now results of this kind for many spaces: for weighted Morrey spaces \cite{Lap}, weighted variable Lebesgue spaces \cite{KL1,KL2}, mixed-norm Lebesgue spaces \cite{CPT,CDLSY}, and, for multilinear operators, also for quasi-Banach target spaces \cite{COY}. For a general Banach function space $X$ Lorist and Nieraeth \cite{LN} assume that the Hardy--Littlewood maximal operator is bounded on $X$ and on its associate space, and that $X$ satisfies conditions of convexity and concavity. Cao \cite{Cao} did not need the latter conditions. There $m$ spaces are considered at the same time, and an estimate in $L^1$ for a multilinear maximal operator is assumed, which acts on the $m$-th roots of functions in these spaces and on functions in the associate space (K\"othe dual) of $\{f:\abs f^m\in X\}$, where $X$ is their product. The theorem on boundedness there contains a proof of \cite[Conjecture 6.5]{NieQ}. For the essential norm on rearrangement invariant spaces see Mar\'{\i}n \cite{Mar}.

In this paper the weights are matrix valued, as in the theory that goes back to \cite{NT,Vol}. For them it is mainly the \emph{boundedness} that has been studied: see \cite{BCU} for the linear extrapolation theorem, \cite{Nie} for \emph{directional Banach function spaces}, in which the norm of a vector valued function $f$ need not be a function of $\abs f$, and \cite{KLN} for the tuples of matrix weights from \cite{KN}, where also the history of the subject is described. The \emph{compactness} of operators is known only in special cases. Criteria for relatively compact sets are given in \cite{LYZ} for matrix weighted Lebesgue spaces, in \cite{WaGX} for variable exponents and in \cite{BaX} for Bourgain--Morrey spaces. Commutators of singular integrals are treated by Laukkarinen and Sinko \cite{LS} and by Li, Liang, Shen and Wick \cite{LLSW}.

We extrapolate compactness to matrix weights and to directional Banach function spaces, for multilinear operators. As far as we know, this is new even for linear operators and the spaces $L^p_W$. In \cite{KLN} bounds for all matrix weights in a class are assumed. Here we assume them only for scalar weights, and the proofs of our main results do not depend on the results there; only Theorem \ref{thmchar}(b) and the results in Section \ref{sec:char} on which it is based or which extend it use them. We have three main results; the precise statements follow in Sections \ref{sec:main} and \ref{sec:introchar}.

\begin{enumerate}[label=(\arabic*)]
\item \emph{Extrapolation.} Let a multilinear operator on scalar functions be bounded for all scalar weights in a multilinear Muckenhoupt class, and compact for one of them. Then its extension to vector valued functions is compact on all tuples of directional Banach function spaces that satisfy a maximal condition. Instead of compactness for one weight it is enough to assume it on one tuple of such spaces. If the compactness is not assumed, then the extension is bounded (Theorems \ref{thmA} and \ref{thmone}).
\item \emph{Scalar and matrix weights.} Bounds for all scalar weights in a class imply estimates by sums over sparse families of cubes, with slightly larger exponents (for a power of the operator if the target exponent is at most $1$), and bounds for matrix weights, with control of the operator norms (Theorem \ref{thmS}).
\item \emph{Necessity.} The maximal condition on the spaces is necessary for the extrapolation of compactness and of boundedness (Theorem \ref{thmnec}). In the full range this can already be seen from the commutators of one Calder\'on--Zygmund operator with functions in $\operatorname{CMO}$ (Theorem \ref{thmchar}).
\end{enumerate}
Further results on off-diagonal estimates and commutators are stated in Section \ref{sec:furthermain}.

There are two main difficulties. The proofs in \cite{HL,HL2} rest on the interpolation of compactness between weighted spaces, and one has to know that a weighted space can be written as an interpolation space between two weighted spaces, one of which is a space where compactness is known. The construction of the weight of the other space uses the self-improvement properties of scalar $A_p$ weights. Bownik \cite[Theorem 4.2]{Bow} showed that matrix $A_p$ weights do not have these properties in general. Therefore we use a different approach. The second difficulty is that compactness is assumed only for one weight or on one tuple of spaces, while the functions in a directional space belong to weighted Lebesgue spaces whose weights depend on the functions. So we need estimates that are uniform for all weights with a bounded constant, both for the oscillations of $T(\vec f)$ on small cubes and for the truncations $\one_AT$ of $T$, where $A$ is a set of small measure or the complement of a large ball, and this is one reason for the control of the operator norms in (2).

\subsection{Weights and extensions of operators}
We work on $\R^d$ with $m\ge1$ variables and use the notation of \cite{KN}. A matrix weight $W$ of size $n$ is a measurable function on $\R^d$ whose values are a.e.\ positive definite $n\times n$ matrices, and $\Norm f_{L^p_W}:=\Norm{Wf}_{L^p}$ for $f:\R^d\to\C^n$ and $0<p\le\infty$. So all weights act as multipliers. We fix sizes $n_1,\dots,n_m\ge1$. For a tuple $\vec W=(W_1,\dots,W_m)$ of matrix weights of these sizes and for $\vec p=(p_1,\dots,p_m)$ let
\[
 \mathbf W:=W_1\otimes\dots\otimes W_m,\qquad L^{\vec p}_{\vec W}:=L^{p_1}_{W_1}\times\dots\times L^{p_m}_{W_m},\qquad\frac1p:=\sum_j\frac1{p_j} .
\]
If there are no weights, we write $L^{\vec p}$, and for scalar weights $\vec w=(w_1,\dots,w_m)$ we put $w:=\prod_jw_j$. The range of the exponents is described by numbers
\begin{equation}\label{introlim}
 r_j\in[1,\infty)\quad(1\le j\le m),\qquad s\in(\tfrac1m,\infty],\qquad\sum_j\frac1{r_j}>\frac1s,
\end{equation}
where $\vec r=(1,\dots,1)$, $s=\infty$ is the full range. For $\vec p\ge\vec r$ (that is, $p_j\ge r_j$ for all $j$) and $p\le s$ the class $A_{\vec p,(\vec r,s)}$ consists of all $\vec W$ for which
\begin{equation}\label{introclass}
 [\vec W]_{\vec p,(\vec r,s)}:=\sup_Q\Big(\avint_Q\prod_{j=1}^m\Big(\avint_Q\Norm{W_j(x)W_j(y)^{-1}}^{t_j}\ud y\Big)^{q/t_j}\ud x\Big)^{1/q},\qquad\frac1{t_j}:=\frac1{r_j}-\frac1{p_j},\quad\frac1q:=\frac1p-\frac1s,
\end{equation}
is finite. The supremum is over all cubes, $\Norm\cdot$ is the operator norm, and averages with exponent $\infty$ are essential suprema. In the full range we write $A_{\vec p}$; for scalar weights this is the class of \cite{LOPTT} (with a different normalisation), and for limited ranges see \cite{LMO,Nie1}. For matrix weights this is the constant in \cite[Definition 4.2]{KN}, which is denoted by $[\vec W]_{\vec p,(\vec r,s),\mathrm{op}}$ there. As in \cite{KN} we also use \eqref{introclass} for negative $s$; then $p<s$ and $p\le s$ mean that $\frac1p>\frac1s$ and $\frac1p\ge\frac1s$. For $m\ge2$ the individual $W_j$ need not belong to $A_{p_j}$.

If $T$ is an $m$-linear operator on scalar functions, then $\widetilde T$ denotes its extension to vector valued functions from \cite{KN}, which has values in $\bigotimes_j\C^{n_j}$ and is determined by
\[
 \widetilde T(h_1v_1,\dots,h_mv_m)=T(h_1,\dots,h_m)\,v_1\otimes\dots\otimes v_m\qquad(h_j\text{ scalar},\ v_j\in\C^{n_j}).
\]
For $m=1$ the operator acts on every component. This extension is the natural one here: applying the bounds to constant matrix weights, one sees that an $m$-linear operator from vector valued functions to functions with values in $\bigotimes_j\C^{n_j}$, whose norm is controlled by the constant of the weights alone, must be of this form. An $m$-linear operator is \emph{compact} if it maps products of bounded sets to relatively compact sets.

\subsection{Main results}\label{sec:main}
Let $\mathbf X_1,\dots,\mathbf X_m$ be directional Banach function spaces \cite{Nie}, where the functions in $\mathbf X_j$ have values in $\C^{n_j}$, and let $\vec{\mathbf X}:=\mathbf X_1\times\dots\times\mathbf X_m$. The definition, and a property that we always assume, are stated in Section \ref{sec:dirdef}. The K\"othe dual $\mathbf X_j'$ consists of all measurable $g$ for which $\Norm g_{\mathbf X_j'}:=\sup\{\int_{\R^d}\abs{\pair{f,g}}:\Norm f_{\mathbf X_j}\le1\}$ is finite. The Fatou property, that is, $\mathbf X_j''=\mathbf X_j$ with equal norms, is not assumed. Two notions from \cite[Section 1.4]{KLN} are needed: the maximal condition, here in a slightly different form, and the target space.

For $\rho_j\in[1,\infty)$, $\zeta\in(\frac1m,\infty]$, measurable functions $f_j,g_j:\R^d\to\C^{n_j}$ and a cube $Q$ put
\begin{equation}\label{intromax}
 A_Q^{\vec\rho,\zeta}(\vec f,\vec g):=\Big(\avint_Q\prod_{j=1}^m\Big(\avint_Q\abs{\pair{f_j(y),g_j(x)}}^{\rho_j}\ud y\Big)^{\frac\tau{m\rho_j}}\ud x\Big)^{1/\tau}\quad\text{with}\quad\frac1\tau:=1-\frac1{m\zeta},
\end{equation}
and let $M_{\vec\rho,\zeta}(\vec f,\vec g)(z)$ be the supremum of these numbers over all cubes $Q$ that contain $z$; in the products we put $0\cdot\infty:=0$.

\begin{definition}\label{def:max}
Let $\vec r$ and $s$ be as in \eqref{introlim}. The spaces $\mathbf X_1,\dots,\mathbf X_m$ satisfy the \emph{maximal condition} for $\vec r$ and $s$ if there are $\rho_j\in(r_j,\infty)$, $\zeta\in(\frac1m,s)$ and $C_M$ such that
\begin{equation}\label{introJM}
 \int_{\R^d}M_{\vec\rho,\zeta}(\vec f,\vec g)\le C_M\prod_{j=1}^m\Norm{f_j}_{\mathbf X_j}^{1/m}\Norm{g_j}_{\mathbf X_j'}^{1/m}\qquad\text{for all }f_j\in\mathbf X_j,\ g_j\in\mathbf X_j' .
\end{equation}
\end{definition}

The numbers $A_Q^{\vec\rho,\zeta}(\vec f,\vec g)$ increase if $\rho_j$ increases or $\zeta$ decreases, so $\rho_j$ and $\zeta$ can be taken arbitrarily close to $r_j$ and $s$. The usual spaces have this property. Let $\vec p>\vec r$ with $p<s$ and $\vec W\in A_{\vec p,(\vec r,s)}$. Then the spaces $L^{p_1}_{W_1},\dots,L^{p_m}_{W_m}$ satisfy the maximal condition, and if $p_j<\infty$ for all $j$, the same is true for the matrix weighted Lorentz spaces with these exponents (Proposition \ref{prop:Leb}). For scalar functions in the full range it is sufficient that, for some $\rho>1$, the operator $f\mapsto(M\abs f^\rho)^{1/\rho}$ is bounded on every $\mathbf X_j$ and on every $\mathbf X_j'$; here $M$ is the Hardy--Littlewood maximal operator. This includes variable Lebesgue spaces if the exponents are bounded away from $1$ and $\infty$ and log-H\"older continuous, locally and at infinity, see Section \ref{sec:maxcond}.

\begin{remark}\label{rem:KLN}
In \cite{KLN} the condition \eqref{introJM} is required for $\rho_j=r_j$ and $\zeta=s$. This is formally weaker, but by \cite[Proposition 11.6]{KLN} the two conditions are equivalent. (This also follows from \cite[Theorem 1.5]{KLN}, Proposition \ref{infexp}(i) and Theorems \ref{thmS}(b) and \ref{thmnec} below.) So the other spaces for which the condition is verified in \cite[Theorem 1.8 and Proposition 11.13]{KLN}, for instance variable Lebesgue spaces and some Morrey spaces with matrix weights, also satisfy the maximal condition. For scalar functions a condition of this type is due to Cao \cite{Cao}. For $s>1$ and spaces with the Fatou property his condition implies the maximal condition, by \cite[Theorem 1.1]{Cao}, Proposition \ref{infexp}(i) and Theorem \ref{thmnec}. Except for the proofs of Theorems \ref{thm:charo} and \ref{thm:charH}, these facts are not used in the proofs.
\end{remark}

The \emph{target space} $\mathbf X$ for $\mathbf X_1,\dots,\mathbf X_m$ is the space of all measurable functions $h:\R^d\to\bigotimes_j\C^{n_j}$ with finite quasi-norm
\begin{equation}\label{introtarget}
 \Norm h_{\mathbf X}:=\sup_{\Norm{g_1}_{\mathbf X_1'}\le1,\dots,\Norm{g_m}_{\mathbf X_m'}\le1}\Big(\int_{\R^d}\abs{\pair{h,g_1\otimes\dots\otimes g_m}}^{1/m}\Big)^m .
\end{equation}
It is complete, and if $\mathbf X_j=L^{p_j}_{W_j}$ with $p<\infty$, then $\mathbf X=L^p_{\mathbf W}$ with equivalent quasi-norms, see Lemma \ref{Xtensor}. If $m=1$, then $\mathbf X=\mathbf X_1''$.

\begin{theorem}\label{thmA}
Let \eqref{introlim} hold, and let $\mathbf X_1,\dots,\mathbf X_m$ be directional Banach function spaces that satisfy the maximal condition. Let $T$ be an $m$-linear operator on scalar functions. We consider the following two assumptions.
\begin{enumerate}[label=(\arabic*)]
\item For some $\vec p$ with $r_j\le p_j\le\infty$ and $p\le s$, $T$ is bounded from $L^{\vec p}_{\vec w}$ to $L^p_w$ for all scalar $\vec w\in A_{\vec p,(\vec r,s)}$.
\item For some $\vec p_0$ with $r_j\le p_{0,j}\le\infty$ and $p_0\le s$, $\widetilde T$ is compact from $L^{\vec p_0}_{\vec V}$ to $L^{p_0}_{\mathbf V}$ for one tuple of matrix weights $\vec V\in A_{\vec p_0,(\vec r,s)}$ of arbitrary sizes, for instance for $\vec V=(1,\dots,1)$.
\end{enumerate}
Then the following holds.
\begin{enumerate}[label=(\alph*)]
\item If $T$ satisfies \textup{(1)}, then $\widetilde T:\vec{\mathbf X}\to\mathbf X$ is bounded.
\item If $T$ satisfies \textup{(1)} and \textup{(2)}, then $\widetilde T:\vec{\mathbf X}\to\mathbf X$ is compact.
\end{enumerate}
\end{theorem}

Let $L^\infty_c$ be the space of bounded functions with compact support. The operator $\widetilde T$ is defined for all $f_j\in\mathbf X_j$, although $L^\infty_c$ need not be dense in $\mathbf X_j$, see Section \ref{sec:ext}. In (1) the bounds need not be uniform in the constant of the weights. If some of the exponents in (1) or (2) are infinite, then it is enough to consider functions in $L^\infty_c$ there. The sizes of the weights in (2) need not be the sizes $n_1,\dots,n_m$ of the spaces in the conclusion. In particular, if all weights in (2) have size $1$, then $\widetilde T=T$. So it is enough that $T$ is compact from $L^{\vec p_0}$ to $L^{p_0}$ for scalar functions and without weights, and this is the case in most of our applications.

In the assumption (2) of Theorem \ref{thmA} the operator is compact on a weighted Lebesgue space. It is also sufficient to know the compactness on one tuple of directional spaces, for instance on a Lorentz or variable Lebesgue space.

\begin{theorem}\label{thmone}
Let \eqref{introlim} hold, and let $T$ be an $m$-linear operator on scalar functions that satisfies the assumption \textup{(1)} in Theorem \ref{thmA}. Let $\mathbf Z_1,\dots,\mathbf Z_m$ be directional Banach function spaces over $\C^{k_1},\dots,\C^{k_m}$ that satisfy the maximal condition, with the target space $\mathbf Z$. If $\widetilde T:\mathbf Z_1\times\dots\times\mathbf Z_m\to\mathbf Z$ is compact, then $\widetilde T:\vec{\mathbf X}\to\mathbf X$ is compact for all directional Banach function spaces $\mathbf X_1,\dots,\mathbf X_m$ of arbitrary sizes that satisfy the maximal condition.
\end{theorem}

So if $T$ satisfies the assumption (1) in Theorem \ref{thmA}, then $\widetilde T$ is compact either on all tuples of spaces with the maximal condition or on none of them. The norm of $\mathbf Z$ need not be absolutely continuous; for example, $\mathbf Z_1$ can be a weak $L^p$ space. As far as we know, Theorem \ref{thmone} is new also for scalar functions and $m=1$: in \cite{HL,LN,Cao} compactness is assumed on a weighted Lebesgue space. Within one scale of spaces there are theorems of this type in \cite{Lap} for weighted Morrey spaces and in \cite{KL1,KL2} for weighted variable Lebesgue spaces, where the bounds are also assumed on these spaces.

The step from scalar to matrix weights, on which Theorems \ref{thmA} and \ref{thmone} are based, is of independent interest. Fix $\eta\in(0,1)$. A family $\mathcal S$ of cubes is \emph{sparse} if every $Q\in\mathcal S$ contains a measurable set $E_Q$ with $\abs{E_Q}\ge\eta\abs Q$ and these sets are pairwise disjoint. For an $m$-linear operator $T$ on scalar functions, exponents as in the following theorem and $t\ge1$ let $N_T(t)$ be the supremum of the norms of $T:L^{\vec p}_{\vec w}\to L^p_w$ over all scalar $\vec w$ with $[\vec w]_{\vec p,(\vec r,s)}\le t$.

\begin{theorem}\label{thmS}
Let \eqref{introlim} hold, let $\vec p>\vec r$ with $p_j<\infty$ for all $j$ and $p<s$, and let $T$ be an $m$-linear operator on scalar functions that is bounded from $L^{\vec p}_{\vec w}$ to $L^p_w$ for all scalar $\vec w\in A_{\vec p,(\vec r,s)}$. Then $N_T(t)<\infty$ for all $t$, and the following holds.
\begin{enumerate}[label=(\alph*)]
\item Let $0<\theta<p$. For all $\rho_j>r_j$ and $\rho_{m+1}>(s/\theta)'$ there is $C$, depending only on $d$, $m$, $\eta$, $\theta$, the exponents and the $\rho_j$, such that for all $f_j,g\in L^\infty_c$
\[
 \int_{\R^d}\abs{T(f_1,\dots,f_m)}^\theta\abs g\le C\,N_T(C)^\theta\,\sup_{\mathcal S}\sum_{Q\in\mathcal S}\abs Q\prod_{j=1}^m\Big(\avint_Q\abs{f_j}^{\rho_j}\Big)^{\theta/\rho_j}\Big(\avint_Q\abs g^{\rho_{m+1}}\Big)^{1/\rho_{m+1}},
\]
where the supremum is over all sparse families.
\item For every tuple of matrix weights $\vec W\in A_{\vec p,(\vec r,s)}$ there are $C_1,C_2$, depending only on $d$, $m$, $n_j$, the exponents and $[\vec W]_{\vec p,(\vec r,s)}$, such that
\[
 \Norm{\widetilde T}_{L^{\vec p}_{\vec W}\to L^p_{\mathbf W}}\le C_1\,N_T(C_2).
\]
\end{enumerate}
\end{theorem}

For $p>1$ we can take $\theta=1$ in (a), and this is the usual domination by sparse forms, with $\rho_{m+1}>s'$. Since $p>\frac1m$, the choice $\theta=\frac1m$ is always possible. In general the exponents $\rho_j$ and $\rho_{m+1}$ in (a) cannot be replaced by $r_j$ and $s'$, already for $\theta=m=1$ in the full range, see Proposition \ref{prop:log}. For the proof of compactness it is essential that $C_1,C_2$ in (b) do not depend on $T$.

The next theorem shows that the maximal condition in Theorem \ref{thmA} is also necessary, for every choice of $\vec r$ and $s$ in \eqref{introlim}.

\begin{theorem}\label{thmnec}
For $\vec r$, $s$ as in \eqref{introlim} and directional Banach function spaces $\mathbf X_1,\dots,\mathbf X_m$ the following three statements are equivalent.
\begin{enumerate}[label=(\alph*)]
\item The maximal condition holds for $\mathbf X_1,\dots,\mathbf X_m$.
\item For every $m$-linear operator $T$ that satisfies the assumption \textup{(1)} in Theorem \ref{thmA} there is $C$ with $\Norm{\widetilde T(\vec f)}_{\mathbf X}\le C\prod_j\Norm{f_j}_{\mathbf X_j}$ for all $f_j\in\mathbf X_j\cap L^\infty_c$.
\item For every $m$-linear operator $T$ that satisfies the assumptions \textup{(1)} and \textup{(2)} in Theorem \ref{thmA} the set of all $\widetilde T(\vec f)$ with $f_j\in\mathbf X_j\cap L^\infty_c$ and $\Norm{f_j}_{\mathbf X_j}\le1$ is relatively compact in $\mathbf X$.
\end{enumerate}
\end{theorem}

In the full range several results of this type are known, where (a) is replaced by the formally weaker condition with $\rho_j=1$ and $\zeta=\infty$: see \cite[Theorem 1.2]{NieM} for $m=1$ and scalar functions, where the main step is due to Rutsky \cite{Rut}, \cite[Theorem 1.4]{Cao} for all $m$ and scalar functions, and \cite[Theorems 1.6 and 1.7]{KLN} for directional spaces, where families of functions and single singular integrals are considered.

\subsection{Comments on the main results}\label{sec:comments}
\emph{Theorem \ref{thmA}.} The spaces need not be separable, and no convexity or concavity is required. For $n_1=\dots=n_m=1$, $s>1$ and spaces with the Fatou property (b) is due to Cao \cite[Theorem 1.3]{Cao}, where $p<\infty$ is assumed in (1), and (a) is contained in \cite[Theorem 1.1]{Cao} if the bounds in (1) are uniform in the constant of the weights. For $m=1$ and scalar functions Theorem \ref{thmA}(b) contains \cite[Theorems 1.3 and 2.4]{HL} (with $r_1=\lambda$, $s=\infty$ and $r_1=p_-$, $s=p_+$, respectively), and \cite[Theorem 4.1]{LN} without the assumptions of convexity and concavity made there (see Remark \ref{rem:KLN}); for limited ranges see \cite[Theorem 5.1]{LN}. New in Theorem \ref{thmA}(b) are vector valued functions, directional spaces and matrix weights, the case $s\le1$, the case $p=\infty$ in (1), and spaces without the Fatou property. For families of functions, and under estimates that are assumed for all matrix weights in the class, the extrapolation of boundedness to directional spaces is proved in \cite[Theorem 1.5]{KLN}. In (a) the bounds are assumed only for scalar weights and need not be uniform. For $m$-linear Calder\'on--Zygmund operators (a) is also contained in \cite[Theorem 1.16]{KLN}.

\emph{The restriction $r_j\ge1$.} The class $A_{\vec p,(\vec r,s)}$ is also defined for $r_j<1$, and for boundedness there are extrapolation theorems in this range, see \cite{Nie1}. For compactness the restriction is natural: if $r_i<1$ for some $i$ and the bounds in (1) depend only on the constant of the weights, then only the operator $T=0$ satisfies (1) and (2) in Theorem \ref{thmA}, see Proposition \ref{prop:rone}.

\emph{Theorem \ref{thmS}.} Let $m=1$, and consider the full range and bounds that depend only on the constant of the scalar weights. In this case Laukkarinen and Lorist \cite[Section 1]{LL} observe (a) for $\theta=1$, and they also announce that it will be dealt with (b) in work \cite{LLSR} that is in preparation. There (b) follows from (a), from their theorem that domination by sparse forms implies domination by convex body sparse forms, which was a conjecture from \cite{NPTV}, and from known bounds with matrix weights for convex body sparse forms. Further results in this direction, also for limited ranges, are announced there. For $m\ge2$ the step from sparse forms to convex body sparse forms is contained in \cite{KL3}; we are not aware of a reference for Theorem \ref{thmS} in this case. Our proof of (b) uses ideas from \cite{LL}, but no convex bodies and no bilinear forms: we decompose the function $\widetilde T(\vec f)$ itself along a sparse family, and we use duality only to add up the terms if the target exponent is larger than $1$. In this way we also obtain target exponents $p\le1$, where duality is not available, and estimates from $L^{\vec p}_{\vec W}$ to $L^{p^*}_{\mathbf W}$ without any relation between $p^*$ and the $p_j$, see Theorem \ref{T1}. These are needed for the off-diagonal theorems in Section \ref{sec:off}.

\subsection{Further results}\label{sec:furthermain}
The theorems in this subsection are proved in Sections \ref{secjoint} and \ref{sec:app}.
\subsubsection{Equivalent properties of a single operator}
For a single operator, Theorems \ref{thmA} and \ref{thmS} give the following equivalences.

\begin{theorem}\label{thmeq}
Let \eqref{introlim} hold, let $0<\theta<s$, and let $T$ be an $m$-linear operator on scalar functions that is defined on $L^\infty_c$. The following are equivalent, where all bounds are understood for functions $f_j\in L^\infty_c$ in the respective spaces.
\begin{enumerate}[label=(\alph*)]
\item $T$ is bounded from $L^{\vec p}_{\vec w}$ to $L^p_w$ for one $\vec p>\vec r$ with $p_j<\infty$ and $p<s$ and for all scalar $\vec w\in A_{\vec p,(\vec r,s)}$.
\item $\widetilde T$ is bounded from $L^{\vec p}_{\vec W}$ to $L^p_{\mathbf W}$ for all $\vec p>\vec r$ with $p<s$ and all matrix weights $\vec W\in A_{\vec p,(\vec r,s)}$ of all sizes.
\item $\widetilde T$ is bounded from $\vec{\mathbf X}$ to $\mathbf X$ for all $n_1,\dots,n_m\ge1$ and all directional Banach function spaces $\mathbf X_j$ over $\C^{n_j}$ that satisfy the maximal condition.
\item For all $\rho_j>r_j$ and $\rho_{m+1}>(s/\theta)'$ there is $C$ such that for all $f_j,g\in L^\infty_c$
\[
 \int_{\R^d}\abs{T(f_1,\dots,f_m)}^\theta\abs g\le C\,\sup_{\mathcal S}\sum_{Q\in\mathcal S}\abs Q\prod_{j=1}^m\Big(\avint_Q\abs{f_j}^{\rho_j}\Big)^{\theta/\rho_j}\Big(\avint_Q\abs g^{\rho_{m+1}}\Big)^{1/\rho_{m+1}},
\]
where the supremum is over all sparse families.
\end{enumerate}
\end{theorem}

In particular, if (d) holds for one $\theta\in(0,s)$, then it holds for all of them. For $s>1$ we can take $\theta=1$.

\subsubsection{Off-diagonal estimates}\label{sec:off}
Theorems \ref{thmA} and \ref{thmnec} have versions for operators that change the scale of the spaces, as fractional integrals do. Let
\begin{equation}\label{offlim}
 r_j\in[1,\infty)\quad(1\le j\le m),\qquad s\in(\tfrac1m,\infty],\qquad\alpha>-m,\qquad\sum_j\frac1{r_j}-\alpha>\frac1s,
\end{equation}
and let $\frac1{s_\alpha}:=\frac1s+\alpha$. For exponents $\vec p$ with
\begin{equation}\label{admC}
 r_j\le p_j\le\infty\quad(1\le j\le m),\qquad\frac1{p^*}:=\sum_j\frac1{p_j}-\alpha\ge\frac1s
\end{equation}
the class $A_{\vec p,(\vec r,s_\alpha)}$ consists of the tuples $\vec W$ for which
\begin{equation}\label{offclass}
 [\vec W]_{\vec p,(\vec r,s_\alpha)}=\sup_Q\Big(\avint_Q\prod_{j=1}^m\Big(\avint_Q\Norm{W_j(x)W_j(y)^{-1}}^{t_j}\ud y\Big)^{q/t_j}\ud x\Big)^{1/q},\qquad\frac1{t_j}=\frac1{r_j}-\frac1{p_j},\quad\frac1q=\frac1{p^*}-\frac1s,
\end{equation}
is finite. If $\alpha>0$, $r_j=1$ and $s=\infty$, then the scalar tuples in this class are the weights for multilinear fractional integrals in \cite{Moe}.

On the two sides we have directional Banach function spaces $\mathbf X_j$ and $\mathbf Y_j$ over $\C^{n_j}$, and we do not assume any relation between them. A typical choice is $\mathbf X_j=L^{p_j}_{V_j}$, $\mathbf Y_j=L^{p_j^*}_{V_j}$ with $\sum_j\frac1{p_j^*}=\frac1{p^*}$. Let $\mathbf Y$ be the target space \eqref{introtarget} that belongs to $\mathbf Y_1,\dots,\mathbf Y_m$. Let $\frac1{\sigma_+}:=\min(1,1+\frac\alpha m)$. The next theorem is the off-diagonal version of Theorems \ref{thmA} and \ref{thmnec}; the condition (c), an estimate for sums over sparse families, takes the place of the maximal condition.

\begin{theorem}\label{thmopt}
Let \eqref{offlim} hold, and let $\mathbf X_j,\mathbf Y_j$ be directional Banach function spaces over $\C^{n_j}$, $1\le j\le m$. For $m$-linear operators $T$ on scalar functions we consider the following two assumptions.
\begin{enumerate}[label=(\arabic*)]
\item For some $\vec p$ with \eqref{admC}, $T$ is bounded from $L^{\vec p}_{\vec w}$ to $L^{p^*}_w$ for all scalar $\vec w\in A_{\vec p,(\vec r,s_\alpha)}$.
\item For some $\vec p_0$ with \eqref{admC}, $\widetilde T$ is compact from $L^{\vec p_0}_{\vec V}$ to $L^{p_0^*}_{\mathbf V}$ for one tuple of matrix weights $\vec V\in A_{\vec p_0,(\vec r,s_\alpha)}$ of arbitrary sizes.
\end{enumerate}
The following are equivalent.
\begin{enumerate}[label=(\alph*)]
\item For every $T$ that satisfies \textup{(1)} there is $C$ with $\Norm{\widetilde T(\vec f)}_{\mathbf Y}\le C\prod_j\Norm{f_j}_{\mathbf X_j}$ for all $f_j\in\mathbf X_j\cap L^\infty_c$.
\item For every $T$ that satisfies \textup{(1)} and \textup{(2)} the set of all $\widetilde T(\vec f)$ with $f_j\in\mathbf X_j\cap L^\infty_c$ and $\Norm{f_j}_{\mathbf X_j}\le1$ is relatively compact in $\mathbf Y$.
\item There are $\rho_j>r_j$, $\zeta\in(\frac1m,s)$ and $C$ such that for all sparse families $\mathcal S$ and all $f_j\in\mathbf X_j$, $g_j\in\mathbf Y_j'$
\begin{equation}\label{fracsp}
 \Big(\sum_{Q\in\mathcal S}\big(\abs Q^{1+\frac\alpha m}A_Q^{\vec\rho,\zeta}(\vec f,\vec g)\big)^{\sigma_+}\Big)^{1/\sigma_+}\le C\prod_{j=1}^m\Norm{f_j}_{\mathbf X_j}^{1/m}\Norm{g_j}_{\mathbf Y_j'}^{1/m}.
\end{equation}
\end{enumerate}
If these conditions are satisfied, then $\widetilde T:\vec{\mathbf X}\to\mathbf Y$ is bounded for every $T$ that satisfies \textup{(1)}, and compact for every $T$ that satisfies \textup{(1)} and \textup{(2)}.
\end{theorem}

For $\alpha=0$ and $\mathbf Y_j=\mathbf X_j$ the condition (c) is the maximal condition, see Lemma \ref{lem:spmax}. So Theorems \ref{thmA} and \ref{thmnec} are special cases. In the last claim $\widetilde T(\vec f)$ is defined for all $f_j\in\mathbf X_j$ as in Section \ref{sec:ext}. The main part of the proof is an estimate for $\widetilde T$ by sums over sparse families that contain the averages of $\abs{\pair{f_j(y),g_j(x)}}$, and not of the larger numbers $\abs{f_j(y)}\abs{g_j(x)}$, see Proposition \ref{prop:vecsp}. For $\alpha>0$ the exponents $\rho_j$ and $\zeta$ in (c) cannot be replaced by $r_j$ and $s$ in general, see Proposition \ref{prop:fracex}. For scalar functions, $m=1$, $r_1=1$, $s=\infty$ and $0<\alpha<1$ the condition \eqref{fracsp} with $\rho_1=1$ and $\zeta=\infty$ means that the fractional integral with the kernel $\abs{x-y}^{-d(1-\alpha)}$ is bounded from $\mathbf X_1$ to $\mathbf Y_1''$, because this kernel is comparable to the sum of $\abs Q^{\alpha-1}\one_Q(x)\one_Q(y)$ over the cubes $Q$ of finitely many dyadic lattices, and because the corresponding sums over all cubes of a lattice are controlled by sums over sparse families. So the boundedness of this single operator does not imply (a).

For boundedness, families of functions, and spaces $\mathbf X_j$ and $\mathbf Y_j$ that are related by multiplication with functions in Lebesgue spaces, see \cite[Theorem 1.9]{KLN}, where bounds for matrix weights are assumed and where also the necessity of a corresponding condition is shown for $\alpha\le0$; see also \cite[Theorem A]{NieQ}, \cite{CUS,Wat} and \cite{CeSo,Sau}. Off-diagonal extrapolation of compactness is known for scalar functions: for $m=1$ and weighted Lebesgue spaces see \cite[Theorem 2.3]{HL}, for $m=1$, limited ranges and spaces that satisfy conditions of convexity and concavity it is due to Lorist and Nieraeth \cite[Theorem 5.1]{LN}, and for $\alpha\ge0$ and variable Lebesgue spaces see \cite[Theorem 1.5(2)]{KL2}. 
The case $\alpha>0$ applies to fractional integrals, see Section \ref{sec:app}, and the case $\alpha<0$ to commutators with functions in $L^\kappa(\R^d)$, see Section \ref{sec:furtherproofs}.

\begin{remark}\label{rem:offspaces}
Let $\alpha_1,\dots,\alpha_m$ be numbers with sum $\alpha$, and let $r_j$, $s$, $\alpha_j$, $\mathbf X_j$ and $\mathbf Y_j$ satisfy the assumptions in \cite[Section 1.6]{KLN}, that is, the conditions on these numbers, the relations between $\mathbf X_j$ and $\mathbf Y_j$, and the maximal condition there. Then (a), (b) and (c) in Theorem \ref{thmopt} hold. Indeed, by Proposition \ref{infexp}(i) and Theorem \ref{T1} every $T$ that satisfies (1) also satisfies bounds for matrix weights, which depend only on the constant of the weights, for exponents that are allowed in \cite[Theorem 1.9]{KLN}, and this theorem gives (a). By \cite[Proposition 1.10]{KLN} this includes variable Lebesgue spaces with matrix weights in the corresponding class, for log-H\"older continuous exponents that satisfy the conditions there. These facts are not used in the proofs.
\end{remark}

Theorem \ref{thmone} has the following off-diagonal version.

\begin{theorem}\label{thmoneoff}
Let \eqref{offlim} hold, and let $T$ satisfy the assumption \textup{(1)} in Theorem \ref{thmopt}. Let $\mathbf Z_j,\mathbf U_j$ be directional Banach function spaces over $\C^{k_j}$, $1\le j\le m$, and let $\mathbf U$ be the target space for $\mathbf U_1,\dots,\mathbf U_m$. Suppose that the set of all $\widetilde T(\vec f)$ with $f_j\in\mathbf Z_j\cap L^\infty_c$ and $\Norm{f_j}_{\mathbf Z_j}\le1$ is relatively compact in $\mathbf U$. If $\alpha\ge0$, suppose in addition that the pairs $(\mathbf Z_j,\mathbf U_j)$ satisfy \textup{(c)} in Theorem \ref{thmopt} in place of $(\mathbf X_j,\mathbf Y_j)$, and that there are unit vectors $v_j\in\C^{k_j}$ and a constant $C_0$ with
\begin{equation}\label{relone}
 \prod_{j=1}^m\Norm{\one_Ev_j}_{\mathbf U_j'}\le C_0\abs E^\alpha\prod_{j=1}^m\Norm{\one_Ev_j}_{\mathbf Z_j'}\qquad\text{for all bounded sets $E$ of positive measure.}
\end{equation}
Then $T$ is compact from $L^{\vec p}$ to $L^{p^*}$ for all $\vec p$ with $r_j<p_j<\infty$ and $\frac1{p^*}:=\sum_j\frac1{p_j}-\alpha>\frac1s$. So $T$ satisfies the assumption \textup{(2)} in Theorem \ref{thmopt}, and $\widetilde T:\vec{\mathbf X}\to\mathbf Y$ is compact for all directional Banach function spaces $\mathbf X_j,\mathbf Y_j$ of arbitrary sizes that satisfy \textup{(c)} there.
\end{theorem}

For $\alpha=0$ and $\mathbf U_j=\mathbf Z_j$ the condition \eqref{relone} is trivial, and this is Theorem \ref{thmone}. For $\alpha\ge0$ the condition \eqref{relone} holds if there are $\alpha_j\ge0$ with $\sum_j\alpha_j=\alpha$ and
\[
 \Norm{\one_Ef}_{\mathbf Z_j}\le C\abs E^{\alpha_j}\Norm f_{\mathbf U_j}\qquad\text{for all }f\in\mathbf U_j\text{ and all bounded sets }E,
\]
as for $\mathbf Z_j=L^{p_j}_{V_j}$ and $\mathbf U_j=L^{p_j^*}_{V_j}$ with $\frac1{p_j^*}=\frac1{p_j}-\alpha_j$, and for the Lorentz spaces in Proposition \ref{prop:Leb}(iii). Some condition of this kind is needed for $\alpha\ge0$, because (c) remains true if the norms of the spaces $\mathbf U_j$ are replaced by smaller ones; see the example at the end of Section \ref{sec:one}. For $\alpha<0$ no condition on the pairs is needed. The reason is that then the norms of $\one_AT$ from $L^{\vec p}$ to $L^{p^*}$ always tend to zero if $\abs A\to0$, and also if $A\subseteq\{\abs x\ge R\}$ and $R\to\infty$, so that the compactness of $T$ can be checked on bounded functions with support in a fixed ball, see Proposition \ref{prop:negtr}.

For matrix weighted Lebesgue spaces we get the following theorem.

\begin{theorem}\label{thmD}
Let $r_j\in[1,\infty)$, $s\in(0,\infty]$ and $\alpha\in\R$ with $\sum_j\frac1{r_j}-\alpha>\frac1s$. For these numbers let $T$ satisfy the assumption \textup{(1)} in Theorem \ref{thmopt}. Let $r_j<p_j\le\infty$ and $\frac1{p^*}:=\sum_j\frac1{p_j}-\alpha>\frac1s$, and suppose that $p_j<\infty$ for all $j$ or that $\frac1{p^*}<m$. Let $\vec V\in A_{\vec p,(\vec r,s_\alpha)}$ be a tuple of matrix weights.
\begin{enumerate}[label=(\alph*)]
\item The operator $\widetilde T:L^{\vec p}_{\vec V}\to L^{p^*}_{\mathbf V}$ is bounded.
\item If $T$ also satisfies the assumption \textup{(2)} in Theorem \ref{thmopt}, then $\widetilde T:L^{\vec p}_{\vec V}\to L^{p^*}_{\mathbf V}$ is compact.
\end{enumerate}
\end{theorem}

If some of the $p_j$ are infinite, then $\widetilde T$ is defined as in Section \ref{sec:ext}. A result for boundedness that corresponds to (a) is \cite[Theorem 7.1]{KLN}. There the estimates are assumed for matrix weights, and for functions $h,f_1,\dots,f_m$ in place of an operator, and the bound contains an explicit power of the weight constant. Here we need estimates for scalar weights only, but we do not obtain explicit powers. For $m=1$ and scalar weights Theorem \ref{thmD}(b) contains \cite[Theorems 1.3 and 2.3]{HL}, and for $m=2$ and scalar weights it contains the cases (1a) and (2c) of \cite[Theorem 2.9]{HL2}; the other cases in that theorem concern smaller classes of weights. For general $m$, $\alpha\ge0$ and scalar weights see also \cite[Theorem 1.1]{COY}.

\subsubsection{Applications to commutators}\label{sec:introapp}
In Section \ref{sec:app} we apply the extrapolation theorems to commutators. For an $m$-linear operator $T$ on scalar functions, complex valued functions $\vec b=(b_1,\dots,b_m)$ and a multi-index $\gamma\in\{0,1,2,\dots\}^m$ we consider the iterated commutator $[T,\vec b]_\gamma$, in which formally the factor $\prod_j(b_j(x)-b_j(y_j))^{\gamma_j}$ is inserted in the kernel $K(x,y_1,\dots,y_m)$ of $T$; the precise definition is given in Section \ref{sec:app}. If $\gamma$ is a unit vector, this is a commutator of first order.

\begin{theorem}\label{thmcomm}
Let $T$ and $\mathbf X_1,\dots,\mathbf X_m$ be as in Theorem \ref{thmA}, let $T$ satisfy the assumption \textup{(1)} there, and let $b_1,\dots,b_m\in\operatorname{BMO}(\R^d)$ and $\gamma\in\{0,1,2,\dots\}^m$.
\begin{enumerate}[label=(\alph*)]
\item The extension of $[T,\vec b]_\gamma$ is bounded from $\vec{\mathbf X}$ to $\mathbf X$, with norm at most $C\prod_j\Norm{b_j}_{\operatorname{BMO}}^{\gamma_j}$, where $C$ does not depend on $\vec b$ and $0^0:=1$.
\item If the assumption \textup{(2)} in Theorem \ref{thmA} holds for $[T,\vec b]_\gamma$ in place of $T$, then the extension of $[T,\vec b]_\gamma$ is compact from $\vec{\mathbf X}$ to $\mathbf X$.
\end{enumerate}
\end{theorem}

For scalar functions see \cite[Theorems 1.6 and 1.7]{Cao}, and for off-diagonal versions Corollary \ref{cor:comm}. For $m=1$ and matrix weights bounds for iterated commutators are proved in \cite[Theorem 6]{IRS}, also for two weights, and in \cite[Theorem 4.9]{CULM}; for commutators of first order see also \cite{IPT}. In the applications of (b) we have $b_j\in\operatorname{CMO}$, and it is enough to know the compactness of $[T,\vec b]_\gamma$ for scalar functions and without weights.

From Theorem \ref{thmcomm}(b) we obtain the following result.

\begin{theorem}\label{thmapp}
Let $\gamma\ne0$, let $b_1,\dots,b_m\in\operatorname{CMO}$, and let $T$ be one of the following operators.
\begin{enumerate}[label=(\roman*)]
\item In the full range $r_j=1$, $s=\infty$: an $m$-linear Calder\'on--Zygmund operator; an $m$-linear pseudo-differential operator with a symbol of sufficiently negative order; the bilinear Bochner--Riesz mean of order $d-\frac12$, $d\ge2$; a bilinear rough singular integral with a bounded function $\Omega$ on the sphere $S^{2d-1}$.
\item In a limited range: an $m$-linear Fourier multiplier with limited Sobolev regularity; a bilinear rough singular integral with $\Omega\in L^\rho(S^{2d-1})$, $\frac43<\rho<\infty$.
\end{enumerate}
The precise assumptions on $T$, and the numbers $r_j,s$ in \textup{(ii)}, are given in Theorem \ref{thm:list}. Let $\mathbf X_1,\dots,\mathbf X_m$ be directional Banach function spaces that satisfy the maximal condition for these $\vec r$ and $s$. Then the extension of $[T,\vec b]_\gamma$ is compact from $\vec{\mathbf X}$ to $\mathbf X$. In particular it is compact from $L^{\vec p}_{\vec V}$ to $L^p_{\mathbf V}$ for all $\vec p>\vec r$ with $p<s$ and all matrix weights $\vec V\in A_{\vec p,(\vec r,s)}$.
\end{theorem}

If $b_1,\dots,b_m$ are only in $\operatorname{BMO}(\R^d)$, then the extension is bounded between these spaces, by Theorem \ref{thmcomm}(a). For Banach function spaces of scalar functions most of these cases are contained in \cite[Theorem 1.9]{Cao}, see Section \ref{sec:multi}. For $m=1$, scalar weights and first order commutators of Calder\'on--Zygmund operators the compactness on weighted Lebesgue spaces is proved in \cite[Theorem 2]{CC}.

Commutators of multilinear fractional integrals with functions in $\operatorname{CMO}$ are compact between matrix weighted Lebesgue spaces (Theorem \ref{thm:fracmain}) and between directional Banach function spaces that satisfy (c) in Theorem \ref{thmopt} (Corollary \ref{cor:fracdir}), by Theorems \ref{thmD} and \ref{thmopt}. Operators that are compact for all scalar weights, such as bilinear paraproducts with symbols in $\operatorname{CMO}$, are compact on directional spaces that satisfy the maximal condition (Corollaries \ref{cor:up} and \ref{cor:compactCZ}).

\subsubsection{Weights and spaces characterised by commutators}\label{sec:introchar}
In the full range the conditions on the weights and on the spaces in Theorem \ref{thmapp} are also necessary, and the commutators of one operator are enough. We say that an $m$-linear Calder\'on--Zygmund operator with the kernel $K$ is \emph{non-degenerate} if there is $c\in(0,1)$ with the following property: for all $z\in\R^d$ and $\rho>0$ there is a point $z'$ with $\rho\le\abs{z-z'}\le c^{-1}\rho$ and
\[
 \abs{K(z',z,\dots,z)}\ge c\,\rho^{-md}\qquad\text{and}\qquad\abs{K(z,z',\dots,z')}\ge c\,\rho^{-md}.
\]
For $m=1$ the Hilbert transform and all Riesz transforms have this property.

\begin{theorem}\label{thmchar}
Let $T$ be a non-degenerate $m$-linear Calder\'on--Zygmund operator, and let $\gamma\in\{0,1,2,\dots\}^m$, $\gamma\ne0$.
\begin{enumerate}[label=(\alph*)]
\item Let $1<p_1,\dots,p_m\le\infty$ with $p<\infty$, and let $\vec W$ be a tuple of matrix weights. Then $\vec W\in A_{\vec p}$ if and only if the extension of $[T,\vec b]_\gamma$ is compact from $L^{\vec p}_{\vec W}$ to $L^p_{\mathbf W}$ for all $b_1,\dots,b_m\in\operatorname{CMO}$.
\item Directional Banach function spaces $\mathbf X_1,\dots,\mathbf X_m$ satisfy the maximal condition for $\vec r=(1,\dots,1)$ and $s=\infty$ if and only if the extension of $[T,\vec b]_\gamma$ is compact from $\vec{\mathbf X}$ to $\mathbf X$ for all $b_1,\dots,b_m\in\operatorname{CMO}$.
\end{enumerate}
Here compactness means that the images of all $f_j\in L^\infty_c$ in the unit balls form a relatively compact set.
\end{theorem}

For example, a matrix weight $W$ is in the class $A_{p,(1,\infty)}$, $1<p<\infty$, if and only if the commutators of the Hilbert transform with all functions in $\operatorname{CMO}$ are compact on $L^p_W$.

In both parts of the theorem it is enough that the extension of $[T,(b,\dots,b)]_\gamma$ is bounded for every continuous function $b$ that tends to zero at infinity. For $T$ itself in place of its commutators the necessity is known, see \cite{HMW}, \cite[Section 6.4]{KN} and \cite[Theorem 1.6]{KLN}. Theorem \ref{thmchar} is contained in Theorems \ref{thm:charw} and \ref{thm:charo}. In Section \ref{sec:char} we also consider fractional integrals, square functions (Theorem \ref{thm:charH}), and limited ranges and off-diagonal estimates, where all operators that satisfy the assumptions in Theorem \ref{thmopt} are used (Theorem \ref{thm:chars}). Moreover, if the target exponent is at least $1$, then the class of matrix weights is characterised by estimates in the Hardy space $H^1(\R^d)$, which also give a decomposition of the functions in $H^1(\R^d)$ (Theorem \ref{thm:charh}).

\subsubsection{Consequences}\label{sec:further}
The theorems above also have the following consequences, which are proved in Sections \ref{sec:multi} and \ref{sec:furtherproofs}.
\begin{enumerate}[label=(\arabic*)]
\item If a commutator of an operator that satisfies the assumption (1) in Theorem \ref{thmA} with functions $b_1,\dots,b_m\in\operatorname{BMO}(\R^d)$ is compact on one tuple of spaces with the maximal condition, then it is compact on all of them (Corollary \ref{cor:onecomm}).
\item Commutators of $m$-linear rough singular integrals with functions in $\operatorname{CMO}$ are compact in a limited range (Proposition \ref{prop:rough}).
\item There is a version of Theorem \ref{thmA} for operators with values in a Hilbert space, for instance for square functions (Proposition \ref{prop:H}).
\item Commutators of first order of Calder\'on--Zygmund operators with functions in $L^\kappa(\R^d)$, $1<\kappa<\infty$, are compact with a target exponent $p^*<p$ (Proposition \ref{prop:neg}).
\end{enumerate}

\subsection{Ideas of the proof and organisation}
In contrast to \cite{HL,HL2} we interpolate only \emph{norms}, and only for scalar weights. If $T$ is compact for one tuple of scalar weights and the target exponent is finite, then for these weights the norms of the truncations of $T$ to small sets and to neighbourhoods of infinity tend to zero, and so do the oscillations of $T(\vec f)$ on small cubes, uniformly for $f_j$ in the unit balls. The oscillations are measured in $L^\sigma$ with some $\sigma\le1$, because functions in the target spaces need not be locally integrable. Interpolation with change of measure \cite{SW} shows that the same is true for all scalar weights, uniformly if their constants are bounded. By Theorem \ref{T1} the norms of the truncations are then also small for matrix weights, and for the oscillations it is enough to consider the coordinates of the functions with suitable scalar weights. A compactness criterion completes the proof of Theorem \ref{T2}, the extrapolation theorem for compactness with fixed exponents.

For Theorem \ref{thmS} and its off-diagonal version, Theorem \ref{T1}, we construct weights in the multilinear class, with a uniform constant, for given scalar functions $f_1,\dots,f_m,g$, such that the product of the weighted norms of these functions is controlled by the quasi-norm of a multilinear maximal function in a Lebesgue space. They are defined by stopping cubes in a dyadic lattice, and then we take geometric means over all lattices, as in \cite{PWX}. This gives sparse domination. To pass to matrix weights we decompose $\widetilde T(\vec f)$ along a sparse family, as Laukkarinen and Lorist \cite{LL} did for bilinear forms and for linear operators, with random signs on the stopping cubes; for the signs in the multilinear case see \cite{KL3}. This decomposition does not use duality, and so target exponents below $1$ are included. The matrix weighted bounds then follow from reverse H\"older inequalities for the product of the norms of $W_1A_1^{-1},\dots,W_mA_m^{-1}$ and for the norm of every single $A_jW_j^{-1}$, where $A_j$ is a reducing matrix of $W_j$ for the given cube. For $p^*<p$ we show in addition that the norms of the operator on the single cubes of a sparse family, suitably normalised, belong to $\ell^\kappa$, where $\frac1\kappa=\frac1{p^*}-\frac1p$. For this we combine weights that belong to single cubes into one weight, and the same construction shows that bounds for every single weight are uniform.

For directional spaces the same decomposition, for given functions $f_j\in\mathbf X_j$ and $g_j\in\mathbf X_j'$, gives estimates of $\int\abs{\pair{\widetilde T(\vec f),g_1\otimes\dots\otimes g_m}}^{1/m}$ by sums over sparse families that contain the numbers $A_Q^{\vec\rho,\zeta}(\vec f,\vec g)$, and the maximal condition is equivalent to the boundedness of these sums. So the bounds and the smallness of the truncations carry over to the directional spaces. For the oscillations we again consider the coordinates, now with scalar weights that are constructed from the functions $f_j$, and we use the compactness criterion. For Theorems \ref{thmone} and \ref{thmoneoff} we show that $T$ is compact between Lebesgue spaces without weights if $\widetilde T$ is compact on one tuple of directional spaces. For $\alpha\ge0$ we use the compactness of $\widetilde T$ for functions $f_j$ that are supported in the same cube $Q$ and for which $\pair{f_j,v_j}$, with fixed vectors $v_j$, is bounded by $\one_Q$, and the estimates are uniform in $Q$. For $\alpha<0$ the norms of the truncations of $T$ are always small, and only compactness in measure on balls is needed. The necessity in Theorems \ref{thmnec} and \ref{thmopt} is proved with test operators that are dominated by sums over sparse families, and with a series of such operators with random signs.

The main results are stated first, and then every section uses only results from the preceding ones and from the literature. Section \ref{sec:prelim} contains facts about matrix weights. Theorem \ref{thmS} is proved in Sections \ref{sec:sparse}--\ref{secunif}; the case $p^*<p$ of Theorem \ref{T1} is treated in Section \ref{sec:neg}. Sections \ref{secosc} and \ref{seccrit} contain the extrapolation of compactness for fixed exponents (Theorem \ref{T2}). In Section \ref{secdir} we collect what we need about directional Banach function spaces and the maximal condition. Section \ref{secjoint} contains the proofs of Theorems \ref{thmA}, \ref{thmone} and \ref{thmnec}--\ref{thmD}, and Section \ref{sec:app} contains the proofs of Theorems \ref{thmcomm}, \ref{thmapp} and \ref{thmchar} and the other applications. Theorems \ref{thm:charo} and \ref{thm:charH} and Remark \ref{rem:charh} depend on \cite{KLN}, and some of the applications depend on recent preprints: Proposition \ref{prop:rough} for $m\ge2$ on \cite{CDY}, and Corollary \ref{cor:compactCZ} on \cite{CLSY}.

\subsection{Notation}
We use standard notation: $\pair{\cdot,\cdot}$ is the inner product of $\C^n$ or of a tensor product of such spaces, linear in the first variable, $\avint_Ef$ is the average of $f$ over $E$, $p'$ is the conjugate exponent of $p$, $B(x,t)$ is a ball, $\ell(Q)$ is the side length of the cube $Q$, and $M$ is the Hardy--Littlewood maximal operator. All cubes have sides parallel to the coordinate axes. Constants $c,C>0$ may be different at each occurrence, and $A\eqsim B$ means that $cA\le B\le CA$. We say that a scalar weight $v$ is in the Muckenhoupt class $A_a$, $1<a<\infty$, \emph{in the usual normalisation} if
\begin{equation}\label{usualA}
 \sup_Q\avint_Qv\,\Big(\avint_Qv^{-\frac1{a-1}}\Big)^{a-1}<\infty .
\end{equation}
So a scalar weight $w$ belongs to $A_{p,(1,\infty)}$, $1<p<\infty$, if and only if $v=w^p$ is in this class for $a=p$. Operators are initially defined on $L^\infty_c$. As the weights in a multilinear class need not be locally integrable, $L^\infty_c$ need not be contained in the weighted spaces; operator norms are taken over the functions in $L^\infty_c$ that belong to the respective spaces, and these are dense if the exponents are finite. If $N_S(1)<\infty$, with $N_S$ as defined in Section \ref{sec:prelim}, then $S$ extends to a bounded operator from $L^{\vec p}$ to $L^{p^*}$.

The letters $\beta,\gamma,\delta,\zeta,\eta,\theta,\kappa,\nu,\rho,\sigma$ and $\tau$ are used for several quantities; the last definition is always the valid one. In Lemma \ref{basic} the letter $M$ denotes a matrix and not the maximal operator, and in Sections \ref{secosc}, \ref{seccrit} and \ref{sec:change} $\sigma$ is the exponent in the definition of the oscillations $O_k$.

\section{Preliminaries on matrix weights}\label{sec:prelim}
In Sections \ref{sec:prelim}--\ref{seccrit} we consider more general exponents than in Theorem \ref{thmS},
\begin{equation}\label{exps}
 1<p_j<\infty,\quad 0<p^*<\infty,\qquad p_j'\le t_j<\infty\ (1\le j\le m),\qquad p^*\le q<\infty ,
\end{equation}
without any relation between $p^*$ and the $p_j$. We define $\vec r$ and $s$ by $\frac1{r_j}:=\frac1{p_j}+\frac1{t_j}$ and $\frac1s:=\frac1p-\frac1q$; so $1\le r_j<p_j$ and $s\in(\R\setminus\{0\})\cup\{\infty\}$. (In the situation of Theorem \ref{thmopt} this $s$ is the number $s_\alpha$ there.) Then $A_{\vec p,(\vec r,s)}$ is the class of all tuples of matrix weights with
\begin{equation}\label{class}
 [\vec W]:=\sup_B\Big(\avint_B\prod_{j=1}^m\Big(\avint_B\Norm{W_j(x)W_j(y)^{-1}}^{t_j}\ud y\Big)^{q/t_j}\ud x\Big)^{1/q}<\infty .
\end{equation}
Here we take the supremum over balls. The supremum over cubes gives a comparable constant, and we use both of them. For scalar weights
\begin{equation}\label{sclass}
 [\vec w]=\sup_B\Big(\avint_Bw^q\Big)^{1/q}\prod_j\Big(\avint_Bw_j^{-t_j}\Big)^{1/t_j}.
\end{equation}
For an $m$-linear operator $S$ on scalar functions and $t\ge1$ let
\[
 N_S(t):=\sup\Big\{\Norm S_{L^{\vec p}_{\vec w}\to L^{p^*}_w}:\ \vec w\text{ scalar},\ [\vec w]\le t\Big\}.
\]

For $p^*=p$ this is the notation of Theorem \ref{thmS}, up to the change from cubes to balls.

In the rest of this section and in the proof of Theorem \ref{T1} a tuple $\vec W\in A_{\vec p,(\vec r,s)}$ is fixed. The constants $c,C$ and the exponent $\eta$ below may depend on $d,m,n_j$, the exponents and an upper bound for $[\vec W]$, but not on other quantities. For a ball $B$ let $A_{j,B}$ be positive definite with $\abs{A_{j,B}^{-1}v}\le(\avint_B\abs{W_j^{-1}v}^{t_j})^{1/t_j}\le\sqrt{n_j}\abs{A_{j,B}^{-1}v}$ for all $v\in\C^{n_j}$, and
\[
 X_{j,B}:=\Norm{W_jA_{j,B}^{-1}},\qquad Z_{j,B}:=\Norm{A_{j,B}W_j^{-1}} .
\]
Then $(\avint_B\Norm{W_j(x)W_j(y)^{-1}}^{t_j}\ud y)^{1/t_j}\eqsim X_{j,B}(x)$, so
\begin{equation}\label{XZ}
 \avint_B\prod_jX_{j,B}^q\le C,\qquad\avint_BZ_{j,B}^{t_j}\le C .
\end{equation}

The next lemma reduces what we need about $\vec W$ to scalar tuples. It concerns only the numbers $t_j\in[1,\infty)$, $q\in(0,\infty)$ and the constant \eqref{class}; the other conditions in \eqref{exps} are not used. For (iii) see also \cite[Proposition 4.8 and Corollary 4.13]{KN}, and for (ii) see \cite{LOPTT,LMO}.

\begin{lemma}\label{basic}\leavevmode
\begin{enumerate}[label=(\roman*)]
\item Let $M_j\ne0$ be $n_j\times n_j$ matrices. If $v_j:=\Norm{W_jM_j}$ for all $j$, or if $v_j:=\Norm{M_jW_j^{-1}}^{-1}$ for all $j$, then $\vec v=(v_1,\dots,v_m)$ is a scalar tuple with $[\vec v]\le[\vec W]$.
\item Let $\vec v$ be a scalar tuple with $[\vec v]\le t$, and let $v:=\prod_jv_j$, $\frac1a:=\sum_j\frac1{t_j}$ and $\frac1{q_j}:=\frac1q+\sum_{l\ne j}\frac1{t_l}$. Then for all balls $B$
\[
 \Big(\avint_Bv^q\Big)^{1/q}\Big(\avint_Bv^{-a}\Big)^{1/a}\le t,\qquad\Big(\avint_Bv_j^{q_j}\Big)^{1/q_j}\Big(\avint_Bv_j^{-t_j}\Big)^{1/t_j}\le t .
\]
In the usual normalisation \eqref{usualA} this means that $v^q\in A_{1+q/a}$ and $v_j^{-t_j}\in A_{1+t_j/q_j}$. There are $\eta\in(0,1)$ and $C$, depending only on $t$, $d$, $m$ and the exponents, such that for all $B$
\[
 \Big(\avint_Bv^{(1+\eta)q}\Big)^{\frac1{(1+\eta)q}}\le C\Big(\avint_Bv^q\Big)^{1/q},\qquad\Big(\avint_Bv_j^{-(1+\eta)t_j}\Big)^{\frac1{(1+\eta)t_j}}\le C\Big(\avint_Bv_j^{-t_j}\Big)^{1/t_j}.
\]
\item There is $\eta\in(0,1)$ with $\avint_B\prod_jX_{j,B}^{(1+\eta)q}\le C$ and $\avint_BZ_{j,B}^{(1+\eta)t_j}\le C$ for all $B$ and $j$. In particular
\[
 \sup_B\avint_B\prod_{j=1}^m\Big(\avint_B\Norm{W_j(x)W_j(y)^{-1}}^{(1+\eta)t_j}\ud y\Big)^{q/t_j}\ud x\le C .
\]
\end{enumerate}
\end{lemma}
\begin{proof}
(i) In both cases $v_j(x)\le\Norm{W_j(x)W_j(y)^{-1}}\,v_j(y)$ for a.e.\ $x$ and $y$. We insert this into \eqref{class}.

(ii) The first two estimates follow from \eqref{sclass} and H\"older's inequality, since $v^{-1}=\prod_jv_j^{-1}$ and $v_j=v\prod_{l\ne j}v_l^{-1}$. The other two are the reverse H\"older inequality for weights in the Muckenhoupt classes.

(iii) For fixed $B$ we use (i) and (ii) for the tuples $\vec v$ with $v_j=\Norm{W_jA_{j,B}^{-1}}=X_{j,B}$ and with $v_j=\Norm{A_{j,B}W_j^{-1}}^{-1}=Z_{j,B}^{-1}$, and \eqref{XZ}. The last claim follows from $\Norm{W_j(x)W_j(y)^{-1}}\le X_{j,B}(x)Z_{j,B}(y)$.
\end{proof}

\section{From scalar to matrix weights through sparse families}\label{sec:sparse}
In this section and the next one we prove the following theorem for the exponents in \eqref{exps}. Together with Theorem \ref{T0} it contains Theorem \ref{thmS}(b).

\begin{theorem}\label{T1}
Let $\vec W\in A_{\vec p,(\vec r,s)}$. There are constants $C_1,C_2$, depending only on $d,m,n_j$, the exponents and $[\vec W]$, such that every $m$-linear $S$ with $N_S(t)<\infty$ for all $t$ satisfies
\[
 \Norm{\widetilde S}_{L^{\vec p}_{\vec W}\to L^{p^*}_{\mathbf W}}\le C_1\,N_S(C_2).
\]
\end{theorem}

It is important that $C_1,C_2$ do not depend on $S$: if $N_{S_k}(t)\to0$ for every $t$, then the norms of the extensions of $S_k$ from $L^{\vec p}_{\vec W}$ to $L^{p^*}_{\mathbf W}$ tend to zero for every $\vec W\in A_{\vec p,(\vec r,s)}$. This will be used for compactness.

Let $\alpha:=\frac1p-\frac1{p^*}$. For $0<a<\infty$ we write $\langle f\rangle_{a,Q}:=(\avint_Q\abs f^a)^{1/a}$, also for vector valued $f$, and $\langle f\rangle_Q:=\avint_Qf$; for $a=\infty$ this is the essential supremum of $\abs f$ on $Q$. Constants in Sections \ref{sec:sparse} and \ref{sec:neg} depend only on $d,m,n_j$ and the exponents, including the exponents $p_{m+1}$ and $\rho_j$ below, and in the proof of Theorem \ref{T1} also on $[\vec W]$. They never depend on $S$. The sparse families constructed in the proofs of Lemma \ref{lem:w} and Theorem \ref{T1} satisfy $\abs{E_Q}\ge\frac12\abs Q$; in the proof of Theorem \ref{T1} the letter $\eta$ denotes the number in Lemma \ref{basic}(iii). For scalar weights we often use the functions
\begin{equation}\label{uw}
 u_j:=w_j^{-1}\ (1\le j\le m),\quad u_{m+1}:=w,\quad t_{m+1}:=q,\qquad\text{so}\quad\prod_{j=1}^{m+1}u_j=1,\quad[\vec w]\eqsim\sup_Q\prod_{j=1}^{m+1}\langle u_j\rangle_{t_j,Q} .
\end{equation}

We say that a tuple $(u_1,\dots,u_{m+1})$ of positive functions with $\prod_ju_j=1$ has constant at most $C$ if $\prod_j\langle u_j\rangle_{t_j,P}\le C$ for all cubes $P$. Since $\sum_j\langle\log u_j\rangle_P=0$,
\begin{equation}\label{dec}
 \prod_{j=1}^{m+1}\langle u_j\rangle_{t_j,P}=\prod_{j=1}^{m+1}\langle e^{\log u_j-\langle\log u_j\rangle_P}\rangle_{t_j,P},\qquad\text{and every factor on the right is at least }1 .
\end{equation}
So $\log u_j\in\operatorname{BMO}(\R^d)$ with a bound depending on $C$, because the positive part of $\log u_j-\langle\log u_j\rangle_P$ has a bounded mean over $P$ and the negative part has the same mean.

\subsection{Weights for given scalar functions}\label{sec:wgiven}
Let $p_{m+1}\in(0,\infty)$ be a further exponent and put
\begin{equation}\label{gamrho}
 \frac1{r_j}:=\frac1{p_j}+\frac1{t_j}\ (1\le j\le m+1),\qquad\frac1\gamma:=\sum_{j=1}^{m+1}\frac1{p_j},\qquad r_j<\rho_j<\infty .
\end{equation}
For $j\le m$ this is the number $r_j$ above. For scalar functions let
\[
 M_{\vec\rho}(\vec F)(x):=\sup_{Q\ni x}\prod_{j=1}^{m+1}\langle F_j\rangle_{\rho_j,Q},
\]
where the supremum is over all cubes. The following lemma is the main step. In the linear case, in the full range and for given $f,g$, one can use for $a>1$ the $A_p$ weight $((M\abs{f}^a)^{1/a})^{1-p}(M\abs g^a)^{1/a}$ (in the usual normalisation), as in \cite[Section 1]{LL}. Then only integrals with one maximal function occur. For $m\ge2$ an analogous construction leads to products of several maximal functions, whose integrals are not controlled by the integral of $M_{\vec\rho}^\gamma$, because the suprema are attained for different cubes. For the construction of weights from given functions and given weights see \cite[Theorem 3.1]{Nie1}. We allow infinite exponents, because they occur in the assumptions of Theorem \ref{thmA}.

\begin{lemma}\label{lem:w}
Let $p_j,t_j\in(0,\infty]$, $1\le j\le m+1$, be arbitrary numbers with $\sum_j\frac1{p_j}>0$, $\sum_j\frac1{t_j}>0$ and $\frac1{p_j}+\frac1{t_j}>0$ for all $j$, and let $r_j,\gamma,\rho_j$ be as in \eqref{gamrho}. There is $C$, depending only on $d,m$ and the exponents, such that for all nonnegative measurable functions $F_1,\dots,F_{m+1}$ which are not zero and for which $M_{\vec\rho}(\vec F)\in L^\gamma$ there are positive functions $u_1,\dots,u_{m+1}$ with $\prod_ju_j=1$,
\[
 \sup_Q\prod_{j=1}^{m+1}\langle u_j\rangle_{t_j,Q}\le C\qquad\text{and}\qquad\prod_{j=1}^{m+1}\Norm{F_ju_j^{-1}}_{L^{p_j}}\le C\,\Norm{M_{\vec\rho}(\vec F)}_{L^\gamma}.
\]
\end{lemma}
\begin{proof}
Since $M_{\vec\rho}(\vec F)<\infty$ a.e.\ and no $F_j$ is zero, the averages $\langle F_j\rangle_{\rho_j,Q}$ are finite for all $Q$. In Steps 1 and 2 we assume that the supports of the functions $F_j$ are bounded.

\emph{Step 1: a fixed dyadic lattice $\cD$.} Fix $\delta<1$ with $\delta\rho_j\ge r_j$ for all $j$, and a large $A$. Let $a_j(Q):=\langle F_j\rangle_{\rho_j,Q}$. Suppose that $Q_0\in\cD$ contains the supports of the $F_j$. We define a family $\mathcal S$ of dyadic subcubes of $Q_0$ and, for $Q\in\mathcal S$, numbers $c_j(Q),h(Q)>0$ with
\[
 \prod_{j=1}^{m+1}c_j(Q)=1,\qquad b_j(Q):=c_j(Q)h(Q)^{1/p_j}\ge a_j(Q).
\]
Then $\prod_jb_j(Q)=h(Q)^{1/\gamma}$. For $Q_0$ let $b_j=a_j$, that is, $h(Q_0):=\prod_ja_j(Q_0)^\gamma$ and $c_j(Q_0):=a_j(Q_0)h(Q_0)^{-1/p_j}$. If $Q\in\mathcal S$, let $\mathcal F_Q$ be the set of the maximal dyadic $P\subsetneq Q$ with $a_j(P)>Ab_j(Q)$ for some $j$. These cubes belong to $\mathcal S$. For $P\in\mathcal F_Q$ let
\[
 x_j:=\log\frac{a_j(P)}{b_j(Q)}\in[-\infty,\infty),\qquad Z=Z(P):=\delta\max_j\rho_jx_j^+>0 .
\]
We set $c_j(P):=c_j(Q)e^{y_j}$ and $h(P):=h(Q)e^z$, where $y_j,z$ are chosen as follows. Note that
\begin{equation}\label{key}
 x_j-\frac Z{p_j}\le\frac Z{t_j},\qquad\text{because }Z\ge\delta\rho_jx_j^+\ge r_jx_j^+ .
\end{equation}
\emph{Case (A):} $\sum_jx_j\le Z/\gamma$. Let $z:=Z$. Since $\sum_j(x_j-\frac Z{p_j})\le0<\sum_j\frac Z{t_j}$, there are real $y_j$ with $x_j-\frac Z{p_j}\le y_j\le\frac Z{t_j}$ and $\sum_jy_j=0$; we take $y_j:=\max(x_j-\frac Z{p_j},\frac Z{t_j}-a)$ with the smallest $a\ge0$ for which the sum is zero; it exists because the sum is continuous and nonincreasing in $a$, positive for $a=0$, and tends to $\sum_j(x_j-\frac Z{p_j})\le0$ as $a\to\infty$; if this limit is $0$, then all $x_j$ are finite, and the sum is $0$ for large $a$.

\emph{Case (B):} $\sum_jx_j>Z/\gamma$. Let $z:=\gamma\sum_jx_j>Z$ and $y_j:=x_j-\frac z{p_j}$. Then $\sum_jy_j=0$, and $y_j\le x_j-\frac Z{p_j}\le\frac Z{t_j}$ by \eqref{key}. In this case $b_j(P)=a_j(P)$ and $h(P)=\prod_ja_j(P)^\gamma$.

In both cases $b_j(P)\ge a_j(P)$, $\prod_jc_j(P)=1$ and $c_j(P)\le c_j(Q)e^{Z/t_j}$. If $j$ attains the maximum in the definition of $Z$, then $e^{Z/\delta}=(a_j(P)/b_j(Q))^{\rho_j}$. With $\rho_{\min}:=\min_j\rho_j$ we have $e^{Z/\delta}\ge A^{\rho_{\min}}$. Hence, for $R=Q$ and for every dyadic $R\subsetneq Q$ that is contained in no cube of $\mathcal F_Q$,
\begin{equation}\label{esum}
 \sum_{P\in\mathcal F_Q,P\subseteq R}\abs Pe^{Z(P)}\le A^{-(1-\delta)\rho_{\min}}\sum_{j=1}^{m+1}\frac{\int_RF_j^{\rho_j}}{b_j(Q)^{\rho_j}}=A^{-(1-\delta)\rho_{\min}}\abs R\sum_{j=1}^{m+1}\Big(\frac{a_j(R)}{b_j(Q)}\Big)^{\rho_j}.
\end{equation}
For $R=Q$ the last sum is at most $m+1$. So for large $A$ we have $\sum_{P\in\mathcal F_Q}\abs Pe^{Z(P)}\le\frac12\abs Q$; in particular $\mathcal S$ is sparse. For $R\subsetneq Q$ the right-hand side is at most $C\abs R$.

Let $u_j:=c_j(Q)$ on $E_Q:=Q\setminus\bigcup\mathcal F_Q$, $Q\in\mathcal S$, and $u_j:=c_j(Q_0)$ outside $Q_0$. These sets cover $\R^d$ up to a null set, and $\prod_ju_j=1$. Let $t_j<\infty$. Iterating $\sum_{P\in\mathcal F_Q}\abs Pc_j(P)^{t_j}\le\frac12\abs Qc_j(Q)^{t_j}$ we get $\int_Qu_j^{t_j}\le2\abs Qc_j(Q)^{t_j}$ for $Q\in\mathcal S$. If $R\subseteq Q_0$ is dyadic, let $Q\in\mathcal S$ be the minimal cube with $R\subseteq Q$. Then \eqref{esum} gives $\int_Ru_j^{t_j}\le\abs Rc_j(Q)^{t_j}+2\sum_{P\in\mathcal F_Q,P\subseteq R}\abs Pc_j(P)^{t_j}\le C\abs Rc_j(Q)^{t_j}$. If $t_j=\infty$, then $c_j(P)\le c_j(Q)$ for all $P\in\mathcal F_Q$, and so $u_j\le c_j(Q)$ on $R$. Hence $\prod_j\langle u_j\rangle_{t_j,R}\le C\prod_jc_j(Q)=C$. The same is true for dyadic $R\supsetneq Q_0$, with $Q=Q_0$, and trivial for the other dyadic cubes.

On $E_Q$ we have $F_j\le Ab_j(Q)$ a.e. So $\int(F_j/u_j)^{p_j}\le A^{p_j}\sum_{Q\in\mathcal S}\abs Qh(Q)$ if $p_j<\infty$, and $F_j\le Au_j$ a.e.\ if $p_j=\infty$. Let $\mathcal S'$ consist of $Q_0$ and the cubes from Case (B). In Case (A) $h(P)=h(Q)e^{Z(P)}$, so the sum of $\abs Ph(P)$ over the cubes $P\in\mathcal F_Q$ from Case (A) is at most $\frac12\abs Qh(Q)$. Summing over finitely many generations and passing to the limit we get
\[
 \sum_{Q\in\mathcal S}\abs Qh(Q)\le2\sum_{Q\in\mathcal S'}\abs Qh(Q)=2\sum_{Q\in\mathcal S'}\abs Q\prod_ja_j(Q)^\gamma\le4\int M_{\vec\rho}(\vec F)^\gamma .
\]
Since $\sum_j\frac1{p_j}=\frac1\gamma$, this proves the lemma for $\cD$, with the supremum over $Q\in\cD$ in the first estimate.

\emph{Step 2: all cubes.} We use averages over lattices, as Pipher, Ward and Xiao \cite{PWX} did for $A_p$ weights. Let $\cD^\omega$ be the random dyadic lattices with the usual probability measure, and $u_j^\omega$ the functions from Step 1; let $Q_0(\omega)$ be the smallest cube of $\cD^\omega$ of side at least $1$ that contains a fixed ball containing the supports (it exists a.s.). Put $u_j:=\exp\E\log u_j^\omega$. This is well defined: by Step 1 $\int_B(u_j^\omega)^{t_j}\le(2\abs{Q_0(\omega)}+\abs B)c_j(Q_0(\omega))^{t_j}$ if $t_j<\infty$, and $u_j^\omega\le c_j(Q_0(\omega))$ if $t_j=\infty$. Moreover $c_j(Q_0(\omega))$ is a constant times a power of $\abs{Q_0(\omega)}$; so by Jensen's inequality $\int_B\log^+u^\omega_j\le C_B(1+\log\ell(Q_0(\omega)))$ for every ball $B$. The right-hand side is integrable in $\omega$. Since $\sum_j\log u_j^\omega=0$, we have $\log^-u_j^\omega\le\sum_i\log^+u_i^\omega$, and so $\E\abs{\log u_j^\omega}<\infty$ a.e. (The functions $u_j^\omega(x)$ are measurable in $(x,\omega)$, because there are countably many cubes and the numbers $y_j$ and $z$ are given by explicit rules.) Then $\prod_ju_j=1$. H\"older's inequality for the probability measure, in the form $\Norm{\exp\E\log g^\omega}_{L^a(\mu)}\le\exp\E\log\Norm{g^\omega}_{L^a(\mu)}$ for $0<a\le\infty$ and any measure $\mu$, gives the second estimate; for the proof with $a<\infty$ normalise the norms to $1$ and use Jensen's inequality and Fubini's theorem. It also gives
\[
 \log\prod_j\langle u_j\rangle_{t_j,Q}\le\E\log\prod_j\langle u_j^\omega\rangle_{t_j,Q}
\]
for every cube $Q$. Let $k(\omega)\ge0$ be the smallest integer such that $Q$ is contained in a cube $Q'\in\cD^\omega$ with $\ell(Q')\le2^{k(\omega)+1}\ell(Q)$. Then $\prod_j\langle u^\omega_j\rangle_{t_j,Q}\le C2^{Ck(\omega)}\prod_j\langle u^\omega_j\rangle_{t_j,Q'}\le C2^{Ck(\omega)}$, and the probability of $k(\omega)\ge k$ is at most $C2^{-k}$. So the expectation is at most $C$.

\emph{Step 3: unbounded supports.} For $k\in\N$ let $F_j^k:=\one_{B(0,k)}F_j$, and let $u^k=(u_1^k,\dots,u_{m+1}^k)$ be the functions from Step 2 for $F_1^k,\dots,F_{m+1}^k$; here $k$ is so large that these functions are not zero. We multiply the $u_j^k$ by constants with product $1$ such that $\langle\log u_j^k\rangle_{B(0,1)}=0$ for all $j$. By \eqref{dec} the norms of $\log u_j^k$ in $\operatorname{BMO}(\R^d)$ are bounded. So by the inequality of John and Nirenberg these functions are bounded in $L^2(B)$ for every ball $B$, uniformly in $k$. Hence there are finite convex combinations $v_j^k=\sum_{i\ge k}c_i^k\log u_j^i$, with the same coefficients for all $j$, that converge in $L^2(B)$ for every ball $B$ and, after passing to a subsequence, a.e.\ as $k\to\infty$. Let $v_j$ be the limits and $u_j:=e^{v_j}$. Then $\prod_ju_j=1$. By H\"older's inequality we have $\prod_j\langle e^{v_j^k}\rangle_{t_j,Q}\le\prod_i\big(\prod_j\langle u_j^i\rangle_{t_j,Q}\big)^{c_i^k}\le C$ for every cube $Q$, and for $l\le k$
\[
 \prod_{j=1}^{m+1}\Norm[\big]{F_j^l\,e^{-v_j^k}}_{L^{p_j}}\le\prod_i\Big(\prod_{j=1}^{m+1}\Norm{F_j^i/u_j^i}_{L^{p_j}}\Big)^{c_i^k}\le C\,\Norm{M_{\vec\rho}(\vec F)}_{L^\gamma}.
\]
We let $k\to\infty$ and use Fatou's lemma, and then we let $l\to\infty$.
\end{proof}

\begin{remark}\label{rem:w}
Let $p_j<\infty$ for all $j$, and let the supports of the functions $F_j$ be bounded. Fix $\varepsilon>0$ with $(1+\varepsilon)\delta<1$, and choose $A$ in Step 1 large depending also on $\varepsilon$, so that $\sum_{P\in\mathcal F_Q}\abs Pe^{(1+\varepsilon)Z(P)}\le\frac12\abs Q$. Then $C$ in the lemma depends on $\varepsilon$, too, and the same proof gives $\sum_{Q\in\mathcal S}\abs Qh(Q)^{1+\varepsilon}\le C\int M_{\vec\rho}(\vec F)^{\gamma(1+\varepsilon)}$, and so for the same functions $u_j$ also $\int(F_j/u_j)^{p_j(1+\varepsilon)}\le C\int M_{\vec\rho}(\vec F)^{\gamma(1+\varepsilon)}$ for every $j$.
\end{remark}

\subsection{Sparse domination}\label{sec:sdom}
We compare maximal functions with sums over sparse families. Recall that the parameter $\eta\in(0,1)$ of the sparse families is fixed. There are finitely many dyadic lattices, which depend only on $d$, and a constant $C_d$ such that every cube $Q$ is contained in a cube $Q^\sharp$ of one of these lattices with $\abs{Q^\sharp}\le C_d\abs Q$, see \cite[Section 3]{LeNa}.

\begin{lemma}\label{lem:num}
For every cube $Q$ let $a_Q\in[0,\infty]$, and suppose that $a_Q\le C_0a_{Q'}$ if $Q\subseteq Q'$ and $\abs{Q'}\le C_d\abs Q$. Then
\[
 \int_{\R^d}\sup_{Q\ni x}a_Q\ud x\le C\sup_{\mathcal S}\sum_{Q\in\mathcal S}\abs Qa_Q\qquad\text{and}\qquad\sup_{\mathcal S}\sum_{Q\in\mathcal S}\abs Qa_Q\le\frac1\eta\int_{\R^d}\sup_{Q\ni x}a_Q\ud x ,
\]
where the suprema are over all sparse families $\mathcal S$, and $C$ depends only on $d$, $\eta$ and $C_0$. In the first estimate it is enough to take the supremum over all finite sparse families of cubes of one of the lattices above. If the numbers $a_Q$ are given only for the cubes of one dyadic lattice, then both estimates hold for the cubes and the sparse families in this lattice without the assumption on the $a_Q$, and with $C=\frac1{1-\eta}$.
\end{lemma}
\begin{proof}
If $a_Q=\infty$ for some $Q$, then all expressions in the lemma are infinite. So let $a_Q<\infty$ for all $Q$. The second estimate follows from $\abs Qa_Q\le\eta^{-1}\int_{E_Q}\sup_{P\ni x}a_P\ud x$, because the sets $E_Q$ are disjoint. For the first one it is enough to consider the cubes of one lattice, since $a_Q\le C_0a_{Q^\sharp}$. For these cubes the assumption on the $a_Q$ is not used in what follows, and we get the constant $\frac1{1-\eta}$. By monotone convergence we may take the supremum over a finite set $\mathcal F$ of such cubes. For $x\in\bigcup\mathcal F$ let $Q(x)$ be the first cube $Q\in\mathcal F$, in a fixed order, with $x\in Q$ for which $a_Q$ is maximal. Let $E_Q:=\{x:Q(x)=Q\}$ and $\lambda_Q:=\abs{E_Q}/\abs Q$. Then the integral is $\sum_{Q\in\mathcal F}\lambda_Q\abs Qa_Q$, and $\sum_{Q\subseteq P}\lambda_Q\abs Q\le\abs P$ for all $P\in\mathcal F$, because the sets $E_Q\subseteq Q$ are disjoint.

Let $N\in\N$, let $n_Q$ be the integer part of $N\lambda_Q$, and take $n_Q$ copies of every $Q\in\mathcal F$, in a fixed order. The \emph{level} of a copy of $Q$ is the number of the preceding copies of $Q$ plus the number of all copies of the cubes $P\in\mathcal F$ with $P\supsetneq Q$. So the copies of the cubes that contain a given cube have different levels. Let $k_0\ge N/(1-\eta)$ be an integer, and split the set of all copies into $k_0$ families according to the residue of the level modulo $k_0$. As $n_Q\le N\le k_0$, no cube occurs twice in one of these families. If $R\subsetneq Q$ belong to the same family, then there are at least $k_0$ copies of cubes $P$ with $R\subseteq P\subseteq Q$. So on the union $U_Q$ of these cubes $R$ we have $\sum_{P\subseteq Q}n_P\one_P\ge k_0$, and hence
\[
 \abs{U_Q}\le\frac1{k_0}\sum_{P\subseteq Q}n_P\abs P\le\frac N{k_0}\sum_{P\subseteq Q}\lambda_P\abs P\le(1-\eta)\abs Q .
\]
Therefore every family is sparse, with the sets $Q\setminus U_Q$, and $\sum_{Q\in\mathcal F}n_Q\abs Qa_Q\le k_0\sup_{\mathcal S}\sum_{Q\in\mathcal S}\abs Qa_Q$. We take $k_0\le1+N/(1-\eta)$, divide by $N$ and let $N\to\infty$.
\end{proof}
For related arguments for families of dyadic cubes that satisfy a Carleson condition see \cite[Section 6]{LeNa}. We also need the following well-known fact. Let $\mathcal F$ be a finite family of cubes of one dyadic lattice with
\begin{equation}\label{carl}
 \sum_{P\in\mathcal F,\ P\subseteq P_0}\abs P\le\Lambda\abs{P_0}\qquad\text{for all }P_0\in\mathcal F .
\end{equation}
Then for every $\epsilon>0$ the family $\mathcal F$ is the union of at most $C(\Lambda,\epsilon)$ families $\mathcal S$ with
\begin{equation}\label{strong}
 \abs[\Big]{\bigcup\{P\in\mathcal S:P\subsetneq P_0\}}\le\epsilon\abs{P_0}\qquad\text{for all }P_0\in\mathcal S .
\end{equation}
Indeed, let the $k$-th generation be the set of all cubes that are contained in exactly $k$ larger cubes of $\mathcal F$, and take every $k_0$-th generation with $k_0\ge\Lambda/\epsilon$. Let $\mathcal S$ be a finite sparse family with any parameter, let $a\ge1$, and fix a cube $(aQ)^\sharp$ as above for every $Q\in\mathcal S$. Then for every lattice those of the cubes $(aQ)^\sharp$, $Q\in\mathcal S$, that belong to it satisfy \eqref{carl} with $\Lambda=C$, and every cube is equal to $(aQ)^\sharp$ for at most $C$ cubes $Q\in\mathcal S$, where $C$ depends on $a$, $d$ and the parameter, because the sets $E_Q$ are disjoint.

\begin{proposition}\label{prop:Sb}
Let $\frac1\theta:=\frac1{p^*}+\frac1{p_{m+1}}$, so that $\frac1\gamma=\frac1\theta+\alpha$. Let $N_S(t)<\infty$ for all $t$, let $H_j,G\in L^\infty_c$ be scalar functions and $\abs{H_j}\le F_j\in L^\infty_c$. Then
\[
 \Norm{S(H_1,\dots,H_m)\,G}_{L^\theta}\le C\,N_S(C)\,\Norm{M_{\vec\rho}(F_1,\dots,F_m,\abs G)}_{L^\gamma}.
\]
\end{proposition}
\begin{proof}
We may assume that the functions $F_j$ and $G$ are not zero and that the right-hand side is finite. Take $u_1,\dots,u_{m+1}$ from Lemma \ref{lem:w} for $F_1,\dots,F_m,\abs G$ and let $w_j:=u_j^{-1}$ for $j\le m$. Then $w=u_{m+1}$, and $[\vec w]\le C$ by \eqref{uw}. So
\[
 \Norm{S(\vec H)G}_{L^\theta}\le\Norm{S(\vec H)w}_{L^{p^*}}\Norm{Gw^{-1}}_{L^{p_{m+1}}}\le N_S(C)\prod_{j\le m}\Norm{F_ju_j^{-1}}_{L^{p_j}}\Norm{Gu_{m+1}^{-1}}_{L^{p_{m+1}}},
\]
and the claim follows from the lemma.
\end{proof}

Let $p^*=p$ and $0<\theta<p$, and choose $p_{m+1}$ with $\frac1{p_{m+1}}=\frac1\theta-\frac1p$. Then $\gamma=\theta$ and $\frac1{r_{m+1}}=\frac1\theta-\frac1s$, that is, $\frac{r_{m+1}}\theta=(\frac s\theta)'$. We apply the proposition with $G:=\abs g^{1/\theta}$, $g\in L^\infty_c$, and write $\theta\rho_{m+1}$ in place of $\rho_{m+1}$. Since $\langle G\rangle_{\theta\rho_{m+1},Q}^\theta=\langle g\rangle_{\rho_{m+1},Q}$, the $\theta$-th power of the right-hand side is
\[
 C\,N_S(C)^\theta\int_{\R^d}\sup_{Q\ni x}\Big(\prod_{j=1}^m\langle f_j\rangle_{\rho_j,Q}^\theta\Big)\langle g\rangle_{\rho_{m+1},Q}\ud x .
\]
By Lemma \ref{lem:num} this integral is comparable to the supremum of the corresponding sums over sparse families. So we get
\begin{equation}\label{sparseS}
 \int_{\R^d}\abs{S(f_1,\dots,f_m)}^\theta\abs g\le C\,N_S(C)^\theta\sup_{\mathcal S}\sum_{Q\in\mathcal S}\abs Q\Big(\prod_{j=1}^m\langle f_j\rangle_{\rho_j,Q}^\theta\Big)\langle g\rangle_{\rho_{m+1},Q}\qquad(f_j,g\in L^\infty_c),
\end{equation}
for all $\rho_j>r_j$ and $\rho_{m+1}>(s/\theta)'$, with $C$ depending also on them, on $\theta$ and on the parameter $\eta$ of the sparse families. In general the exponents cannot be replaced by $r_j$ and $(s/\theta)'$, already for $\theta=m=1$ in the full range.

\begin{proposition}\label{prop:log}
Let $R_1$ be the first Riesz transform on $\R^d$, which is the Hilbert transform if $d=1$, and let $b(x):=\log\abs x$. Then $[R_1,b]$ is bounded on $L^p_w$ for all $1<p<\infty$ and all scalar $w\in A_{p,(1,\infty)}$. But \eqref{sparseS} for $\theta=1$, with any constant in place of $C\,N_S(C)$, does not hold for $S=[R_1,b]$ if $\rho_1=1$ and $1\le\rho_2<\infty$, or if $1\le\rho_1<\infty$ and $\rho_2=1$.
\end{proposition}
\begin{proof}
The weighted bounds are well known, because $b\in\operatorname{BMO}(\R^d)$. The kernel of $[R_1,b]$ is $c_d\,(b(x)-b(y))(x_1-y_1)\abs{x-y}^{-d-1}$. Let $0<\epsilon<\frac1{64}$ and $L:=\log\frac1\epsilon$, let $f:=\epsilon^{-d}\one_{B(0,\epsilon)}$, and let $g$ be the characteristic function of the set $G$ of all $x$ with $\sqrt\epsilon\le\abs x\le1$ and $x_1\ge\frac12\abs x$. Let $x\in G$ and $0<\abs y\le\epsilon$. Then $\abs y\le\frac18\abs x$, so that $x_1-y_1\ge\frac14\abs x$ and $\abs{x-y}\le2\abs x$. Moreover, $b(x)-b(y)\ge\log\frac{\abs x}\epsilon\ge\frac L2$. Hence
\[
 \int_{\R^d}\abs{[R_1,b]f\,g}\ge c\int_G\frac L{\abs x^d}\ud x\ge cL^2 .
\]
Let $\rho_1=1$ and $\rho_2<\infty$. By Lemma \ref{lem:num} we have for every sparse family $\mathcal S$
\[
 \sum_{Q\in\mathcal S}\abs Q\langle f\rangle_{1,Q}\langle g\rangle_{\rho_2,Q}\le C\int\sup_{Q\ni x}\langle f\rangle_{1,Q}\langle g\rangle_{\rho_2,Q}\ud x .
\]
Only cubes $Q$ that meet $B(0,\epsilon)$ and $G$ matter. They satisfy $\ell(Q)\ge c\sqrt\epsilon$ and $\abs x\le C\ell(Q)$ for $x\in Q$, and we have $\langle f\rangle_{1,Q}\le C\abs Q^{-1}$ and $\langle g\rangle_{\rho_2,Q}\le C\min(1,\abs Q^{-1/\rho_2})$. So the supremum is at most $C\min(\epsilon^{-d/2},\abs x^{-d},\abs x^{-d-d/\rho_2})$. Its integral is at most $CL$ with $C$ depending on $\rho_2$. This is a contradiction for $\epsilon\to0$. If $\rho_2=1$, exchange $f$ and $g$ and note that $[R_1,b]$ is equal to its transpose.
\end{proof}

\subsection{Local decomposition}\label{sec:locdec}
Fix a dyadic lattice $\cD$ such that every bounded set is contained in a cube of $\cD$. In \eqref{gamrho} we choose $\rho_j<p_j$ for $1\le j\le m+1$. Let $\theta$ and $\gamma$ be again as in Proposition \ref{prop:Sb}, and let $\zeta\in(0,\infty)$ be given by $\frac1\zeta:=\frac1\theta-\frac1{\rho_{m+1}}$; so $\theta<\zeta$. If $\rho_{m+1}$ is close to $r_{m+1}$, then $\frac1\zeta$ is larger than and close to $\frac1{p^*}-\frac1q$. For an $m$-linear operator $S$ on scalar functions and $Q\in\cD$ let $N_Q=N_Q(S)$ be the supremum of $\abs Q^{-\alpha-1/\theta}\Norm{S(\varphi_1,\dots,\varphi_m)G}_{L^\theta(Q)}$ over all scalar $\varphi_j\in L^\infty(3Q)$ and $G\in L^\infty(Q)$ with
\begin{equation}\label{nor}
 \Big(\prod_{j\le m}\langle\varphi_j\rangle_{\rho_j,3P}\Big)\langle G\rangle_{\rho_{m+1},P}\le1\qquad\text{for all dyadic }P\subseteq Q .
\end{equation}
We call the numbers $N_Q$ the \emph{local constants} of $S$. For instance, $\varphi_j=\one_{3Q}$ and $G=\one_Q$ satisfy \eqref{nor}.

\begin{lemma}\label{lem:NQ}
If $\varphi_1,\dots,\varphi_m,G$ satisfy \eqref{nor}, then $\int M_{\vec\rho}(\varphi_1,\dots,\varphi_m,G)^\kappa\le C_\kappa\abs Q$ for $\gamma\le\kappa<\infty$. If $N_S(t)<\infty$ for all $t$, then $N_Q(S)\le C\,N_S(C)$ for all $Q\in\cD$.
\end{lemma}
\begin{proof}
Let $M'(x)$ be the supremum of the products $\prod_{j\le m}\langle\varphi_j\rangle_{\rho_j,3P}\langle G\rangle_{\rho_{m+1},P}$ over $P\in\cD$ with $x\in P$. Let $R$ be a cube. At most $2^d$ cubes $P\in\cD$ with $\ell(R)\le\ell(P)<2\ell(R)$ meet $R$. We have $R\subseteq3P$ for all of them, and $\int_P\abs G^{\rho_{m+1}}\ge2^{-d}\int_R\abs G^{\rho_{m+1}}$ for one of them. So $\{M_{\vec\rho}>\lambda\}\subseteq\{M\one_{\{M'>c\lambda\}}\ge c\}$ for the function $M_{\vec\rho}=M_{\vec\rho}(\varphi_1,\dots,\varphi_m,G)$, and hence $\int M_{\vec\rho}^\kappa\le C\int M'^\kappa$. If $P\subseteq Q$, then the product in the definition of $M'$ is at most $1$. If $P\supsetneq Q$, then it is at most $C(\abs Q/\abs P)^b$ with $b:=\sum_{j\le m+1}\frac1{\rho_j}>\frac1\gamma$, and for all other $P$ it is zero. As $\kappa b>1$, we get $\int M'^\kappa\le C_\kappa\abs Q$. The second claim follows from this with $\kappa=\gamma$ and Proposition \ref{prop:Sb}, because $\frac1\gamma=\alpha+\frac1\theta$.
\end{proof}

The next proposition decomposes $\widetilde S(\vec f)$ on a cube. It corresponds to \cite[Lemma 4.2 and Proposition 4.3]{LL} for bilinear forms, and the proof follows the one of \cite[Lemma 4.2]{LL}, where random signs on the stopping cubes are used, too; for multilinear forms see \cite{KL3}. For linear operators the functions $a_Q$ below also occur in the proof of \cite[Theorem 4.5]{LL}. For a set $R$ we write $\one_R\vec f:=(\one_Rf_1,\dots,\one_Rf_m)$.

\begin{proposition}\label{prop:loc}
Let $N_S(t)<\infty$ for all $t$, let $Q\in\cD$, and let $f_j\in L^\infty_c(\R^d;\C^{n_j})$ vanish outside $3Q$. Let $\beta:=\prod_{j\le m}\langle f_j\rangle_{\rho_j,3Q}$ and $D_R:=\widetilde S(\vec f)-\widetilde S(\one_{3R}\vec f)$ for dyadic $R\subseteq Q$. There is a set $\mathcal F_Q$ of disjoint dyadic cubes $R\subsetneq Q$ with $\sum_{R\in\mathcal F_Q}\abs R\le\frac12\abs Q$ and the following properties.
\begin{enumerate}[label=(\roman*)]
\item We have $\langle D_R\rangle_{\zeta,R}\le C\,N_Q\abs Q^\alpha\beta$ for all $R\in\mathcal F_Q$, and for all dyadic $R\subseteq Q$ that are contained in no cube of $\mathcal F_Q$.
\item If $\alpha\ge0$, then the function
\[
 a_Q:=\one_Q\widetilde S(\vec f)-\sum_{R\in\mathcal F_Q}\one_R\widetilde S(\one_{3R}\vec f)\qquad\text{satisfies}\qquad\langle a_Q\rangle_{\zeta,Q}\le C\,\Big(\sup_PN_P\Big)\abs Q^\alpha\beta,
\]
where the supremum is over all dyadic $P\subseteq Q$.
\end{enumerate}
\end{proposition}
\begin{proof}
We may assume that $\beta>0$. For dyadic $R\subseteq Q$ consider the conditions
\begin{enumerate}[label=(\alph*)]
\item $\langle f_j\rangle_{\rho_j,3R}>a\,\langle f_j\rangle_{\rho_j,3Q}$ for some $j$;
\item $\langle D_R\rangle_{\zeta,R}>b\,\abs Q^\alpha\beta$.
\end{enumerate}
Let $\mathcal G$ be the set of the maximal $R$ with (a) or (b). For large $a$ those with (a) have total measure at most $2^{-d-2}\abs Q$. Let $\mathcal A$ be a finite set of cubes of $\mathcal G$ with (b). By Vitali's covering lemma there is $\mathcal A'\subseteq\mathcal A$ such that the cubes $3R$, $R\in\mathcal A'$, are disjoint and $\sum_{R\in\mathcal A}\abs R\le7^d\sum_{R\in\mathcal A'}\abs R$. With $G_R:=c_R\one_R\min(\abs{D_R},c_R')^{\zeta/\rho_{m+1}}$ and suitable numbers $c_R,c_R'$ we have $\langle G_R\rangle_{\rho_{m+1},R}=1$ and $\langle D_RG_R\rangle_{\theta,R}>b\abs Q^\alpha\beta$; indeed, without the truncation the last average would be equal to $\langle D_R\rangle_{\zeta,R}$, because $\frac1\theta=\frac1\zeta+\frac1{\rho_{m+1}}$, and we can let $c_R'\to\infty$. Let $G:=\sum_{R\in\mathcal A'}G_R$. Let $\varepsilon^1_R,\dots,\varepsilon^m_R$ be independent random signs, $\varepsilon_R^{m+1}:=-\prod_{j\le m}\varepsilon_R^j$, independent for different $R$, and
\[
 \mu_j:=1+\sum_{R\in\mathcal A'}\varepsilon^j_R\one_{3R}\ (j\le m),\qquad\mu_{m+1}:=1+\sum_{R\in\mathcal A'}\varepsilon_R^{m+1}\one_R .
\]
For every $R\in\mathcal A'$ and every choice of the signs we have $\mu_j=0$ on $3R$ for some $j\le m$ or $\mu_{m+1}=0$ on $R$. We claim that for a.e.\ $x\in R\in\mathcal A'$
\begin{equation}\label{signs}
 \abs{D_R(x)}^\theta\le C\,\E\abs{\mu_{m+1}(x)\widetilde S(\mu_1f_1,\dots,\mu_mf_m)(x)}^\theta .
\end{equation}
Fix the signs $\varepsilon_R^1,\dots,\varepsilon_R^m$ first; then $\mu_{m+1}(x)=1+\varepsilon_R^{m+1}$ is fixed, too. Let $\nu_j:=1+\varepsilon_R^j\one_{3R}$. If we replace $\varepsilon_{R'}^j$ by $-\varepsilon_{R'}^j$ for one $j$ and all $R'\ne R$, then $\mu_j-\nu_j$ changes its sign, and the joint distribution of the signs remains the same. Since $\widetilde S$ is linear in the $j$-th variable, the mean of the two values of $\widetilde S$ is the value with $\nu_j$ in place of $\mu_j$. So $\abs{u+v}^\theta\le C(\abs u^\theta+\abs v^\theta)$, applied for $j=1,\dots,m$ one after the other, gives
\[
 \abs{\mu_{m+1}(x)\widetilde S(\nu_1f_1,\dots,\nu_mf_m)(x)}^\theta\le C\,\E'\abs{\mu_{m+1}(x)\widetilde S(\mu_1f_1,\dots,\mu_mf_m)(x)}^\theta,
\]
where $\E'$ is the mean over the signs $\varepsilon_{R'}^j$ with $R'\ne R$. The mean of a product of some of the signs $\varepsilon_R^1,\dots,\varepsilon_R^{m+1}$ is $0$, except for the empty product and for the product of all of them, which is $-1$. Hence $\E\big[\mu_{m+1}(x)\widetilde S(\nu_1f_1,\dots,\nu_mf_m)(x)\big]=\widetilde S(\vec f)(x)-\widetilde S(\one_{3R}\vec f)(x)=D_R(x)$. This is a mean of $2^m$ values, and \eqref{signs} follows.

The function $G$ is bounded and vanishes outside $Q$. Consider a dyadic cube $P\subseteq Q$. If $P\subseteq R\in\mathcal A'$, then $\mu_j=0$ on $3P$ for some $j\le m$ or $\mu_{m+1}=0$ on $P$. If $P$ meets no cube of $\mathcal A'$, then $G=0$ on $P$. Otherwise $P$ strictly contains the cubes of $\mathcal A'$ that meet $P$. So (a) fails for $P$, because the cubes in $\mathcal G$ are maximal, and $\langle G\rangle_{\rho_{m+1},P}\le1$. So for a constant $C$ the coordinates of $\mu_1f_1,\dots,\mu_mf_m$ and the function $(C\beta)^{-1}\mu_{m+1}G$ satisfy \eqref{nor}. By \eqref{signs} and the definition of $N_Q$
\[
 (b\abs Q^\alpha\beta)^\theta\sum_{R\in\mathcal A'}\abs R\le\sum_{R\in\mathcal A'}\int_R\abs{D_RG_R}^\theta\le C\,\E\int_Q\abs{\widetilde S(\mu_1f_1,\dots,\mu_mf_m)\,\mu_{m+1}G}^\theta\le C\,(N_Q\beta)^\theta\abs Q^{1+\alpha\theta},
\]
that is, $b^\theta\sum_{R\in\mathcal A'}\abs R\le C\,N_Q^\theta\abs Q$. With $b:=C'N_Q$ the cubes with (b) have total measure at most $2^{-d-2}\abs Q$. (If $N_Q=0$, we take $b:=0$. Then all integrals in this estimate are zero, but $\int_R\abs{D_RG_R}^\theta>0$ for $R\in\mathcal A'$. So no cube of $\mathcal G$ satisfies (b).)

Let $\mathcal F_Q$ be the set of the maximal dyadic parents of the cubes in $\mathcal G$. Then $\sum_{R\in\mathcal F_Q}\abs R\le\frac12\abs Q$, so $Q\notin\mathcal F_Q$, and (a), (b) fail for all $R\in\mathcal F_Q$ and for all dyadic $R\subseteq Q$ that are contained in no cube of $\mathcal F_Q$. This proves (i).

Let $\alpha\ge0$ and $N^*:=\sup_PN_P$. On $R\in\mathcal F_Q$ we have $a_Q=D_R$. For a.e.\ $x\in Q\setminus\bigcup\mathcal F_Q$ we have $a_Q(x)=\widetilde S(\vec f)(x)$. Let $P\ni x$ be dyadic cubes that shrink to $x$. We write $\one_{3P}f_j=f_j(x)\one_{3P}+r_{j,P}$, where $\langle r_{j,P}\rangle_{p_j,3P}\to0$ for a.e.\ $x$, and expand $\widetilde S(\one_{3P}\vec f)$. Since $S$ is bounded from $L^{\vec p}$ to $L^{p^*}$ and $\frac1p=\frac1{p^*}+\alpha$, the averages $\langle\cdot\rangle_{p^*,P}$ of all terms with one of the functions $r_{j,P}$ tend to zero. The remaining term is $S(\one_{3P},\dots,\one_{3P})\bigotimes_jf_j(x)$, and $\langle S(\one_{3P},\dots,\one_{3P})\rangle_{\theta,P}\le N_P\abs P^\alpha$. As $\theta<\zeta$ and $\theta<p^*$, we get
\[
 \abs{\widetilde S(\vec f)(x)}\le\limsup_{P\to x}\big(C\langle D_P\rangle_{\zeta,P}+C\langle\widetilde S(\one_{3P}\vec f)\rangle_{\theta,P}\big)\le C\,N_Q\abs Q^\alpha\beta+C\,N^*\abs Q^\alpha\prod_{j\le m}\abs{f_j(x)} .
\]
Since (a) fails for these $P$, we have $\abs{f_j(x)}\le a\langle f_j\rangle_{\rho_j,3Q}$ for a.e.\ such $x$, and (ii) follows.
\end{proof}

\subsection{Proof of Theorem \ref{T1} for \texorpdfstring{$p^*\ge p$}{p*>=p}}\label{sec:T1a}
Let $f_j\in L^\infty_c$ and $h_j:=W_jf_j\in L^{p_j}$. For $Q\in\cD$ let $B$ be the smallest ball with the same centre that contains $3Q$, and put $A_{j,Q}:=A_{j,B}$, $\mathbf A_Q:=\bigotimes_jA_{j,Q}$. By Lemma \ref{basic}(iii) there is $\eta>0$ with
\begin{equation}\label{rh}
 \langle\Norm{\mathbf W\mathbf A_Q^{-1}}\rangle_{(1+\eta)q,Q}\le C,\qquad\langle\Norm{A_{j,Q}W_j^{-1}}\rangle_{(1+\eta)t_j,3Q}\le C .
\end{equation}
Choose $\rho_j$, $j\le m$, and $\rho_{m+1}$ so close to $r_j$ and $r_{m+1}$ that $\frac1{\rho_j}>\frac1{p_j}+\frac1{(1+\eta)t_j}$ and $\frac1\zeta<\frac1{p^*}-\frac1{(1+\eta)q}$. Let $N^*:=\sup_{Q\in\cD}N_Q(S)$; by Lemma \ref{lem:NQ} $N^*\le C\,N_S(C)$. Apply Proposition \ref{prop:loc}(ii) for $Q$ to the functions $\one_{3Q}A_{j,Q}f_j$. Since $\widetilde S(A_{1,Q}f_1,\dots,A_{m,Q}f_m)=\mathbf A_Q\widetilde S(\vec f)$, this gives a set $\mathcal F_Q$ of disjoint dyadic cubes $R\subsetneq Q$ with total measure at most $\frac12\abs Q$ and a function $a_Q=\one_Q\widetilde S(\one_{3Q}\vec f)-\sum_{R\in\mathcal F_Q}\one_R\widetilde S(\one_{3R}\vec f)$ with
\[
 \langle\mathbf A_Qa_Q\rangle_{\zeta,Q}\le C\,N^*\abs Q^\alpha\prod_{j\le m}\langle A_{j,Q}f_j\rangle_{\rho_j,3Q},\qquad\langle A_{j,Q}f_j\rangle_{\rho_j,3Q}\le C\langle h_j\rangle_{\tilde\rho_j,3Q},
\]
where $\frac1{\tilde\rho_j}:=\frac1{\rho_j}-\frac1{(1+\eta)t_j}>\frac1{p_j}$. Partition $\R^d$ into cubes $Q'\in\cD$ such that $3Q'$ contains the supports of all $f_j$: take a cube $P_0\in\cD$ that contains these supports, its successive ancestors $P_0\subsetneq P_1\subsetneq\dots$ in $\cD$, and for every $k$ the cubes of the same size as $P_k$ in $P_{k+1}\setminus P_k$. We use the decomposition for every $Q'$, then for all $R\in\mathcal F_{Q'}$, and so on, as in the proof of \cite[Theorem 4.5]{LL}; the cubes of the $k$-th generation in $Q'$ have total measure at most $2^{-k}\abs{Q'}$. This gives a sparse family $\mathcal S\subseteq\cD$ with $\widetilde S(\vec f)=\sum_{Q\in\mathcal S}a_Q$ a.e.; at a.e.\ point only finitely many terms are not zero.

\emph{Case $p^*\le1$.} By \eqref{rh} and H\"older's inequality $\Norm{\mathbf Wa_Q}_{L^{p^*}}\le C\abs Q^{1/p^*}\langle\mathbf A_Qa_Q\rangle_{\zeta,Q}$. As $\frac1{p^*}+\alpha=\sum_j\frac1{p_j}$ and $p\le p^*$,
\begin{align*}
 \Norm{\mathbf W\widetilde S(\vec f)}_{L^{p^*}}&\le\Big(\sum_{Q\in\mathcal S}\Norm{\mathbf Wa_Q}_{L^{p^*}}^{p^*}\Big)^{1/p^*}\le C\,N^*\Big(\sum_{Q\in\mathcal S}\prod_{j\le m}\big(\abs Q^{1/p_j}\langle h_j\rangle_{\tilde\rho_j,3Q}\big)^{p}\Big)^{1/p}\\
 &\le C\,N^*\prod_{j\le m}\Big(\sum_{Q\in\mathcal S}\abs Q\langle h_j\rangle_{\tilde\rho_j,3Q}^{p_j}\Big)^{1/p_j},
\end{align*}
and each factor is at most $C\Norm{h_j}_{L^{p_j}}$, since $\mathcal S$ is sparse and $\tilde\rho_j<p_j$.

\emph{Case $p^*>1$.} For $g\in L^{(p^*)'}$ we have $\int\abs{\mathbf Wa_Q}\abs g\le C\abs Q\langle\mathbf A_Qa_Q\rangle_{\zeta,Q}\langle g\rangle_{a,Q}$ with $\frac1a:=1-\frac1\zeta-\frac1{(1+\eta)q}>\frac1{(p^*)'}$. Now $1+\alpha=\sum_j\frac1{p_j}+\frac1{(p^*)'}\ge1$, and the sum over $Q$ is estimated in the same way.\qed

We have proved more than Theorem \ref{T1} in this case. If $p^*\ge p$ and $N_S(t)<\infty$ for all $t$, then
\begin{equation}\label{supNQ}
 \Norm{\widetilde S}_{L^{\vec p}_{\vec W}\to L^{p^*}_{\mathbf W}}\le C\sup_{Q\in\cD}N_Q(S)
\end{equation}
for exponents $p_{m+1}$, $\rho_j$ as above, where $C$ does not depend on $S$. This will be used in the proof of Theorem \ref{thmoneoff}.

\section{Target exponents \texorpdfstring{$p^*<p$}{p*<p}}\label{sec:neg}
In this section $\alpha<0$, and we put $\frac1\kappa:=-\alpha=\frac1{p^*}-\frac1p$. The numbers $p_{m+1},\rho_j,\gamma,\theta,\zeta$ are as in Section \ref{sec:sparse}, so that $\frac1\theta=\frac1\gamma+\frac1\kappa$. Now local estimates with the constant $N_S(C)$ on every cube are not sufficient, because the resulting sums over sparse families need not converge. We show that the local constants of $S$ belong to $\ell^\kappa$ for every sparse family. If $m=1$ and $S$ is the multiplication by a function $\phi$, then this is an estimate of local norms of $\phi$ by $\Norm\phi_{L^\kappa}$. Random signs are a well-known tool for such sums when $p^*<p$; see \cite[Section 2]{Lue} for embeddings of spaces of analytic functions, and \cite{Hyt} and \cite[Lemma 4.10]{HLS} for commutators. Here we also have to combine the weights that belong to the single cubes.

\subsection{Combining weights on nested cubes}
The results of this subsection do not depend on $\alpha$, and we also use them for $\alpha\ge0$. By \eqref{dec} a tuple $(u_1,\dots,u_{m+1})$ of positive functions with $\prod_ju_j=1$ has a bounded constant if and only if the numbers $\Lambda_{t_j}(\log u_j;P):=\langle e^{\log u_j-\langle\log u_j\rangle_P}\rangle_{t_j,P}$ are bounded uniformly in $j$ and $P$; that is, $u_j^{t_j}\in A_\infty$ for every $j$. By the reverse H\"older inequality for $A_\infty$ weights there are $t_j''>t_j'>t_j$ (in this subsection these are not conjugate exponents), depending only on $d$, $m$, the exponents and $C$, such that $\Lambda_{t_j''}(\log u_j;P)\le C'$ for all $j$ and $P$, where $C'$ depends on the same quantities.

Let $\mathcal T$ be a finite family of cubes, any two of which are nested or disjoint, with $\abs{\bigcup\{R'\in\mathcal T:R'\subsetneq R\}}\le2^{-L}\abs R$ for all $R\in\mathcal T$. Fix a small $c_d>0$ depending on $d$ and let $R^\circ:=\{x\in R:\operatorname{dist}(x,\partial R)\ge c_d\ell(R)\}$ be the inner cube of $R$.

\begin{lemma}\label{lem:comb}
For each $R\in\mathcal T$ let $u^R=(u_1^R,\dots,u_{m+1}^R)$ have constant at most $C_0$. If $L\ge L_0(C_0)$, then for every $\mathcal A\subseteq\mathcal T$ there are $\lambda^R_j>0$ with $\prod_j\lambda_j^R=1$, $R\in\mathcal A$, and $U=(U_1,\dots,U_{m+1})$ with constant at most $C_1(C_0)$ such that
\[
 U_j=\lambda_j^Ru_j^R\quad\text{on }R^\circ\setminus\bigcup\{R'\in\mathcal A:R'\subsetneq R\},\qquad R\in\mathcal A .
\]
\end{lemma}
\begin{proof}
Let $\chi_R$ be smooth, $0\le\chi_R\le1$, $\chi_R=1$ on $R^\circ$, $\chi_R=0$ outside $R$ and at distance at most $\frac12c_d\ell(R)$ from $\partial R$, $\abs{\nabla\chi_R}\le C/\ell(R)$. For $R\in\mathcal A$ let $\widehat R$ be the minimal cube of $\mathcal A$ with $\widehat R\supsetneq R$. We fix $j$ and define functions $v^R$ on $\R^d$, with $v^{\widehat R}:=0$ if there is no $\widehat R$:
\[
 v^R:=v^{\widehat R}+\chi_R\,(g^R-v^{\widehat R}),\qquad g^R:=\log u_j^R+\langle v^{\widehat R}-\log u_j^R\rangle_R .
\]
Let $V(x):=v^{R}(x)$ for the minimal $R\in\mathcal A$ containing $x$ ($V(x):=0$ if there is none), and $U_j:=e^V$, $\lambda_j^R:=\exp\langle v^{\widehat R}-\log u^R_j\rangle_R$. All operations are linear, so the sum over $j$ of the functions $v^R$ is zero, $\prod_j\lambda_j^R=1$ and $\prod_jU_j=1$. We have to bound $\Lambda_{t}(V;P)$, $t=t_j$, for all cubes $P$. Constants $C$ depend on $C_0$ but not on $L$. They are chosen in the order $C_0$, $t'$ and $t''$, the first bound in \eqref{firstb}, $C_b$, $k_0(C_b)$, $L$.

\emph{(i) The functions $v^{R}$ on small cubes.} Let $R_1\supsetneq R_2\supsetneq\dots\supsetneq R_n$ be the cubes of $\mathcal A$ containing $R_n$, let $v^{R_0}:=0$, and let $P\subseteq R_n$ be a cube, $2^{k_i}:=\ell(R_i)/\ell(P)$. Then $k_i\ge k_n+(n-i)L/d$. On $P$ the function $\chi=\chi_{R_i}$ differs from its mean $\chi_P$ by at most $C2^{-k_i}$, and with $b:=g^{R_i}-v^{R_{i-1}}$, which has mean zero on $R_i$,
\[
 v^{R_i}=(1-\chi_P)v^{R_{i-1}}+\chi_Pg^{R_i}+(\chi-\chi_P)b .
\]
Let $C_b$ be a bound for the norm of $b$ in $\operatorname{BMO}(R_i)$. Then $\abs b\le\abs{b-\langle b\rangle_P}+CC_b(k_i+1)$ on $P$. Let $k_i\ge k_0$ with $k_0=k_0(C_b)$ large. By H\"older's inequality with the exponents $1+\varepsilon_i$ and $1+\varepsilon_i^{-1}$, $\varepsilon_i:=2^{-k_i/2}$, and the John--Nirenberg inequality for $C2^{-k_i/2}b$,
\[
 \Lambda_{t}(v^{R_i};P)\le\max\big(\Lambda_{(1+\varepsilon_i)t}(v^{R_{i-1}};P),\,\Lambda_{(1+\varepsilon_i)t}(\log u^{R_i}_j;P)\big)\,\big(1+C(C_b)(k_i+1)2^{-k_i/2}\big).
\]
The same holds, with uniform constants, for all exponents in $[t,t'']$ in place of $t$. We iterate this inequality for $i<n$; then $k_i\ge(n-i)L/d\ge k_0$. If $L$ is large, then $\prod_{i<n}(1+\varepsilon_i)$ is close to $1$ and the product of the last factors for $i<n$ is at most $2$. By induction this gives, for $P\subseteq R_n$ and an exponent $t'>t$,
\begin{equation}\label{firstb}
 \Lambda_{t'}(v^{R_{n-1}};P)\le C,\qquad\Lambda_{t'}(v^{R_n};P)\le C ,
\end{equation}
where the first bound does not depend on $C_b$ and also holds with a slightly larger exponent. For the second one use the inequality once more if $k_n\ge k_0$. If $k_n<k_0$, then $\abs{R_n}\le2^{dk_0}\abs P$, and on $R_n$ the function $v^{R_n}-\langle v^{R_{n-1}}\rangle_{R_n}$ is a convex combination of $v^{R_{n-1}}-\langle v^{R_{n-1}}\rangle_{R_n}$ and $\log u^{R_n}_j-\langle\log u^{R_n}_j\rangle_{R_n}$, whose exponentials have bounded averages in $L^{t'}$ over $R_n$, and whose absolute values have bounded means. The first bound also gives the bound $C_b\le C$ for $b=g^{R_n}-v^{R_{n-1}}$ on $R_n$, which is used for the second bound and in the next steps of the induction.

\emph{(ii) The mean over cubes of $\mathcal A$.} For $R\in\mathcal A$ let $m_R:=\langle v^{\widehat R}\rangle_R$, and let $J$ be the maximum of $\abs R^{-1}\int_Re^{t(V-m_R)}$ over $R\in\mathcal A$, which is finite because $\mathcal A$ is finite. On $R$ the function $v^R-m_R$ is a convex combination of $v^{\widehat R}-m_R$ and $\log u_j^R-\langle\log u_j^R\rangle_R$, so $\int_Re^{t'(v^R-m_R)}\le C\abs R$ by \eqref{firstb}. If $R'$ is a maximal cube of $\mathcal A$ strictly inside $R$, then $m_{R'}=\langle v^R\rangle_{R'}$ and $\int_{R'}e^{tV}\le J\abs{R'}e^{tm_{R'}}\le J\int_{R'}e^{tv^R}$ by Jensen's inequality. These $R'$ have total measure at most $2^{-L}\abs R$. Hence $J\le C+J\,C2^{-cL}$ by H\"older's inequality, and $J\le2C$ if $L$ is large. In the same way $\int_R\abs{V-m_R}\le C\abs R$.

\emph{(iii) All cubes.} Let $P$ be a cube. Note that $v^R$ depends only on the cubes of $\mathcal A$ containing $R$, and that $v^R=v^{\widehat R}$ on every set on which $\chi_R=0$. So for the values on a given set only those cubes of a chain matter whose function $\chi$ does not vanish identically there. Let $A$ be large depending on $d$ and $c_d$, and $L$ large depending on $A$. If $R\in\mathcal A$, $\ell(R)\ge A\ell(P)$ and $5\sqrt d\,P\not\subseteq R$, then $\chi_R=0$ on $5\sqrt d\,P$. So, if only the cubes of side at least $A\ell(P)$ are used, we obtain on $5\sqrt d\,P$ the function $v^{R_n}$, where $R_n$ is the smallest of them with $\chi_{R_n}\not\equiv0$ there (or $0$ if there is none). The other cubes of $\mathcal A$ that meet $P$ have side less than $A\ell(P)$; let $R'$ be the maximal ones among them. They are disjoint. If all of them have side less than $\ell(P)$, they are contained in $3P$; let $v:=v^{R_n}$ and $B:=3P$. If one of them has side at least $\ell(P)$, then all larger cubes of $\mathcal A$ that contain it have side at least $2^{L/d}\ell(P)$. In this case let $B:=(2A+1)\sqrt d\,P$, which contains all $R'$, and $v:=v^{R^*}$, where $R^*$ is the smallest cube of $\mathcal A$ of side at least $2^{L/d}\ell(P)$ with $\chi_{R^*}\not\equiv0$ on $B$ (or $v:=0$); then $B\subseteq R^*$. A cube of $\mathcal A$ that meets $P$ and has side in $[A\ell(P),2^{L/d}\ell(P))$ does not contain $5\sqrt d\,P$, since otherwise it would contain a cube $R'$ of side at least $\ell(P)$ and would have side at least $2^{L/d}\ell(P)$. So its function $\chi$ vanishes there; hence $v=v^{R_n}$ on $5\sqrt d\,P$. In both cases $v^{\widehat{R'}}=v$ on $R'$: this is clear if $\widehat{R'}$ has side at least $2^{L/d}\ell(P)$, and otherwise $\ell(R')<\ell(P)$ and $R'\subseteq3P$. Moreover \eqref{firstb} holds for $v$ on $B$. By (ii) and Jensen's inequality
\[
 \int_Pe^{tV}\le\int_Pe^{tv}+\sum_{R'}C\abs{R'}e^{t\langle v\rangle_{R'}}\le C\int_Be^{tv},\qquad\int_P\abs{V-\langle v\rangle_P}\le C\abs P .
\]
Since $\abs{\langle v\rangle_B-\langle v\rangle_P}\le C$ and, by the second estimate, $\abs{\langle V\rangle_P-\langle v\rangle_P}\le C$, we get $\Lambda_t(V;P)\le C$ from \eqref{firstb}.
\end{proof}

\subsection{The local constants}
Let $\cD$ and the local constants $N_Q=N_Q(S)$ be as in Section \ref{sec:locdec}. We begin with an inequality for polynomials.

\begin{lemma}\label{lem:xi}
Let $0<\theta<\infty$ and $n\in\N$. There is an even number $N$ with the following property. If $\omega$ is a random variable that takes each of the $N$ values $z\in\C$ with $z^N=1$ with probability $\frac1N$, and $\xi:=1+\omega$, then $\xi=0$ with probability $\frac1N$, and
\begin{equation}\label{subh}
 \abs{P(1)}^\theta\le\E\abs{P(\xi)}^\theta\qquad\text{for all complex polynomials $P$ of degree at most $n$.}
\end{equation}
\end{lemma}
\begin{proof}
As $N$ is even, $\omega=-1$ has probability $\frac1N$. With $G(z):=P(1+z)$ the inequality \eqref{subh} says that $\abs{G(0)}^\theta\le\E\abs{G(\omega)}^\theta$. This is a discrete version of the mean value inequality for the subharmonic function $\abs G^\theta$. Let $\Norm G$ be the Euclidean norm of the coefficients of $G$. We may assume that $\Norm G=1$. Let $G=g_0+h$ with $h(0)=0$.

\emph{Small $h$.} Let $\Norm h\le c_0\le\frac12$; then $\abs{g_0}\ge\frac12$, and for $v:=h/g_0$ we have $\abs v\le C\Norm h$ on the unit circle. By Taylor's formula
\[
 \abs{1+v}^\theta\ge1+\theta\operatorname{Re}v+\tfrac{\theta^2}4\abs v^2+\tfrac{\theta(\theta-2)}4\operatorname{Re}(v^2)-C\abs v^3\qquad\text{for }\abs v\le\tfrac12 .
\]
If $N>2n$, then $\E v(\omega)=\E v(\omega)^2=0$ and $\E\abs{v(\omega)}^2=\Norm v^2$. So $\E\abs{1+v(\omega)}^\theta\ge1+\frac{\theta^2}4\Norm v^2-C\Norm v^3\ge1$ if $c_0$ is small, depending only on $\theta$ and $n$. This is the claim for these $G$.

\emph{Large $h$.} Let $\Norm h\ge c_0$. Then $G$ is not constant. Where $GG'\ne0$, we have $\Delta\abs G^\theta=\theta^2\abs G^{\theta-2}\abs{G'}^2>0$. So the mean of $\abs G^\theta$ over the unit circle is strictly larger than $\abs{G(0)}^\theta$, since otherwise $\abs G^\theta$ would be harmonic in the unit disc. The set of these $G$ is compact, and therefore the difference is at least some $c_1>0$. As the functions $\abs G^\theta$ with $\Norm G=1$ are uniformly equicontinuous on the unit circle, the means over the $N$-th roots of unity differ from the means over the circle by at most $c_1$ if $N$ is large.
\end{proof}

\begin{proposition}\label{prop:ellk}
Let $N_S(t)<\infty$ for all $t$. For every sparse family $\mathcal S\subseteq\cD$ we have, with $C$ depending also on the parameter $\eta$ of the family, $\big(\sum_{Q\in\mathcal S}N_Q^\kappa\big)^{1/\kappa}\le C\,N_S(C)$.
\end{proposition}
\begin{proof}
We may assume that $\mathcal S$ is finite and that $N_Q>0$ for all $Q\in\mathcal S$. For each $Q\in\mathcal S$ let $R=R_Q:=(aQ)^\sharp$ with a large $a$ depending on $d$; then $3Q\subseteq R^\circ$ and $\ell(R)\le C\ell(Q)$. Fix $L$ so large that Lemma \ref{lem:comb} applies with the constant $C_0$ below and that the series below converges; then $L$ depends only on $d$, $m$ and the exponents. By the remarks after Lemma \ref{lem:num} with $\epsilon=2^{-L}$ we can split $\mathcal S$ into finitely many families, whose number depends on $L$ and $\eta$, and so we may assume that these cubes belong to one lattice, are different, and form a family $\mathcal T$ as in Lemma \ref{lem:comb}. We write $\varphi_1^R,\dots,\varphi_m^R$ and $\varphi_{m+1}^R=G$ for functions that satisfy \eqref{nor} for $Q$ and almost attain the number $N_Q$, which we denote by $\widetilde N_R$. So by Lemma \ref{lem:NQ}, Lemma \ref{lem:w} and Remark \ref{rem:w} there are $\varepsilon>0$ and tuples $u^R$ with constant at most $C_0$ and
\begin{equation}\label{phiu}
 \int\big(\abs{\varphi_j^R}/u_j^R\big)^{p_j(1+\varepsilon)}\le C\abs R,\qquad1\le j\le m+1 .
\end{equation}

\emph{Random choice of cubes.} Let $\xi$ be the random variable in Lemma \ref{lem:xi} for $n:=m+1$. For every $R\in\mathcal T$ we take a copy $\xi_R$ of $\xi$ and random signs $\varepsilon^1_R,\dots,\varepsilon^m_R$, all of them independent, and we let $\varepsilon_R^{m+1}:=\prod_{j\le m}\varepsilon_R^j$. We say that $R$ is \emph{selected} if $\xi_R=0$. Put
\[
 \Xi_R(x):=\prod_{R'\in\mathcal T,\ x\in R'\subsetneq R}\xi_{R'},\qquad F_j:=\sum_{R\text{ selected}}\varepsilon_R^j\lambda_j^R\,x_R^{\gamma/p_j}\,\Xi_R\,\varphi_j^R\quad(1\le j\le m+1),
\]
with numbers $x_R\ge0$, and with $\lambda_j^R$ and $U$ from Lemma \ref{lem:comb} for the set $\mathcal A$ of selected cubes. At a point $x$ only the minimal selected cube $R(x)$ containing $x$ contributes to $F_j(x)$, and this is the same cube for all $j$. Hence $\abs{F_j}/U_j=x_R^{\gamma/p_j}\abs{\Xi_R}\abs{\varphi_j^R}/u_j^R$ at $x$, with $R=R(x)$. The set of all $x\in R$ that belong to at least $i$ cubes $R'\subsetneq R$ of $\mathcal T$ has measure at most $2^{-iL}\abs R$. Since $\abs\xi\le2$ and $L$ is large, \eqref{phiu} and H\"older's inequality give
\[
 \int(\abs{F_j}/U_j)^{p_j}\le\sum_Rx_R^\gamma\sum_{i\ge0}2^{ip_j}\,C2^{-ciL}\abs R\le C\sum_Rx_R^\gamma\abs R .
\]
As in Proposition \ref{prop:Sb} we conclude, for $X:=S(F_1,\dots,F_m)F_{m+1}$,
\begin{equation}\label{Xest}
 \Norm X_{L^\theta}\le C\,N_S(C)\Big(\sum_Rx_R^\gamma\abs R\Big)^{1/\gamma}.
\end{equation}

\emph{Lower bound.} The random variables take only finitely many values, so the following holds for a.e.\ $x$. Fix $x$ and $R\ni x$, and let
\[
 Y:=x_R\,\Xi_R(x)\varphi_{m+1}^R(x)\,S(\Xi_R\varphi_1^R,\dots,\Xi_R\varphi_m^R)(x) .
\]
We first fix all $\xi_{R'}$, $R'\in\mathcal T$, such that $R(x)=R$. Let $H_j:=\lambda_j^R\,x_R^{\gamma/p_j}\,\Xi_R\,\varphi_j^R$. Then $F_{m+1}(x)=\varepsilon_R^{m+1}H_{m+1}(x)$, and for $j\le m$ the function $\varepsilon_R^jF_j-H_j$ is a linear combination of the signs $\varepsilon_R^j\varepsilon_{R'}^j$, $R'\ne R$, with coefficients that do not depend on the signs. Since $\varepsilon_R^{m+1}=\prod_{j\le m}\varepsilon_R^j$, we have $X(x)=H_{m+1}(x)\,S(\varepsilon_R^1F_1,\dots,\varepsilon_R^mF_m)(x)$. As in the proof of \eqref{signs}, we replace $\varepsilon_{R'}^j$ by $-\varepsilon_{R'}^j$ for all $R'\ne R$, for $j=1,\dots,m$ one after the other, and see that $\abs{H_{m+1}(x)S(H_1,\dots,H_m)(x)}^\theta$ is at most $C$ times the mean of $\abs{X(x)}^\theta$ over the signs. Here $H_{m+1}(x)S(H_1,\dots,H_m)(x)=Y$, since $\prod_j\lambda_j^R=1$ and $\sum_j\gamma/p_j=1$. If $R$ is selected and $R(x)\ne R$, then a smaller selected cube contains $x$, and $Y=0$. Finally $Y$ depends only on the $\xi_{R'}$ with $R'\subsetneq R$, so it is independent of $\xi_R$, and $R$ is selected with a positive probability. Therefore
\begin{equation}\label{Ybound}
 \E\abs Y^\theta\le C\,\E\,\one_{\{R(x)=R\}}\abs{X(x)}^\theta .
\end{equation}

Decomposing the functions $\varphi_j^R$ according to the cubes of the finite family $\mathcal T$ we see that $Y$ is a polynomial of degree at most $m+1$ in every single variable $\xi_{R'}$, $R'\subsetneq R$. If all these variables are equal to $1$, then its value is $x_R\,\varphi^R_{m+1}(x)S(\varphi_1^R,\dots,\varphi_m^R)(x)$. We apply \eqref{subh} to one variable after the other. As the constant in \eqref{subh} is $1$, the number of the variables does not matter, and we get $\abs{x_R\,\varphi^R_{m+1}(x)S(\varphi_1^R,\dots,\varphi_m^R)(x)}^\theta\le\E\abs Y^\theta$. By \eqref{Ybound}
\[
 \sum_{R\ni x}\big|x_R\,\varphi^R_{m+1}(x)S(\varphi_1^R,\dots,\varphi_m^R)(x)\big|^\theta\le C\sum_{R\ni x}\E\,\one_{\{R(x)=R\}}\abs{X(x)}^\theta\le C\,\E\abs{X(x)}^\theta .
\]
 We integrate over $x$ and use \eqref{Xest}. With $y_R:=\abs R^{1/\gamma}x_R$ and $\alpha+\frac1\theta=\frac1\gamma$ this gives
\[
 \Big(\sum_R(\widetilde N_Ry_R)^\theta\Big)^{1/\theta}\le C\,N_S(C)\Big(\sum_Ry_R^\gamma\Big)^{1/\gamma}\qquad\text{for all }y_R\ge0 .
\]
With $y_R:=\widetilde N_R^{\kappa/\gamma}$ and $\frac1\theta=\frac1\gamma+\frac1\kappa$ both sums are equal to $\sum_R\widetilde N_R^\kappa$, and the claim follows.
\end{proof}

\subsection{Proof of Theorem \ref{T1} for \texorpdfstring{$p^*<p$}{p*<p}}\label{sec:T1b}
Let $f_j\in L^\infty_c$ with $h_j:=W_jf_j\in L^{p_j}$, and let $k\in\N$ be large. We use the notation and the choice of the exponents in Section \ref{sec:T1a}. For $Q\in\cD$ with $\ell(Q)>2^{-k}$ apply Proposition \ref{prop:loc} to the functions $\one_{3Q}A_{j,Q}f_j$. As in the proof of \cite[Proposition 4.3]{LL}, let $\mathcal P_Q$ be the partition of $Q$ into the cubes $R\in\mathcal F_Q$ with $\ell(R)\ge2^{-k}$ and the dyadic cubes of side $2^{-k}$ that are not contained in them. By part (i) of the proposition, for the cubes of $\mathcal P_Q$, the function
\[
 a_Q:=\one_Q\widetilde S(\one_{3Q}\vec f)-\sum_{P\in\mathcal P_Q}\one_P\widetilde S(\one_{3P}\vec f)\quad\text{satisfies}\quad\langle\mathbf A_Qa_Q\rangle_{\zeta,Q}\le C\,N_Q\abs Q^\alpha\prod_{j\le m}\langle A_{j,Q}f_j\rangle_{\rho_j,3Q}.
\]
(We may assume that the lattice contains cubes of side $2^{-k}$.) Iteration gives a sparse family $\mathcal S$ of cubes with $\ell(Q)>2^{-k}$ such that
\[
 \widetilde S(\vec f)=\sum_{Q\in\mathcal S}a_Q+L_k(\vec f),\qquad L_k(\vec f):=\sum_{P\in\cD,\ \ell(P)=2^{-k}}\one_P\widetilde S(\one_{3P}\vec f).
\]

\emph{The sum over $\mathcal S$.} As in Section \ref{sec:T1a} one gets for $p^*\le1$, since $1+\alpha p^*=p^*/p$,
\[
 \Big\|\mathbf W\sum_{Q\in\mathcal S}a_Q\Big\|_{L^{p^*}}\le C\Big(\sum_{Q\in\mathcal S}N_Q^{p^*}\prod_{j\le m}\big(\abs Q^{1/p_j}\langle h_j\rangle_{\tilde\rho_j,3Q}\big)^{p^*}\Big)^{1/p^*}\le C\Big(\sum_{Q\in\mathcal S}N_Q^\kappa\Big)^{1/\kappa}\prod_{j\le m}\Norm{h_j}_{L^{p_j}},
\]
because $\frac1{p^*}=\frac1\kappa+\sum_j\frac1{p_j}$, and Proposition \ref{prop:ellk} applies. For $p^*>1$ one uses duality as in Section \ref{sec:T1a}, with $1=\frac1\kappa+\sum_j\frac1{p_j}+\frac1{(p^*)'}$.

\emph{The term $L_k(\vec f)$.} We split the cubes $P$ of side $2^{-k}$ into finitely many classes with disjoint $3P$, and use independent random signs $\varepsilon_P^1,\dots,\varepsilon_P^m$ for the functions $\one_{3P}g_j^P$ and the symmetry argument in the proof of \eqref{signs}. This gives
\begin{equation}\label{Lkest}
 \Big\|\sum_P\one_PS(\one_{3P}g_1^P,\dots,\one_{3P}g_m^P)\Big\|_{L^{p^*}}\le C\,N_S(1)\prod_{j\le m}\Big(\sum_P\Norm{g_j^P}_{L^{p_j}(3P)}^{p_j}\Big)^{1/p_j}
\end{equation}
for scalar functions $g_j^P$. Let $\E_k$ be the conditional expectation for the dyadic cubes of side $2^{-k}$ and $c_k:=\sum_P\one_PS(\one_{3P},\dots,\one_{3P})$. Since $\sum_P\int_{3P}\abs{f_j-\langle f_j\rangle_P}^{p_j}\to0$ as $k\to\infty$, \eqref{Lkest} gives $L_k(\vec f)-c_k\bigotimes_j\E_kf_j\to0$ in $L^{p^*}$, and
\begin{equation}\label{ckest}
 \Norm[\Big]{c_k\prod_{j\le m}\E_kg_j}_{L^{p^*}}\le C\,N_S(1)\prod_{j\le m}\Norm{g_j}_{L^{p_j}}\qquad\text{for scalar }g_j.
\end{equation}

We need a little more integrability of $c_k$ on a ball $B$. Let $E\subseteq B$, $\abs E>0$, and $w_j:=(M\one_E)^\delta$ with a small $\delta>0$ such that $m\delta q<1$ and $\delta p_j<1$ for all $j$. By the theorem of Coifman and Rochberg \cite{CR} $\langle w\rangle_{q,Q}\le C\inf_Q(M\one_E)^{m\delta}$, and $\langle w_j^{-1}\rangle_{t_j,Q}\le(\inf_QM\one_E)^{-\delta}$; so $[\vec w]\le C$ for all $E$. The estimate \eqref{Lkest} also holds with the weights $\vec w$ and with $N_S(C)$ in place of $N_S(1)$. With $g^P_j=1$ for the $P$ that meet $B$, and since $w=1$ a.e.\ on $E$, Kolmogorov's inequality gives, with a ball $B'$ that does not depend on $k$ and $E$,
\[
 \int_E\abs{c_k}^{p^*}\le C_BN_S(C)^{p^*}\prod_{j\le m}\Big(\int_{B'}(M\one_E)^{\delta p_j}\Big)^{p^*/p_j}\le\widetilde C_B\,\abs E^{m\delta p^*},
\]
where $\widetilde C_B$ depends also on $N_S(C)$. Taking $E=B\cap\{\abs{c_k}>\lambda\}$ we see that $c_k$ is bounded in $L^{a}(B)$, uniformly in $k$, for some $a>p^*$.

Let $E_0$ be a bounded set on which all $\Norm{W_j^{\pm1}}$ are bounded. By H\"older's inequality on $E_0$ and since $\E_kf_j\to f_j$ and $\E_k(\one_{E_0}\abs{h_j})\to\abs{h_j}$ in $L^u(E_0)$ for all $u<\infty$,
\begin{align*}
 \limsup_k\Norm[\Big]{\one_{E_0}\mathbf Wc_k\bigotimes_{j\le m}\E_kf_j}_{L^{p^*}}&=\limsup_k\Norm[\Big]{\one_{E_0}c_k\prod_{j\le m}\abs{h_j}}_{L^{p^*}}\\
 &=\limsup_k\Norm[\Big]{\one_{E_0}c_k\prod_{j\le m}\E_k(\one_{E_0}\abs{h_j})}_{L^{p^*}}\le C\,N_S(1)\prod_{j\le m}\Norm{h_j}_{L^{p_j}}
\end{align*}
by \eqref{ckest}. Together this bounds $\Norm{\one_{E_0}\mathbf W\widetilde S(\vec f)}_{L^{p^*}}$ by $C\,N_S(C)\prod_j\Norm{h_j}_{L^{p_j}}$, uniformly in $E_0$.\qed

\section{Dependence on the weight constant}\label{secunif}
\begin{theorem}\label{T0}
Let $T$ be an $m$-linear operator on scalar functions that is bounded from $L^{\vec p}_{\vec w}$ to $L^{p^*}_w$ for every scalar tuple $\vec w\in A_{\vec p,(\vec r,s)}$. Then $N_T(t)<\infty$ for all $t$.
\end{theorem}
In extrapolation theorems such as \cite[Theorem IV.5.19]{GCRF}, and also in \cite{LL}, it is part of the hypothesis that the bounds depend only on the constant of the weight. Theorem \ref{T0} shows that for the operators and classes considered here the two hypotheses are equivalent.

\begin{proof}
We use the functions $u_j$ in \eqref{uw}. Suppose that $N_T(t)=\infty$ for some $t$. For open subsets $V_1,\dots,V_{m+1}$ of $\R^d\cup\{\infty\}$ let $N(t;\vec V)$ be the supremum of $\Norm{\one_{V_{m+1}}T(\vec f)}_{L^{p^*}_w}$ over $[\vec w]\le t$ and $f_j\in L^\infty_c$ that vanish outside $V_j$ and satisfy $\Norm{f_j}_{L^{p_j}_{w_j}}\le1$. The space $\R^d\cup\{\infty\}$ is compact. If every $(x_1,\dots,x_{m+1})$ had neighbourhoods $V_j$ of $x_j$ with $N(t;\vec V)<\infty$, then finitely many products of such neighbourhoods would cover the product space, and decomposing the $f_j$ and the output accordingly we would get $N_T(t)<\infty$. So there are points $x_1,\dots,x_{m+1}\in\R^d\cup\{\infty\}$ such that $N(t;\vec V)=\infty$ for all neighbourhoods $V_j$ of $x_j$. Let $y_1,\dots,y_l$ be the different finite points among them.

We choose by induction on $k\ge1$ cubes $R_k(y_i)$ with centre $y_i$, cubes $R_k^\infty$ with centre $0$, and tuples $u^k=(u_1^k,\dots,u_{m+1}^k)$ with constant at most $Ct$ and functions $f_j^k$. The cubes $R_k(y_i)$ decrease to $y_i$ and are disjoint for different $i$, $R_k^\infty$ increases to $\R^d$, all $R_1(y_i)$ are contained in the inner cube of $R_1^\infty$, and every cube is contained in the inner cube of the next larger one with the same $y_i$ or with $\infty$. The cubes $R_k(y_i)$ and $R^\infty_{k+1}$ will carry the tuple $u^k$, and $R_1^\infty$ the tuple $u^0:=(1,\dots,1)$. The ratios of the sides of consecutive cubes are so large that Lemma \ref{lem:comb} applies to every finite subfamily, with a constant $C_0=C_0(t)$.

For the cubes with index at most $n$ consider the tuple $U$ in Lemma \ref{lem:comb}, and multiply it by constants with product $1$ such that $U=(1,\dots,1)$ on the inner cube of $R_1^\infty$ outside the $R_1(y_i)$. Every cube $R$ is contained in the inner cube of the next larger cube $\widehat R$, and so the function $v^{\widehat R}$ in the proof of the lemma is equal to $\log u_j^{\widehat R}+\log\lambda_j^{\widehat R}$ on $R$. So $\lambda_j^R=\lambda_j^{\widehat R}\exp\langle\log u_j^{\widehat R}-\log u_j^R\rangle_R$, and the normalisation means that the numbers that belong to $R_1^\infty$ are equal to $1$. Hence after this normalisation the numbers $\lambda_j$ that belong to a cube depend neither on $n$ nor on the cubes that are chosen later.

Let the cubes with index at most $k$ and $u^1,\dots,u^{k-1}$ be chosen. The number $\lambda_j$ that belongs to $R_k(y_i)$ is $\exp\langle v-\log u_j^k\rangle_{R_k(y_i)}$, where $v$ is already known. If $\lambda_j^{(k)}$ belongs to $R_k^\infty$, then the number that belongs to $R^\infty_{k+1}$ is $\lambda_j^{(k)}\exp\langle\log u_j^{k-1}-\log u_j^k\rangle_{R_k^\infty}$, by the formula for these numbers in the proof of Lemma \ref{lem:comb}, applied to $R_k^\infty$, and by the normalisation. The norm of $\log u^k_j$ in $\operatorname{BMO}(\R^d)$ is at most $C(t)$. So for all possible choices of $u^k$ the quotient of the numbers $\lambda_j$ for any two of the cubes $R_k(y_1),\dots,R_k(y_l),R^\infty_{k+1}$ is at most $\Gamma_k$, where $\Gamma_k$ is already known. Now choose $\vec w^{\,k}$ with $[\vec w^{\,k}]\le t$, the corresponding tuple $u^k$, and $f_j^k\in L^\infty_c$ with support in the inner cube of $R_k(y_i)$ if $x_j=y_i$, and in $\R^d\setminus R_k^\infty$ if $x_j=\infty$, such that
\[
 \Norm{\one_{V}T(f_1^k,\dots,f_m^k)}_{L^{p^*}_{w^k}}\ge4^k\Gamma_k^{m+1}\prod_{j\le m}\Norm{f_j^k}_{L^{p_j}_{w_j^k}}>0,
\]
where $V$ is the corresponding set for $x_{m+1}$. Since $T$ is bounded for the weights $\vec w^{\,k}$, this remains true with $2^k$ in place of $4^k$ if $f_j^k$ and the output are multiplied by the characteristic function of $(R_{k+1}^\infty)^\circ\setminus\bigcup_iR_{k+1}(y_i)$ while the right-hand side is not changed, provided that $R_{k+1}(y_i)$ is small and $R_{k+1}^\infty$ is large. This is the choice of the cubes with index $k+1$.

For each $n$ let $U^{(n)}$ be the tuple in Lemma \ref{lem:comb} for all cubes with index at most $n$, normalised as above. On the inner cube of $R_n^\infty$ and outside $\bigcup_iR_{n+1}(y_i)$ it does not change if $n$ increases. So the limit $U$ exists, and by Fatou's lemma it has constant at most $C_1$. On the sets where $f_j^k$ and the output are considered, $U_j$ is $u_j^k$ times the corresponding number $\lambda_j$. The product over $j\le m+1$ of these numbers is $1$ if they belong to the same cube, so in general it is at least $\Gamma_k^{-(m+1)}$. Hence for the single tuple $w_j:=U_j^{-1}$, $j\le m$, the norm of $T$ is at least $2^k$ for every $k$. This is a contradiction.
\end{proof}
The theorem is also true for $m$-linear operators with values in a Hilbert space $H$, with $L^{p^*}_w(H)$ in place of $L^{p^*}_w$. The proof is the same, because it uses only that $T$ is linear in every variable and bounded for every single tuple $\vec w$.

\begin{proof}[Proof of Theorem \ref{thmS}]
The exponents in Theorem \ref{thmS} satisfy \eqref{exps} with $p^*=p$. By Theorem \ref{T0} $N_T(t)<\infty$ for all $t$. So (a) follows from \eqref{sparseS}, and (b) from Theorem \ref{T1}.
\end{proof}

\section{Uniform estimates for oscillations and truncations}\label{secosc}
We use the following facts on scalar tuples. They follow from Lemma \ref{basic}(ii) and H\"older's inequality.
\begin{enumerate}[label=(F\arabic*),leftmargin=2.8em]
\item For every $t$ there are $\eta>0$ and $t'$ such that $[\vec w]\le t$ implies $[(w_1^{1+\eta},\dots,w_m^{1+\eta})]\le t'$.
\item If $\vec v\in A_{\vec p,(\vec r,s)}$, then $(v_1^{-\kappa},\dots,v_m^{-\kappa})\in A_{\vec p,(\vec r,s)}$ for small $\kappa>0$. Indeed, for small $\kappa$ the averages of $\prod_jv_j^{-\kappa q}$ are controlled by those of $v_j^{-t_j}$, and those of $v_j^{\kappa t_j}$ by those of $v_j^{q_j}$, and $(\avint_Bv_j^{q_j})^{1/q_j}(\avint_Bv_j^{-t_j})^{1/t_j}\le C$ by Lemma \ref{basic}(ii).
\end{enumerate}

Functions in $L^{p^*}_w$ need not be locally integrable if $\sum_j\frac1{t_j}>1-\frac1{p^*}$. So we cannot approximate $T$ by averaging operators, and we use oscillations in $L^\sigma$ with a small $\sigma$ instead. Let $\frac1\sigma:=\max(1,\frac1{p^*}+\sum_j\frac1{t_j})$, so that $\sigma\le\min(1,p^*)$. For $k\in\N$ let $Q_k(x)$ be the dyadic cube of side $2^{-k}$ containing $x$, and put
\[
 D_kh(x,z):=\one_{Q_k(x)}(z)\big(h(x)-h(z)\big),\qquad O_kh(x):=\Big(\avint_{Q_k(x)}\abs{h(x)-h(z)}^\sigma\ud z\Big)^{1/\sigma}.
\]

\begin{lemma}\label{oscbd}
If $[\vec w]\le t$, then $\Norm{O_kh}_{L^{p^*}_w}\le C(t)\Norm h_{L^{p^*}_w}$ for all $k$.
\end{lemma}
\begin{proof}
It suffices to bound $w(x)(\avint_{Q_k(x)}\abs h^\sigma)^{1/\sigma}$ in $L^{p^*}$. Let $\frac1a:=\sum_j\frac1{t_j}$. Since $\frac1\sigma\ge\frac1{p^*}+\frac1a$, H\"older's inequality gives, for every cube $Q$,
\[
 \Big(\avint_Q\abs h^\sigma\Big)^{1/\sigma}\le\Big(\avint_Q\abs{hw}^{p^*}\Big)^{1/p^*}\Big(\avint_Qw^{-a}\Big)^{1/a}\le\Big(\avint_Q\abs{hw}^{p^*}\Big)^{1/p^*}\prod_j\Big(\avint_Qw_j^{-t_j}\Big)^{1/t_j}.
\]
Multiply by $(\avint_Qw^{p^*})^{1/p^*}\le(\avint_Qw^q)^{1/q}$, take the $p^*$-th power, and sum over the dyadic cubes $Q$ of side $2^{-k}$.
\end{proof}

\begin{lemma}\label{interp}
Let $T$ be $m$-linear with $N_T(t)<\infty$ for all $t$, let $\vec w^{\,0},\vec w^{\,1}\in A_{\vec p,(\vec r,s)}$, $\theta\in(0,1)$ and $w_j=(w_j^0)^{1-\theta}(w_j^1)^\theta$. Let $\mathcal O$ be $h\mapsto\one_Ah$ for a measurable set $A$, or $O_k$. For $\vec u\in A_{\vec p,(\vec r,s)}$ let $\Norm{\mathcal OT}_{\vec u}$ be the smallest constant $K$ such that $\Norm{\mathcal OT(\vec f)}_{L^{p^*}_u}\le K\prod_j\Norm{f_j}_{L^{p_j}_{u_j}}$ for all $\vec f$. Then $\vec w\in A_{\vec p,(\vec r,s)}$ and $\Norm{\mathcal OT}_{\vec w}\le\Norm{\mathcal OT}_{\vec w^{\,0}}^{1-\theta}\Norm{\mathcal OT}_{\vec w^{\,1}}^\theta$.
\end{lemma}
\begin{proof}
The first claim follows from H\"older's inequality. By density, Lemma \ref{oscbd} and $\abs{O_kh}^\sigma\le\abs{O_kh'}^\sigma+\abs{O_k(h-h')}^\sigma$ we may assume that $\varphi_j:=w_jf_j$ is bounded with bounded support, on which all $w^0_j,w^1_j$ are bounded above and below. For $0\le\operatorname{Re}\zeta\le1$ let $f_j^\zeta:=(w^0_j)^{\zeta-1}(w_j^1)^{-\zeta}\varphi_j$, so that $f_j^\theta=f_j$. Each $f_j^\zeta$ is a power series in $\zeta$ with coefficients bounded by $C\Lambda^l/l!$ and supported in a fixed bounded set. Since $T$ is bounded from $L^{\vec p}$ to $L^{p^*}$, we have $T(f_1^\zeta,\dots,f^\zeta_m)=\sum_l\zeta^lh_l$ with $\Norm{h_l}_{L^{p^*}}\le C\Lambda'^l/l!$. Since $\Norm\cdot_{p^*}^{\min(1,p^*)}$ is subadditive, $\sum_l\Norm{l!(2\Lambda')^{-l}h_l}_{p^*}^{\min(1,p^*)}<\infty$, so $\abs{h_l(x)}\le C(x)(2\Lambda')^l/l!$ for a.e.\ $x$. For such $x$ this is an entire function of $\zeta$, bounded by $C(x)e^{2\Lambda'\abs\zeta}$. Consider $\mathcal O=O_k$; the other case is similar and simpler. For a.e.\ $(x,z)$ the function
\[
 G_\zeta(x,z):=w^0(x)^{1-\zeta}w^1(x)^{\zeta}\,D_k[T(f_1^\zeta,\dots,f_m^\zeta)](x,z)
\]
is entire, and $\log\abs{G_\zeta(x,z)}$ grows at most linearly in $\abs\zeta$, which is admissible for the Poisson integral in the strip. Let $\mu_0,\mu_1$ be the harmonic measures of the two boundary lines at $\theta$, normalised to probability measures. So subharmonicity and Jensen's inequality give $\abs{G_\theta}\le g_0^{1-\theta}g_1^\theta$ with $g_i:=(\int\abs{G_{i+\mathrm i\tau}}^\sigma\ud\mu_i(\tau))^{1/\sigma}$, $i=0,1$. By H\"older's inequality in the mixed norm $\Norm G:=\Norm{(2^{kd}\int\abs{G(x,z)}^\sigma\ud z)^{1/\sigma}}_{L^{p^*}_x}$, Fubini's theorem and Minkowski's inequality in $L^{p^*/\sigma}$,
\[
 \Norm{G_\theta}\le\Norm{g_0}^{1-\theta}\Norm{g_1}^\theta\le\sup_\tau\Norm{G_{\mathrm i\tau}}^{1-\theta}\sup_\tau\Norm{G_{1+\mathrm i\tau}}^\theta .
\]
Finally $\Norm{G_\theta}=\Norm{O_kT(\vec f)}_{L^{p^*}_w}$ and $\abs{w_j^if_j^{i+\mathrm i\tau}}=\abs{\varphi_j}=\abs{w_jf_j}$.
\end{proof}

\begin{proposition}\label{keyprop}
Let $T$ satisfy the assumptions of Theorem \ref{T2} below. For $\delta>0$ let $\mathcal S_\delta$ be the family of all measurable sets $A$ with $\abs A\le\delta$ or $A\subseteq\{\abs x\ge1/\delta\}$. Then for every $t$
\begin{gather*}
 \varepsilon_k(t):=\sup\big\{\Norm{O_kT(\vec f)}_{L^{p^*}_w}:\ [\vec w]\le t,\ \Norm{f_j}_{L^{p_j}_{w_j}}\le1\big\}\to0\qquad(k\to\infty),\\
 \sup_{A\in\mathcal S_\delta}N_{\one_AT}(t)\to0\qquad(\delta\to0).
\end{gather*}
\end{proposition}
\begin{proof}
By Theorem \ref{T0}, $N_T(t)<\infty$ for all $t$. Restricting $\widetilde T$ to functions $h_je_1$ we see that $T:L^{\vec p}_{\vec v}\to L^{p^*}_v$ is compact for the scalar tuple $v_j:=\abs{V_je_1}$, $v=\prod_jv_j$, which is in $A_{\vec p,(\vec r,s)}$ by Lemma \ref{basic}(i) with $M_j=e_1e_1^*$. Since $v^q$ is locally integrable and $p^*\le q$, $C_c(\R^d)$ is dense in $L^{p^*}_v$, and $\Norm{O_kh}_{L^{p^*}_v}\to0$ for $h\in C_c(\R^d)$. By Lemma \ref{oscbd} this holds for all $h\in L^{p^*}_v$, uniformly on relatively compact sets. So $\Norm{O_kT}_{\vec v}\to0$. Also $\sup_{A\in\mathcal S_\delta}\Norm{\one_Ah}_{L^{p^*}_v}\to0$ as $\delta\to0$, uniformly on relatively compact sets, so $\sup_{A\in\mathcal S_\delta}\Norm{\one_AT}_{\vec v}\to0$. Now use Lemma \ref{interp} twice: first between $\vec v$ and $\vec v^{\,-\kappa}$ from (F2) with exponents $\frac\kappa{1+\kappa}$ and $\frac1{1+\kappa}$ (the bounds for $\vec v^{\,-\kappa}$ are finite by Theorem \ref{T0} and Lemma \ref{oscbd}), which gives both claims for the tuple $(1,\dots,1)$; and then between this tuple and $(w_j^{1+\eta})_j$ from (F1) with $\theta=\frac1{1+\eta}$. The bounds for $(w_j^{1+\eta})_j$ are uniform in $[\vec w]\le t$ by Lemma \ref{oscbd} and Theorem \ref{T0}.
\end{proof}

\section{A compactness criterion and compactness for matrix weights}\label{seccrit}
In this section we prove the following extrapolation theorem for compactness, with fixed exponents. This is the simplest case of our compactness results. For $p^*=p$ it is contained in Theorem \ref{thmA}, see Proposition \ref{prop:Leb}(ii) and Lemma \ref{Xtensor}(iii), but its proof already shows the main steps, and it will be used in the proof of Theorem \ref{thmD}.

\begin{theorem}\label{T2}
Let $T$ be an $m$-linear operator on scalar functions that is bounded from $L^{\vec p}_{\vec w}$ to $L^{p^*}_w$ for every scalar tuple $\vec w\in A_{\vec p,(\vec r,s)}$. Suppose that $\widetilde T:L^{\vec p}_{\vec V}\to L^{p^*}_{\mathbf V}$ is compact for one tuple of matrix weights $\vec V\in A_{\vec p,(\vec r,s)}$ of some sizes. Then $\widetilde T:L^{\vec p}_{\vec W}\to L^{p^*}_{\mathbf W}$ is compact for all tuples of matrix weights $\vec W\in A_{\vec p,(\vec r,s)}$ of all sizes.
\end{theorem}

Let $\mathbf Y$ be a complete quasi-normed space of measurable functions $\R^d\to\C^N$ such that $\Norm{\phi h}_{\mathbf Y}\le\Norm\phi_\infty\Norm h_{\mathbf Y}$ for scalar $\phi$. For a measurable set $G_1$ we write $\one_{G_1}L^\infty\subseteq\mathbf Y$ if $\Norm{\one_{G_1}h}_{\mathbf Y}\le C_{G_1}\Norm h_{L^\infty}$ for all bounded $h$. We say that the sets with a certain property \emph{cover $\R^d$} if there are countably many of them whose union is $\R^d$ up to a null set.

The following criterion is related to theorems of Riesz--Kolmogorov type. For quasi-Banach function spaces of scalar functions, with oscillations measured in $L^b$ for small $b$, such a theorem is proved in \cite{KL2} under the assumption that a maximal operator is bounded. Without such an assumption the characterisation of relatively compact sets by compactness in measure and uniform absolute continuity of the quasi-norm is proved by Caetano, Gogatishvili and Opic in \cite[Theorem 3.17]{CGO}, see also \cite[Theorem 1.1]{KP}. Here no maximal operator on $\mathbf Y$ is needed, because we estimate the oscillations only on suitable bounded sets.

\begin{proposition}\label{crit}
Let $\mathcal H\subseteq\mathbf Y$. Suppose that
\begin{enumerate}[label=(\alph*)]
\item for every coordinate $\nu$ the space $\R^d$ is covered by the bounded sets $G_0$ with the following property: there is $\tau\in(0,\infty)$ with $\sup_{h\in\mathcal H}\int_{G_0}\abs{h_\nu}^\tau<\infty$ and $\sup_{h\in\mathcal H}\int_{G_0}(O_kh_\nu)^\tau\to0$ as $k\to\infty$;
\item $\omega(\delta):=\sup\{\Norm{\one_Ah}_{\mathbf Y}:h\in\mathcal H,\ A\in\mathcal S_\delta\}\to0$ as $\delta\to0$;
\item the sets $G_1$ with $\one_{G_1}L^\infty\subseteq\mathbf Y$ cover $\R^d$.
\end{enumerate}
Then $\mathcal H$ is relatively compact in $\mathbf Y$.
\end{proposition}
\begin{proof}
\emph{Compactness in measure.} Fix $\nu,G_0,\tau$ and put $\gamma_k:=\sup_{h\in\mathcal H}\int_{G_0}(O_kh_\nu)^\tau$. Let $\mathcal Q$ be the finite set of dyadic cubes $Q$ of side $2^{-k}$ with $\abs{Q\cap G_0}\ge\frac12\abs Q$. For $h\in\mathcal H$ and $Q\in\mathcal Q$, Chebyshev's inequality gives a point $x_Q\in Q\cap G_0$ such that, with $c_Q:=h_\nu(x_Q)$,
\[
 \abs{c_Q}^\tau\le\frac4{\abs{Q\cap G_0}}\int_{Q\cap G_0}\abs{h_\nu}^\tau,\qquad\Big(\avint_Q\abs{c_Q-h_\nu}^\sigma\Big)^{\tau/\sigma}=O_kh_\nu(x_Q)^\tau\le\frac4{\abs{Q\cap G_0}}\int_{Q\cap G_0}(O_kh_\nu)^\tau .
\]
So the numbers $c_Q$ belong to a bounded set, which depends on $k$ and $G_0$, and $\sum_{Q\in\mathcal Q}\abs Q(\avint_Q\abs{c_Q-h_\nu}^\sigma)^{\tau/\sigma}\le8\gamma_k$. The cubes $Q\in\mathcal Q$ with $(\avint_Q\abs{c_Q-h_\nu}^\sigma)^{\tau/\sigma}>\sqrt{\gamma_k}$ have total measure at most $8\sqrt{\gamma_k}$, and in the others $\abs{\{\abs{h_\nu-c_Q}>\lambda\}\cap Q}\le\lambda^{-\sigma}\gamma_k^{\sigma/(2\tau)}\abs Q$. By Lebesgue's density theorem $\abs{G_0\setminus\bigcup\mathcal Q}\to0$ as $k\to\infty$. So on $G_0$ the functions $h_\nu$, $h\in\mathcal H$, can be approximated in measure, uniformly in $h$, by elements of bounded subsets of finite dimensional spaces. Hence $\{h_\nu\}$ is totally bounded on $G_0$ with respect to convergence in measure. By a diagonal argument every sequence in $\mathcal H$ has a subsequence $(h_i)$ which is a Cauchy sequence in measure on every ball.

\emph{Compactness in $\mathbf Y$.} Let $\delta\in(0,1)$ and $B:=B(0,1/\delta)$. By (c) there is a set $G_1\subseteq B$ with $\one_{G_1}L^\infty\subseteq\mathbf Y$ and $\abs{B\setminus G_1}\le\delta$, since this property is preserved under finite unions. Let $\lambda>0$ and $A_{il}:=\{x\in B:\abs{h_i(x)-h_l(x)}>\lambda\}$, so $\abs{A_{il}}\le\delta$ for large $i,l$. Split $\R^d$ into $G_1\setminus A_{il}$ and subsets of $\R^d\setminus B$, $B\setminus G_1$ and $A_{il}$. By (b),
\[
 \Norm{h_i-h_l}_{\mathbf Y}\le C\Norm{\one_{G_1\setminus A_{il}}(h_i-h_l)}_{\mathbf Y}+C\omega(\delta)\le C\,C_{G_1}\lambda+C\omega(\delta).
\]
Choose first $\delta$ small, then $\lambda$ small depending on $\delta$, and then $i,l$ large. So $(h_i)$ is a Cauchy sequence in $\mathbf Y$.
\end{proof}

\begin{proof}[Proof of Theorem \ref{T2}]
Let $\mathbf Y:=L^{p^*}_{\mathbf W}$ and let $\mathcal H$ be the image of the product of the unit balls of $L^{p_j}_{W_j}$ under $\widetilde T$. Let $w_j:=\Norm{W_j^{-1}}^{-1}$ and $w:=\prod_jw_j$. By Lemma \ref{basic}(i) with the identity matrices $M_j$ we have $\vec w\in A_{\vec p,(\vec r,s)}$, and $w_j\abs{f_j}\le\abs{W_jf_j}$. The coordinates of $\widetilde T(\vec f)$ are of the form $T(\pair{f_1,e_{\nu_1}},\dots,\pair{f_m,e_{\nu_m}})$, so by Theorem \ref{T0} and Proposition \ref{keyprop} they are bounded in $L^{p^*}_w$, and their images under $O_k$ tend to zero in $L^{p^*}_w$ uniformly. This gives (a) with $\tau=p^*$ and $G_0=\{\abs x\le N,\ w\ge\frac1N\}$. By Theorem \ref{T1} for $S=\one_AT$ and Proposition \ref{keyprop} we have (b), and (c) holds for $G_1=\{\abs x\le N,\Norm{\mathbf W}\le N\}$.
\end{proof}

\section{Directional spaces and the sparse condition}\label{secdir}
\subsection{Definitions and facts}\label{sec:dirdef}
We use the spaces that were introduced by Nieraeth \cite[Section 3]{Nie}. A $\C^n$-directional Banach function space is a Banach space $\mathbf X$ whose elements are measurable functions $f:\R^d\to\C^n$, with two further properties. First, if $f\in\mathbf X$ and $\phi$ is a bounded scalar function, then $\phi f\in\mathbf X$ and $\Norm{\phi f}_{\mathbf X}\le\Norm\phi_\infty\Norm f_{\mathbf X}$. Second, a measurable function $g$ with $\int\pair{f,g}=0$ for all $f\in\mathbf X$ must be zero. The K\"othe dual $\mathbf X'$ was defined in the introduction. Let $(e_i)$ be the standard basis of $\C^n$. 
In this paper we always assume that $\mathbf X$ and $\mathbf X'$ have the component-wise saturation property of \cite[Section 3]{Nie}, that is,
\begin{equation}\label{satur}
 \text{the sets $E$ with $\one_Ee_i\in\mathbf X$ for all $i$ cover $\R^d$, and so do the sets $E$ with $\one_Ee_i\in\mathbf X'$ for all $i$,}
\end{equation}
in the sense of Section \ref{seccrit}. For instance, for $\mathbf X=L^p_W$ with $1\le p\le\infty$ and a matrix weight $W$ we can take the sets $\{\abs x\le N,\ \Norm W+\Norm{W^{-1}}\le N\}$. In fact \eqref{satur} is not a restriction. For $n=1$ it follows from the other properties, see \cite[Proposition 2.5 and Theorem 3.2]{LoNi}, and the same is true for all $n$ by \cite[Lemmas 10.1 and 10.3]{KLN}; in our proofs we only use \eqref{satur}. The properties in \eqref{satur} are preserved for subsets. So for finitely many spaces the sets with these properties for all of the spaces also cover $\R^d$.

Let $\mathbf Y_1,\dots,\mathbf Y_m$ be directional Banach function spaces over $\C^{n_1},\dots,\C^{n_m}$, and let $\mathbf Y$ be the target space \eqref{introtarget} for these spaces.

\begin{lemma}\label{Xtensor}\leavevmode
\begin{enumerate}[label=(\roman*)]
\item If $\one_{G_0}e_i\in\mathbf Y_j'$ for all $i$ and $j$, then for all coordinates $h_\nu$ of $h\in\mathbf Y$
\begin{equation}\label{locm}
 \int_{G_0}\abs{h_\nu}^{1/m}\le C_{G_0}\Norm h_{\mathbf Y}^{1/m} .
\end{equation}
In particular, if $h_k\to h$ in $\mathbf Y$, then a subsequence converges a.e.
\item If $h_k\to h$ a.e., then $\Norm h_{\mathbf Y}\le\liminf_k\Norm{h_k}_{\mathbf Y}$. The space $\mathbf Y$ is complete, $\Norm{\phi h}_{\mathbf Y}\le\Norm\phi_\infty\Norm h_{\mathbf Y}$ for scalar $\phi$, and the sets $G_1$ with $\one_{G_1}L^\infty\subseteq\mathbf Y$ cover $\R^d$.
\item For $z\in\bigotimes_j\C^{n_j}$ let $\abs z_*$ be the maximum of $\abs{\pair{z,u_1\otimes\dots\otimes u_m}}$ over all unit vectors $u_j\in\C^{n_j}$. This is a norm on $\bigotimes_j\C^{n_j}$. Let $\mathbf Y_j=L^{p_j}_{V_j}$ with matrix weights $V_j$ and $1\le p_j\le\infty$, where $\frac1p:=\sum_j\frac1{p_j}>0$. Then $\Norm h_{\mathbf Y}=\Norm{\,\abs{\mathbf Vh}_*}_{L^p}$. In particular $\mathbf Y=L^p_{\mathbf V}$ with equivalent quasi-norms.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) The coordinate $h_\nu$, $\nu=(\nu_1,\dots,\nu_m)$, is the inner product of $h$ with $e_{\nu_1}\otimes\dots\otimes e_{\nu_m}$. So the estimate is the case $g_j=\one_{G_0}e_{\nu_j}$ of \eqref{introtarget}. The second claim follows because these sets $G_0$ cover $\R^d$.

(ii) The first claim is Fatou's lemma. Let $(h_k)$ be a Cauchy sequence in $\mathbf Y$. By (i) its coordinates converge in $L^{1/m}(G_0)$ for all sets $G_0$ as in (i), so there is a function $h$ such that $h_k\to h$ locally in measure on these sets. Fix $g_j$ in the unit ball of $\mathbf Y_j'$. The functions $\pair{h_k,g_1\otimes\dots\otimes g_m}$ form a Cauchy sequence in $L^{1/m}(\R^d)$, and the limit must be $\pair{h,g_1\otimes\dots\otimes g_m}$. Hence
\[
 \int\abs{\pair{h_k-h,g_1\otimes\dots\otimes g_m}}^{1/m}=\lim_{l\to\infty}\int\abs{\pair{h_k-h_l,g_1\otimes\dots\otimes g_m}}^{1/m}\le\sup_{l\ge k}\Norm{h_k-h_l}_{\mathbf Y}^{1/m} .
\]
The right-hand side does not depend on the $g_j$ and tends to zero, so $h_k\to h$ in $\mathbf Y$. The third claim is clear. For the last one let $\one_{G_1}e_i\in\mathbf Y_j$ for all $i,j$, and let $\abs h\le\one_{G_1}$. By the inequality between the arithmetic and the geometric mean $\abs{\pair{h,g_1\otimes\dots\otimes g_m}}^{1/m}\le\frac1m\sum_j\one_{G_1}\abs{g_j}$, and $\int_{G_1}\abs{g_j}\le\sum_i\Norm{\one_{G_1}e_i}_{\mathbf Y_j}$ if $\Norm{g_j}_{\mathbf Y_j'}\le1$.

(iii) The unit ball of $\mathbf Y_j'=L^{p_j'}_{V_j^{-1}}$ consists of the functions $g_j=\phi_jV_ju_j$ with $\abs{u_j}\le1$ and scalar $\phi_j\ge0$, $\Norm{\phi_j}_{L^{p_j'}}\le1$. For such functions $\abs{\pair{h,g_1\otimes\dots\otimes g_m}}=\phi_1\cdots\phi_m\abs{\pair{\mathbf Vh,u_1\otimes\dots\otimes u_m}}$. For given $\phi_j$ we choose measurable $u_j$ for which the last factor is as close to $\abs{\mathbf Vh}_*$ as we like. So $\Norm h_{\mathbf Y}^{1/m}$ is the supremum of $\int\psi\,\abs{\mathbf Vh}_*^{1/m}$ over all functions $\psi=\prod_j\phi_j^{1/m}$. Since $\sum_j\frac1{mp_j'}=1-\frac1{mp}$, these are exactly the nonnegative functions in the unit ball of $L^{(mp)'}$. Indeed, one inclusion is H\"older's inequality. For the other one take $\phi_j:=\psi^{(mp)'/p_j'}$ if $(mp)'<\infty$, where $\phi_j=1$ if $p_j=1$; if $(mp)'=\infty$, then $p_j=1$ for all $j$, and we take $\phi_j:=\psi$. Hence $\Norm h_{\mathbf Y}^{1/m}$ is the norm of $\abs{\mathbf Vh}_*^{1/m}$ in $L^{mp}$, where $mp\ge1$.
\end{proof}
Most of these facts, and (iii) without the formula for the quasi-norm, are also contained in \cite[Lemma 10.4]{KLN}.

\subsection{The maximal condition and the sparse condition}\label{sec:maxcond}
Let $r_j$, $s$, $\alpha$ satisfy \eqref{offlim}, and let $s_\alpha$ and $\sigma_+$ be as in Section \ref{sec:off}. For exponents $\vec p$ we always write $\frac1{p^*}:=\sum_j\frac1{p_j}-\alpha$. We say that the pairs $(\mathbf X_j,\mathbf Y_j)_j$ satisfy the \emph{sparse condition} if (c) in Theorem \ref{thmopt} holds, that is, if there are $\rho_j>r_j$ and $\zeta\in(\frac1m,s)$ with \eqref{fracsp}. Note that $A_Q^{\vec\rho,\zeta}(\vec f,\vec g)\le C\,A_{Q'}^{\vec\rho,\zeta}(\vec f,\vec g)$ if $Q\subseteq Q'$ and $\abs{Q'}\le C_d\abs Q$.

\begin{lemma}\label{lem:spmax}
Let $-m<\alpha\le0$ and $\frac1\sigma:=1+\frac\alpha m$, so that $\sigma_+=\sigma$. Then \eqref{fracsp} is equivalent to the estimate
\[
 \Norm{M_{\vec\rho,\zeta}(\vec f,\vec g)}_{L^\sigma}\le C\prod_{j=1}^m\Norm{f_j}_{\mathbf X_j}^{1/m}\Norm{g_j}_{\mathbf Y_j'}^{1/m}\qquad(f_j\in\mathbf X_j,\ g_j\in\mathbf Y_j').
\]
For $\alpha=0$ and $\mathbf Y_j=\mathbf X_j$ the sparse condition is the maximal condition in Definition \ref{def:max}.
\end{lemma}
\begin{proof}
Since $(\abs Q^{1+\frac\alpha m})^\sigma=\abs Q$, this is Lemma \ref{lem:num} for the numbers $a_Q:=A_Q^{\vec\rho,\zeta}(\vec f,\vec g)^\sigma$.
\end{proof}
For $\alpha=0$, $\rho_j=r_j$ and $\zeta=s$ such an equivalence is contained in \cite[Theorem 1.6]{KLN}, and for scalar functions and $s>1$ in \cite[Theorem 1.4]{Cao}.

The next proposition contains the main examples. For $\alpha_1=\dots=\alpha_m=0$ the sufficiency of the conditions on the weights in (ii) and (iii) is also contained in \cite[Theorem 1.8 and Proposition 11.6]{KLN}, where it is shown that they are necessary, too. The estimate in (i) for $\rho_j=r_j$ and $\zeta=s$, in terms of reducing matrices, is \cite[Lemma 9.2]{KLN}; we need larger exponents, and as the proof is short, we include it.

\begin{proposition}\label{prop:Leb}
Let \eqref{offlim} hold, let $r_j<p_j\le\infty$ and $\frac1s<\frac1{p^*}<m$, and let $\vec W\in A_{\vec p,(\vec r,s_\alpha)}$ be a tuple of matrix weights.
\begin{enumerate}[label=(\roman*)]
\item Let $\frac1\kappa:=1-\frac1{mp^*}$. There are $\rho_j>r_j$, $\zeta\in(\frac1m,s)$, $0<a_j<p_j$, $0<b<\kappa$ and $C$ such that for all measurable $f_j,g_j$ and all cubes $Q$
\[
 A_Q^{\vec\rho,\zeta}(\vec f,\vec g)\le C\prod_{j=1}^m\langle W_jf_j\rangle_{a_j,Q}^{1/m}\,\Big\langle\prod_{j=1}^m\abs{W_j^{-1}g_j}^{1/m}\Big\rangle_{b,Q} .
\]
\item Let $\alpha_j$ be real numbers with $\sum_j\alpha_j=\alpha$ and $\frac1{p_j^*}:=\frac1{p_j}-\alpha_j\in[0,1]$ for all $j$. Then the pairs $\mathbf X_j=L^{p_j}_{W_j}$, $\mathbf Y_j=L^{p_j^*}_{W_j}$ satisfy the sparse condition. In particular, for $\alpha=0$ the spaces $L^{p_1}_{W_1},\dots,L^{p_m}_{W_m}$ satisfy the maximal condition.
\item Let $\alpha\ge0$ and $p_j<\infty$ for all $j$, let $\alpha_j\ge0$ with $\sum_j\alpha_j=\alpha$ and $\frac1{p_j^*}:=\frac1{p_j}-\alpha_j>0$, and let $1\le b_j\le\infty$. Then the pairs of the matrix weighted Lorentz spaces $\mathbf X_j=\{f:\abs{W_jf}\in L^{p_j,b_j}\}$ and $\mathbf Y_j=\{f:\abs{W_jf}\in L^{p_j^*,b_j}\}$, with equivalent norms, satisfy the sparse condition. In particular, for $\alpha=0$ the spaces $\mathbf X_1,\dots,\mathbf X_m$ satisfy the maximal condition.
\end{enumerate}
\end{proposition}
\begin{proof}
(i) Let $\frac1{t_j}:=\frac1{r_j}-\frac1{p_j}$ and $\frac1q:=\frac1{p^*}-\frac1s$; then $t_j\in[1,\infty)$ and $q\in(0,\infty)$. Let $\eta$ be as in Lemma \ref{basic}(iii). For $x\in Q$ let $K_j(x)$ be the average of $\Norm{W_j(x)W_j(\cdot)^{-1}}$ over $Q$ with the exponent $(1+\eta)t_j$. By that lemma $\langle\prod_jK_j\rangle_{(1+\eta)q,Q}\le C$. We have
\[
 \abs{\pair{f_j(y),g_j(x)}}\le\Norm{W_j(x)W_j(y)^{-1}}\,\abs{W_jf_j(y)}\,\abs{W_j^{-1}g_j(x)} .
\]
Choose $\rho_j>r_j$ so close to $r_j$ that $\frac1{a_j}:=\frac1{\rho_j}-\frac1{(1+\eta)t_j}>\frac1{p_j}$, and $\zeta<s$ so close to $s$ that $\frac1\zeta+\frac1{(1+\eta)q}<\frac1s+\frac1q=\frac1{p^*}$. Let $\frac1\tau:=1-\frac1{m\zeta}$ and $\frac1b:=\frac1\tau-\frac1{m(1+\eta)q}$; so $\frac1b>\frac1\kappa$. H\"older's inequality in $y$ and then in $x$ gives
\[
 A_Q^{\vec\rho,\zeta}(\vec f,\vec g)\le\prod_j\langle W_jf_j\rangle_{a_j,Q}^{1/m}\,\Big\langle\prod_jK_j^{1/m}\abs{W_j^{-1}g_j}^{1/m}\Big\rangle_{\tau,Q}\le C\prod_j\langle W_jf_j\rangle_{a_j,Q}^{1/m}\,\Big\langle\prod_j\abs{W_j^{-1}g_j}^{1/m}\Big\rangle_{b,Q}.
\]

(ii) Let $f_j\in\mathbf X_j$, $g_j\in\mathbf Y_j'=L^{(p_j^*)'}_{W_j^{-1}}$ and $k:=\prod_j\abs{W_j^{-1}g_j}^{1/m}$. As $\frac1\kappa=\sum_j\frac1{m(p_j^*)'}$, we have $\Norm k_{L^\kappa}\le\prod_j\Norm{g_j}_{\mathbf Y_j'}^{1/m}$. Since $1+\frac\alpha m=\sum_j\frac1{mp_j}+\frac1\kappa$, (i) gives
\[
 \abs Q^{1+\frac\alpha m}A_Q^{\vec\rho,\zeta}(\vec f,\vec g)\le C\prod_j\big(\abs Q^{1/p_j}\langle W_jf_j\rangle_{a_j,Q}\big)^{1/m}\,\abs Q^{1/\kappa}\langle k\rangle_{b,Q} .
\]
For a sparse family $\mathcal S$ we have $\sum_{Q\in\mathcal S}\abs Q\langle k\rangle_{b,Q}^\kappa\le C\Norm k_{L^\kappa}^\kappa$, because $b<\kappa<\infty$. In the same way $\sum_{Q\in\mathcal S}\abs Q\langle W_jf_j\rangle_{a_j,Q}^{p_j}\le C\Norm{f_j}_{\mathbf X_j}^{p_j}$ if $p_j<\infty$, and if $p_j=\infty$, then we use $\langle W_jf_j\rangle_{a_j,Q}\le\Norm{f_j}_{\mathbf X_j}$. Since $\sum_j\frac1{mp_j}+\frac1\kappa=1+\frac\alpha m\ge\frac1{\sigma_+}$, H\"older's inequality for sums gives \eqref{fracsp}.

(iii) Let $\mathcal S$ be a sparse family. By (i) and since the sets $E_Q$ are disjoint, the left-hand side of \eqref{fracsp}, where now $\sigma_+=1$, is at most
\[
 C\int_{\R^d}\Big(\prod_{j=1}^m(M_j\abs{W_jf_j})^{1/m}\Big)(Mk^b)^{1/b},\qquad M_jh(x):=\sup_{Q\ni x}\abs Q^{\alpha_j}\langle h\rangle_{a_j,Q},
\]
with $k$ as in (ii). The K\"othe dual of $\mathbf Y_j$ is $\{g:\abs{W_j^{-1}g}\in L^{(p_j^*)',b_j'}\}$ with an equivalent norm. So by H\"older's inequality for Lorentz spaces $k\in L^{\kappa,b_0}$ with $\frac1{b_0}:=\sum_j\frac1{mb_j'}$. The operator $h\mapsto(M\abs h^b)^{1/b}$ is bounded on $L^{\kappa,b_0}$, because $b<\kappa<\infty$, and the fractional maximal operator $M_j$ is bounded from $L^{p_j,b_j}$ to $L^{p_j^*,b_j}$, because $a_j<p_j$. Since $\sum_j\frac1{mp_j^*}+\frac1\kappa=1$ and $\sum_j\frac1{mb_j}+\frac1{b_0}=1$, the claim follows from H\"older's inequality for Lorentz spaces. 
For the facts on Lorentz spaces that we used see \cite[Section IV.4]{BeSh} and \cite{ONe}.
\end{proof}

For scalar functions there is a simple sufficient condition for each single space, see also \cite[Proposition 11.5]{KLN}. Let $n_1=\dots=n_m=1$, $r_j=1$ and $s=\infty$, and suppose that for some $\rho>1$ the operator $f\mapsto(M\abs f^\rho)^{1/\rho}$ is bounded on $\mathbf X_j$ and on $\mathbf X_j'$ for all $j$. Then the maximal condition holds. Indeed, let $\rho_j:=\rho$, and let $\zeta$ be so large that $\tau\le\rho$ for $\frac1\tau=1-\frac1{m\zeta}$. By H\"older's inequality $A_Q^{\vec\rho,\zeta}(\vec f,\vec g)\le\prod_j(\langle f_j\rangle_{\rho,Q}\langle g_j\rangle_{\rho,Q})^{1/m}$, and therefore
\[
 \int M_{\vec\rho,\zeta}(\vec f,\vec g)\le\prod_{j=1}^m\Big(\int(M\abs{f_j}^\rho)^{1/\rho}(M\abs{g_j}^\rho)^{1/\rho}\Big)^{1/m}\le C\prod_{j=1}^m\Norm{f_j}_{\mathbf X_j}^{1/m}\Norm{g_j}_{\mathbf X_j'}^{1/m} .
\]
For example, this applies to the variable Lebesgue spaces $L^{p_j(\cdot)}(\R^d)$ if the exponents are log-H\"older continuous, locally and at infinity, with $1<\inf p_j(\cdot)\le\sup p_j(\cdot)<\infty$, see \cite[Theorem 4.3.8]{DHHR}.

\subsection{Characteristic functions of cubes}\label{sec:cubes}
For the proofs of Theorems \ref{thmone} and \ref{thmoneoff} we need some information on the norms of characteristic functions. In this subsection $\alpha\ge0$, and the pairs $(\mathbf X_j,\mathbf Y_j)_j$ satisfy the sparse condition with the exponents $\rho_j>r_j$ and $\zeta<s$. We fix unit vectors $v_j\in\C^{n_j}$ and put for measurable sets $G$
\[
 \mu_j(G):=\Norm{\one_Gv_j}_{\mathbf X_j'},\qquad\nu_j(G):=\Norm{\one_Gv_j}_{\mathbf Y_j'} .
\]
By \eqref{satur} for $\mathbf X_j$ and $\mathbf Y_j$ these numbers are positive if $\abs G>0$. We assume that \eqref{relone} holds for $\mathbf X_j,\mathbf Y_j$ in place of $\mathbf Z_j,\mathbf U_j$, that is, $\prod_j\nu_j(E)\le C_0\abs E^\alpha\prod_j\mu_j(E)$ for all bounded sets $E$ of positive measure.
For $\alpha=0$ and $\mathbf Y_j=\mathbf X_j$ we have $\nu_j=\mu_j$, and this is trivial. Constants depend only on $d,m,n_j$, the exponents, $C_0$ and the constant in \eqref{fracsp}; additional parameters are indicated.

\begin{lemma}\label{nu}
Let $Q$ be a cube.
\begin{enumerate}[label=(\roman*)]
\item The numbers $\mu_j(Q)$ and $\nu_j(Q)$ are finite, and $\mu_j(Q)\le C_\eta\,\mu_j(G)$ if $G\subseteq Q$ and $\abs G\ge\eta\abs Q>0$.
\item If $\Norm f_{\mathbf X_j}\le1$, then $\abs Q\langle\pair{f,v_j}\rangle_{\rho_j,Q}\le C\,\mu_j(Q)$.
\item Let $f_j\in\mathbf X_j$ with $\pair{f_j,v_j}\ne0$, $1\le j\le m$. There is $c>0$, which depends on these functions, such that for all cubes $Q$ with centre $c_Q$ and for $L:=1+\ell(Q)+\abs{c_Q}$
\[
 \prod_{j=1}^m\nu_j(Q)\ge c\,\abs Q^{m-\frac1\zeta}\,L^{d\left(\frac1\zeta+\alpha-\sum_j\frac1{\rho_j}\right)} .
\]
\end{enumerate}
\end{lemma}
\begin{proof}
Let $f_j\in\mathbf X_j$, let $G\subseteq Q$ be a set of positive measure with $\nu_j(G)<\infty$ for all $j$, and let $g_j:=\one_Gv_j/\nu_j(G)$. Since $\frac m\tau=m-\frac1\zeta$ for $\frac1\tau=1-\frac1{m\zeta}$, we have
\[
 A_Q^{\vec\rho,\zeta}(\vec f,\vec g)^m=\Big(\frac{\abs G}{\abs Q}\Big)^{m-\frac1\zeta}\prod_{j=1}^m\frac{\langle\pair{f_j,v_j}\rangle_{\rho_j,Q}}{\nu_j(G)} .
\]
So \eqref{fracsp} for the family $\{Q\}$ gives
\begin{equation}\label{QG}
 \abs Q^{m+\alpha}\Big(\frac{\abs G}{\abs Q}\Big)^{m-\frac1\zeta}\prod_{j=1}^m\langle\pair{f_j,v_j}\rangle_{\rho_j,Q}\le C\prod_{j=1}^m\nu_j(G)\Norm{f_j}_{\mathbf X_j}.
\end{equation}
By definition $\mu_j(Q)$ is the supremum of $\int_Q\abs{\pair{f,v_j}}\le\abs Q\langle\pair{f,v_j}\rangle_{\rho_j,Q}$ over all $f$ with $\Norm f_{\mathbf X_j}\le1$.

(i) By \eqref{satur} for $\mathbf Y_j$ there is $G'\subseteq G$ with $\abs{G'}\ge\frac12\abs G$ and $\nu_j(G')<\infty$ for all $j$. We use \eqref{QG} for $G'$, take the supremum over the $f_j$, and then use \eqref{relone} for $E=G'$. This gives
\[
 \abs Q^\alpha\prod_j\mu_j(Q)\le C_\eta\prod_j\nu_j(G')\le C_\eta\abs Q^\alpha\prod_j\mu_j(G') .
\]
All factors are positive and the product in the middle is finite. So all $\mu_j(Q)$ are finite, and since $\mu_l(G')\le\mu_l(Q)$ for $l\ne j$, the second claim follows. By \eqref{relone} for $E=Q$ all $\nu_j(Q)$ are finite.

(ii) Let $f_j:=f$, and for $l\ne j$ choose $f_l$ with $\Norm{f_l}_{\mathbf X_l}\le1$ and $\int_Q\abs{\pair{f_l,v_l}}\ge\frac12\mu_l(Q)$. The claim follows from \eqref{QG} with $G=Q$ and \eqref{relone} for $E=Q$.

(iii) There is a ball $B$ with centre $0$ on which none of the functions $\pair{f_j,v_j}$ is zero. For every $Q$ there is a cube $Q^+\supseteq Q\cup B$ with $\ell(Q^+)=C_BL$, where $C_B$ depends on $B$. As $\langle\pair{f_j,v_j}\rangle_{\rho_j,Q^+}\ge c\abs{Q^+}^{-1/\rho_j}$, the claim follows from \eqref{QG} with $Q^+$ and $Q$ in place of $Q$ and $G$.
\end{proof}

\subsection{Scalar weights and the extension of operators}\label{sec:ext}
Let \eqref{offlim} hold. We call $\vec p$ \emph{admissible} if $r_j\le p_j\le\infty$ for all $j$ and $\frac1{p^*}\ge\frac1s$, and \emph{strictly admissible} if $r_j<p_j<\infty$ for all $j$ and $\frac1{p^*}>\frac1s$. In both cases
\[
 \frac1{t_j}:=\frac1{r_j}-\frac1{p_j},\qquad\frac1q:=\frac1{p^*}-\frac1s
\]
are the exponents in the class $A_{\vec p,(\vec r,s_\alpha)}$, and
\begin{equation}\label{sumt}
 \frac1{p^*}+\sum_j\frac1{t_j}=\sum_j\frac1{r_j}-\alpha,\qquad\frac1q+\sum_j\frac1{t_j}=\sum_j\frac1{r_j}-\alpha-\frac1s>0 .
\end{equation}
If $\vec p$ is strictly admissible, then \eqref{exps} holds, with $s_\alpha$ in place of $s$, because $\frac1{t_j}\le1-\frac1{p_j}$ and $\frac1s\ge0$. By \eqref{offlim} there are strictly admissible exponents with $\frac1{p^*}<m$, because $\frac1{p^*}$ takes all values between $-\alpha$ and $\sum_j\frac1{r_j}-\alpha$ if $r_j<p_j<\infty$, and we have $-\alpha<m$ and $\frac1s<m$.

The next lemma replaces the individual functions in the spaces $\mathbf X_j$ by functions in weighted Lebesgue spaces with scalar weights.

\begin{lemma}\label{lem:fw}
Let the pairs $(\mathbf X_j,\mathbf Y_j)_j$ satisfy the sparse condition, and let $\vec p$ be strictly admissible. There are $p_{m+1}\in(0,\infty)$ and $C$, and for every bounded set $G$ of positive measure with $\one_Ge_i\in\mathbf Y_j'$ for all $i$ and $j$ a number $C_G$, with the following property. Let $f_j,f_j'\in\mathbf X_j$ have norm at most $1$, and let $F_j\ne0$ be measurable with $0\le F_j\le\abs{f_j}+\abs{f_j'}$. Then there is a scalar tuple $\vec w$ with $[\vec w]_{\vec p,(\vec r,s_\alpha)}\le C$ and
\[
 \Big(\prod_{j=1}^m\Norm{F_j}_{L^{p_j}_{w_j}}\Big)\Norm{\one_Gw^{-1}}_{L^{p_{m+1}}}\le C_G .
\]
\end{lemma}
\begin{proof}
Let $\rho_j$ and $\zeta$ be the exponents in \eqref{fracsp}. Let $Q\supseteq G$ be a cube. We use \eqref{fracsp} for the family $\{Q\}$ and functions $g_j=\one_Ge_{i_j}$. With $\frac1\tau=1-\frac1{m\zeta}$ the $m$-th power of the left-hand side is $\abs Q^{m+\alpha}(\abs G/\abs Q)^{m-\frac1\zeta}\prod_j\langle\pair{f_j,e_{i_j}}\rangle_{\rho_j,Q}$. Summing over the $i_j$ we get $\prod_j\langle f_j\rangle_{\rho_j,Q}\le C_G\abs Q^{-\frac1\zeta-\alpha}$. This is also true if some of the $f_j$ are replaced by $f_j'$, and so
\begin{equation}\label{locgr}
 \prod_{j=1}^m\langle F_j\rangle_{\rho_j,Q}\le C_G\abs Q^{-\frac1\zeta-\alpha}\qquad\text{for all cubes }Q\supseteq G .
\end{equation}
Let $r_j<\bar\rho_j<\rho_j$ for $j\le m$. Choose $p_{m+1}$ so small that in \eqref{gamrho} $\frac1\gamma\ge\sum_{j\le m}\frac1{\rho_j}$; here $t_{m+1}=q$. We have $\frac1\gamma=\frac1{p^*}+\alpha+\frac1{p_{m+1}}$ and $\frac1{r_{m+1}}=\frac1{p_{m+1}}+\frac1{p^*}-\frac1s$. Since $\zeta<s$, there is $\bar\rho_{m+1}>r_{m+1}$ with
\[
 \kappa_0:=\frac1\zeta+\alpha+\frac1{\bar\rho_{m+1}}>\frac1\gamma .
\]
Let $M'$ be the function $M_{\vec\rho}(F_1,\dots,F_m,\one_G)$ for the exponents $\bar\rho_1,\dots,\bar\rho_{m+1}$. We claim that $\Norm{M'}_{L^\gamma}\le C_G$. Let $Q_0\supseteq G$ be a cube with $\ell(Q_0)\ge1$. Cubes that do not meet $G$ do not contribute. If $x\in2Q_0$, then the cubes $Q\ni x$ with $\ell(Q)\le\ell(Q_0)$ contribute at most $\prod_{j\le m}M(\one_{5Q_0}F_j^{\bar\rho_j})(x)^{1/\bar\rho_j}$. By the maximal theorem and H\"older's inequality the norm of this product in $L^b$, $\frac1b:=\sum_{j\le m}\frac1{\rho_j}$, is at most $C\prod_j\Norm{\one_{5Q_0}F_j}_{L^{\rho_j}}$. All factors are finite, because no $F_j$ is zero and \eqref{locgr} holds for all large cubes. So \eqref{locgr} for the cube $5Q_0$ shows that the product is at most $C_G$. Moreover $\gamma\le b$. All other cubes $Q\ni x$ that meet $G$ satisfy $\abs Q\ge c(1+\abs x)^d$ and $G\subseteq CQ$, with constants that depend on $G$. By \eqref{locgr} for $CQ$ they contribute at most
\[
 C_G\abs Q^{-\frac1\zeta-\alpha}\abs Q^{-\frac1{\bar\rho_{m+1}}}=C_G\abs Q^{-\kappa_0}\le C_G(1+\abs x)^{-d\kappa_0} .
\]
Since $\kappa_0\gamma>1$, the claim follows. By Lemma \ref{lem:w} there are functions $u_1,\dots,u_{m+1}$ for $F_1,\dots,F_m,\one_G$. We take $w_j:=u_j^{-1}$ for $j\le m$; so $w=u_{m+1}$.
\end{proof}

Let $S$ be an $m$-linear operator on scalar functions such that for some strictly admissible $\vec p$ we have $N_S(t)<\infty$ for all $t$. If the sparse condition holds, then we can define $\widetilde S(\vec f)$ for all $f_j\in\mathbf X_j$. For operators with bounds for all matrix weights such an extension is constructed in \cite[Proposition 13.1]{KLN}; here scalar weights are sufficient. By Lemma \ref{lem:fw} there is a scalar tuple $\vec w\in A_{\vec p,(\vec r,s_\alpha)}$ with $\abs{f_j}\in L^{p_j}_{w_j}$ for all $j$ (if $f_j=0$ for some $j$, then we put $\widetilde S(\vec f):=0$). As $S$ is bounded from $L^{\vec p}_{\vec w}$ to $L^{p^*}_w$, the function $\widetilde S(\vec f)$ is defined by continuity, and for the truncations $f_j^N:=\one_{\{\abs x\le N,\,\abs{f_j}\le N\}}f_j$ we have
\begin{equation}\label{trunc}
 \widetilde S(f_1^N,\dots,f_m^N)\to\widetilde S(f_1,\dots,f_m)\quad\text{a.e.\ for a subsequence }N\to\infty .
\end{equation}
So the definition does not depend on $\vec w$ and $\vec p$. If $f_j,f_j'\in\mathbf X_j$, then there is a tuple $\vec w$ for $\abs{f_j}+\abs{f_j'}$ in place of $\abs{f_j}$, and hence $\widetilde S$ is $m$-linear on $\vec{\mathbf X}$.

\begin{lemma}\label{lem:ext}
Let the sparse condition hold and let $S$ be as above.
\begin{enumerate}[label=(\roman*)]
\item If $\Norm{\widetilde S(\vec f)}_{\mathbf Y}\le K\prod_j\Norm{f_j}_{\mathbf X_j}$ for all $f_j\in\mathbf X_j\cap L^\infty_c$, then this holds for all $f_j\in\mathbf X_j$.
\item If the set of all $\widetilde S(\vec f)$ with $f_j\in\mathbf X_j\cap L^\infty_c$ and $\Norm{f_j}_{\mathbf X_j}\le1$ is relatively compact in $\mathbf Y$, then $\widetilde S:\vec{\mathbf X}\to\mathbf Y$ is compact.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) follows from \eqref{trunc} and Lemma \ref{Xtensor}(ii). For (ii) let $\Norm{f_j}_{\mathbf X_j}\le1$. Then a subsequence of the functions in \eqref{trunc} converges in $\mathbf Y$, and by Lemma \ref{Xtensor}(i) the limit is $\widetilde S(\vec f)$. So $\widetilde S(\vec f)$ is in the closure of the set in (ii).
\end{proof}

\section{The proofs of the main results}\label{secjoint}
In this section we first pass from the exponents in the assumptions on $T$ to strictly admissible ones. Then we prove Theorem \ref{thmopt}. It contains Theorems \ref{thmA} and \ref{thmnec}, and it is used in the proofs of Theorems \ref{thmeq} and \ref{thmD}. After that we prove Theorems \ref{thmone} and \ref{thmoneoff}. The last two subsections concern the exponents in the sparse condition and exponents $r_j<1$.

\subsection{Change of exponents for scalar functions}\label{sec:change}
In this subsection $r_j\in[1,\infty)$, $s\in(0,\infty]$, and $\alpha$ is a real number with $\sum_j\frac1{r_j}-\alpha>\frac1s$. We use the notation of Section \ref{sec:ext}, which does not depend on the other conditions in \eqref{offlim}. So \eqref{sumt} holds for all admissible $\vec p$, where $p_j$, $t_j$, $q$ and $p^*$ may be infinite. In the assumptions on $T$ we allow all admissible exponents. The next proposition reduces this to strictly admissible ones. If the bounds are uniform in the constant of the weights, then for $\alpha=0$ (i) is contained in \cite[Theorem 2.2]{Nie1}. Here they may depend on the weights themselves, and as in the argument of Rubio de Francia \cite{RdF} we construct one tuple of weights for sums of functions.

\begin{proposition}\label{infexp}
Let $T$ be an $m$-linear operator on scalar functions that is bounded from $L^{\vec p}_{\vec w}$ to $L^{p^*}_w$ for one admissible $\vec p$ and all scalar $\vec w\in A_{\vec p,(\vec r,s_\alpha)}$.
\begin{enumerate}[label=(\roman*)]
\item Let $\vec p_1$ be strictly admissible. Then $T$ is bounded from $L^{\vec p_1}_{\vec w}$ to $L^{p_1^*}_w$ for all scalar $\vec w\in A_{\vec p_1,(\vec r,s_\alpha)}$. If $N_T$ is defined with the exponents $\vec p_1$, then $N_T(t)<\infty$ for all $t$.
\item Suppose that $\widetilde T$ is compact from $L^{\vec p_0}_{\vec V}$ to $L^{p_0^*}_{\mathbf V}$ for one admissible $\vec p_0$ and one tuple of matrix weights $\vec V\in A_{\vec p_0,(\vec r,s_\alpha)}$ of some sizes. Then $T$ is compact from $L^{\vec p_2}$ to $L^{p_2^*}$ for every strictly admissible $\vec p_2$.
\end{enumerate}
\end{proposition}
\begin{proof}[Proof of \textup{(i)}]
Let $\frac1{t_{1,j}}:=\frac1{r_j}-\frac1{p_{1,j}}$ and $\frac1{q_1}:=\frac1{p_1^*}-\frac1s$. Suppose that $T$ is not bounded from $L^{\vec p_1}_{\vec w}$ to $L^{p_1^*}_w$ for some $\vec w\in A_{\vec p_1,(\vec r,s_\alpha)}$. Choose $p_{m+1}\in(0,\infty)$ so small that
\[
 \frac1e:=\frac1\theta-\frac1{p_1^*}>0\qquad\text{for}\qquad\frac1\theta:=\frac1{p^*}+\frac1{p_{m+1}} .
\]
By the converse of H\"older's inequality there are, for $N\ge1$, functions $f_j^N\in L^\infty_c$ and $g^N\ge0$ with
\[
 \Norm{f_j^N}_{L^{p_{1,j}}_{w_j}}\le1,\qquad\Norm{g^Nw^{-1}}_{L^e}\le1,\qquad\Norm{T(f_1^N,\dots,f_m^N)\,g^N}_{L^\theta}\ge4^{(m+1)N} .
\]
Let $F_j:=\sum_N2^{-N}\abs{f_j^N}$ and $G:=\sum_N2^{-N}g^N$. These functions are not zero, $F_jw_j\in L^{p_{1,j}}$ and $Gw^{-1}\in L^e$. We apply Lemma \ref{lem:w} to $F_1,\dots,F_m,G$ with the exponents $p_1,\dots,p_{m+1}$ and $t_1,\dots,t_m$, $t_{m+1}:=q$, where $p_j,t_j$, $j\le m$, and $q$ belong to $\vec p$ and not to $\vec p_1$; by \eqref{sumt} the assumptions on the exponents are satisfied. In \eqref{gamrho} we have $\frac1\gamma=\frac1\theta+\alpha$ and $\frac1{r_{m+1}}=\frac1\theta-\frac1s$, and hence
\[
 \frac1\gamma=\sum_{j\le m}\frac1{p_{1,j}}+\frac1e,\qquad\frac1{r_j}=\frac1{p_{1,j}}+\frac1{t_{1,j}}\ (j\le m),\qquad\frac1{r_{m+1}}=\frac1e+\frac1{q_1} .
\]
Let $\eta$ be as in Lemma \ref{basic}(ii) for $\vec w$ and the exponents $\vec p_1$. We can choose $\rho_j>r_j$, $a_j<p_{1,j}$ for $j\le m$ and $a_{m+1}<e$ with $\frac1{\rho_j}=\frac1{a_j}+\frac1{(1+\eta)t_{1,j}}$ and $\frac1{\rho_{m+1}}=\frac1{a_{m+1}}+\frac1{(1+\eta)q_1}$. By H\"older's inequality and Lemma \ref{basic}(ii)
\[
 M_{\vec\rho}(F_1,\dots,F_m,G)\le C\Big(\prod_{j\le m}\big(M(F_jw_j)^{a_j}\big)^{1/a_j}\Big)\big(M(Gw^{-1})^{a_{m+1}}\big)^{1/a_{m+1}} .
\]
So this function is in $L^\gamma$ by the maximal theorem. Let $u_1,\dots,u_{m+1}$ be the functions in Lemma \ref{lem:w}, $v_j:=u_j^{-1}$ for $j\le m$ and $v:=\prod_jv_j=u_{m+1}$. Then $\vec v\in A_{\vec p,(\vec r,s_\alpha)}$, $F_j\in L^{p_j}_{v_j}$ and $Gv^{-1}\in L^{p_{m+1}}$. Since $\abs{f_j^N}\le2^NF_j$, $g^N\le2^NG$, and $T$ is bounded for the tuple $\vec v$,
\[
 4^{(m+1)N}\le\Norm{T(f_1^N,\dots,f_m^N)}_{L^{p^*}_v}\Norm{g^Nv^{-1}}_{L^{p_{m+1}}}\le C\Big(\prod_{j\le m}\Norm{f_j^N}_{L^{p_j}_{v_j}}\Big)\Norm{g^Nv^{-1}}_{L^{p_{m+1}}}\le C'\,2^{(m+1)N}
\]
with constants that do not depend on $N$, a contradiction. So $T$ satisfies the assumption of Theorem \ref{T0} for the exponents $\vec p_1$, and the second claim follows from this theorem.
\end{proof}

For the proof of (ii) we need a version of Lemma \ref{interp} for different exponents. In the rest of this subsection $\sigma$ denotes the exponent in the definition of $O_k$ in Section \ref{secosc}. By \eqref{sumt} it is the same for all admissible exponents. Lemma \ref{oscbd} and its proof hold for scalar tuples and all admissible exponents with $p^*<\infty$; if $t_j=\infty$ or $q=\infty$, we use essential suprema.

\begin{lemma}\label{interp2}
Let $T$ be as in Proposition \ref{infexp}, let $\vec p_0$ be admissible with $p_0^*<\infty$, let $\vec p_1$ be strictly admissible, $0<\theta<1$ and $\frac1{p_{2,j}}:=\frac{1-\theta}{p_{0,j}}+\frac\theta{p_{1,j}}$. Let $\vec v\in A_{\vec p_0,(\vec r,s_\alpha)}$ and $\vec u\in A_{\vec p_1,(\vec r,s_\alpha)}$ be scalar tuples with $v_j^{1-\theta}u_j^\theta=1$ for all $j$. Let $\mathcal O$ be $O_k$ or $h\mapsto\one_Ah$ for a measurable set $A$, and let $K_0$, $K_1$, $K_2$ be the norms of $\mathcal OT$ from $L^{\vec p_0}_{\vec v}$ to $L^{p_0^*}_v$, from $L^{\vec p_1}_{\vec u}$ to $L^{p_1^*}_u$ and from $L^{\vec p_2}$ to $L^{p_2^*}$, respectively, where we consider functions in $L^\infty_c$. Then $K_1\le C$, where $C$ does not depend on $\mathcal O$, and if $K_0<\infty$, then $K_2\le K_0^{1-\theta}K_1^\theta$.
\end{lemma}
\begin{proof}
Note that $\vec p_2$ is strictly admissible and $\frac1{p_2^*}=\frac{1-\theta}{p_0^*}+\frac\theta{p_1^*}$. The bound for $K_1$ follows from Proposition \ref{infexp}(i) and Lemma \ref{oscbd}. The proof of the second claim is that of Lemma \ref{interp} with the following changes. By Proposition \ref{infexp}(i) for the exponents $\vec p_2$, Lemma \ref{oscbd} and density we may assume that $f_j\in L^\infty_c$, $\Norm{f_j}_{L^{p_{2,j}}}=1$, and that $\abs{f_j}$, $v_j$ and $u_j$ are bounded above and below on $\{f_j\ne0\}$. For $0\le\operatorname{Re}\xi\le1$ let $f_j^\xi:=0$ on $\{f_j=0\}$ and, with the first formula on $\{f_j\ne0\}$,
\[
 f_j^\xi:=v_j^{\xi-1}u_j^{-\xi}\,\abs{f_j}^{p_{2,j}\left(\frac{1-\xi}{p_{0,j}}+\frac\xi{p_{1,j}}\right)}\frac{f_j}{\abs{f_j}},\qquad G_\xi(x,z):=v(x)^{1-\xi}u(x)^\xi\,D_k[T(f_1^\xi,\dots,f_m^\xi)](x,z).
\]
Then $f_j^\theta=f_j$ and $\abs{G_\theta}=\abs{D_k[T(\vec f)]}$. If $\operatorname{Re}\xi=0$, then $\Norm{f_j^\xi}_{L^{p_{0,j}}_{v_j}}\le1$, and if $\operatorname{Re}\xi=1$, then $\Norm{f_j^\xi}_{L^{p_{1,j}}_{u_j}}=1$. By Proposition \ref{infexp}(i) $T$ is bounded from $L^{\vec p_1}$ to $L^{p_1^*}$, so that $\xi\mapsto G_\xi(x,z)$ is entire for a.e.\ $(x,z)$. The rest of the proof is the same, with H\"older's inequality for the exponents $\frac1{p_2^*}=\frac{1-\theta}{p_0^*}+\frac\theta{p_1^*}$, and with Minkowski's inequality in $L^{p_0^*/\sigma}$ and $L^{p_1^*/\sigma}$.
\end{proof}

\begin{proof}[Proof of Proposition \ref{infexp}\textup{(ii)}]
Let $v_j:=\abs{V_je_1}$ and $v:=\prod_jv_j$. As in the proof of Lemma \ref{basic}(i) the scalar tuple $\vec v$ is in $A_{\vec p_0,(\vec r,s_\alpha)}$, and as in the proof of Proposition \ref{keyprop} $T$ is compact from $L^{\vec p_0}_{\vec v}$ to $L^{p_0^*}_v$. Let $\vec p_1$ be strictly admissible. We have $\vec v^{\,-\kappa}:=(v_1^{-\kappa},\dots,v_m^{-\kappa})\in A_{\vec p_1,(\vec r,s_\alpha)}$ if $\kappa>0$ is small. Indeed, the second estimate in Lemma \ref{basic}(ii) follows from H\"older's inequality also for infinite exponents, and we use it for $\vec v$ and the exponents that belong to $\vec p_0$. Then the claim follows as in (F2) in Section \ref{secosc}. Let
\[
 \theta:=\frac1{1+\kappa},\qquad\frac1{p_{2,j}}:=\frac{1-\theta}{p_{0,j}}+\frac\theta{p_{1,j}} .
\]
We first show that $T$ is compact from $L^{\vec p_2}$ to $L^{p_2^*}$ for these exponents.

\emph{The case $p_0^*<\infty$.} We use Lemma \ref{interp2} with $\vec u:=\vec v^{\,-\kappa}$. Since $v^{p_0^*}$ is locally integrable, we have $K_0\to0$ for $\mathcal O=O_k$, $k\to\infty$, and for $\mathcal O=\one_A$, $A\in\mathcal S_\delta$, $\delta\to0$, uniformly in $A$, as in the proof of Proposition \ref{keyprop}. So the same is true for $K_2$, and Proposition \ref{crit} for $\mathbf Y=L^{p_2^*}$ shows that $T$ is compact from $L^{\vec p_2}$ to $L^{p_2^*}$; in (a) and (c) we use balls.

\emph{The case $p_0^*=\infty$.} Then $s=\infty$ and $\sum_j\frac1{p_{0,j}}=\alpha\ge0$. In $L^\infty_v$ the norms of $\one_AT$, $A\in\mathcal S_\delta$, need not be small. Instead we approximate $vT(\vec f)$ by conditional expectations. We choose $\vec p_1$ such that $1\le p_1^*<\infty$, which is possible since $\sum_j\frac1{r_j}>\alpha\ge0$. Then $p_2^*=(1+\kappa)p_1^*$. With the measure $\mu:=v^{-p_2^*}\ud x$ we have
\[
 \Norm h_{L^{p_1^*}_{v^{-\kappa}}}=\Norm{vh}_{L^{p_1^*}(\mu)},\qquad\Norm h_{L^{p_2^*}}=\Norm{vh}_{L^{p_2^*}(\mu)} .
\]
The set of all $vT(\vec f)$ with $\Norm{f_j}_{L^{p_{0,j}}_{v_j}}\le1$ is relatively compact in $L^\infty$. So for $\varepsilon>0$ there is a finite partition $(A_i)$ of $\R^d$, up to a null set, into sets of positive measure such that each of these functions $vT(\vec f)$ differs a.e.\ by at most $2\varepsilon$ from a function that is constant on each $A_i$. For $K\ge1$ divide every $A_i$ with $\mu(A_i)=\infty$ into countably many sets of measure $K$, which is possible since $\mu$ is $\sigma$-finite and has no atoms, and let $E_K$ be the conditional expectation with respect to $\mu$ and the resulting partition, in which the $A_i$ of finite measure are not divided. It is a contraction on $L^\infty$, $L^{p_1^*}(\mu)$ and $L^{p_2^*}(\mu)$, and $\Norm{(I-E_K)(vT(\vec f))}_{L^\infty}\le4\varepsilon$ for these $\vec f$. Let $f_j^\xi$ be as in the proof of Lemma \ref{interp2} for $\vec u=\vec v^{\,-\kappa}$. That proof, now for the functions $(I-E_K)[vT(f_1^\xi,\dots,f_m^\xi)]$ and the fixed measure $\mu$, gives
\[
 \Norm{(I-E_K)(vT(\vec f))}_{L^{p_2^*}(\mu)}\le C\varepsilon^{1-\theta}\qquad\text{if }\Norm{f_j}_{L^{p_{2,j}}}\le1,
\]
where $C$ does not depend on $K$ and $\varepsilon$; here the power series of $T(f_1^\xi,\dots,f_m^\xi)$ converges in $L^{p_1^*}_{v^{-\kappa}}$. Let $U$ be the union of the $A_i$ with $\mu(A_i)=\infty$. For fixed $\vec f$ we have $\one_UE_K(vT(\vec f))\to0$ in $L^{p_2^*}(\mu)$ as $K\to\infty$, because $1<p_2^*<\infty$: this is clear for functions in $L^1(\mu)\cap L^{p_2^*}(\mu)$, and these are dense. Hence $\Norm{\one_UvT(\vec f)}_{L^{p_2^*}(\mu)}\le C\varepsilon^{1-\theta}$. On $\R^d\setminus U$ the functions $E_K(vT(\vec f))$ do not depend on $K$ and belong to a bounded subset of a finite dimensional space. So the set of all $vT(\vec f)$ with $\Norm{f_j}_{L^{p_{2,j}}}\le1$ is totally bounded in $L^{p_2^*}(\mu)$, that is, $T$ is compact from $L^{\vec p_2}$ to $L^{p_2^*}$.

\emph{All exponents.} Now let $\vec p$ be an arbitrary strictly admissible tuple. The set of all $(\frac1{p_1},\dots,\frac1{p_m})$ with strictly admissible $\vec p$ is open and convex. So there are a strictly admissible $\vec p_3$ and $\lambda\in(0,1)$ with $\frac1{p_j}=\frac{1-\lambda}{p_{2,j}}+\frac\lambda{p_{3,j}}$ for all $j$. We use Lemma \ref{interp2} for $\vec p_2$, $\vec p_3$ and $\vec p$ in place of $\vec p_0$, $\vec p_1$ and $\vec p_2$, with all weights equal to $1$. As $T$ is compact from $L^{\vec p_2}$ to $L^{p_2^*}$, we conclude as in the first case that $T$ is compact from $L^{\vec p}$ to $L^{p^*}$.
\end{proof}

\subsection{Estimates by sums over sparse families}\label{sec:opt}
Let \eqref{offlim} hold. In this subsection we fix a strictly admissible $\vec p$ with $\frac1{p^*}<m$, and $N_S$ is defined with this $\vec p$, $p^*$ and the class $A_{\vec p,(\vec r,s_\alpha)}$. We estimate $\widetilde S$ without weights, but the directions of $f_j$ and $g_j$ are taken into account. For Calder\'on--Zygmund operators, $\alpha=0$, $\rho_j=1$ and $\zeta=\infty$ an estimate of this type follows from \cite[Theorem 6.8]{KN}, see the proof of \cite[Theorem 13.2]{KLN}.

\begin{proposition}\label{prop:vecsp}
Let $\rho_j>r_j$ and $\frac1m<\zeta<s$. There is $C$, depending only on $d,m,n_j,\eta$, the exponents, $\rho_j$ and $\zeta$, such that for every $m$-linear $S$ with $N_S(t)<\infty$ for all $t$, all $f_j\in L^\infty_c$ and all measurable $g_j$
\[
 \int_{\R^d}\abs{\pair{\widetilde S(\vec f),g_1\otimes\dots\otimes g_m}}^{1/m}\le C\,N_S(C)^{1/m}\,\sup_{\mathcal S}\Big(\sum_{Q\in\mathcal S}\big(\abs Q^{1+\frac\alpha m}A_Q^{\vec\rho,\zeta}(\vec f,\vec g)\big)^{\sigma_+}\Big)^{1/\sigma_+},
\]
where the supremum is over all sparse families.
\end{proposition}
\begin{proof}
By the monotonicity of $A_Q^{\vec\rho,\zeta}$ in $\rho_j$ and $\zeta$ we may assume that $\rho_j<p_j$ and $\zeta>p^*$. Let $p_{m+1}:=1$, and define $\rho_{m+1}$ by $\frac1{\rho_{m+1}}=\frac1{p_{m+1}}+\frac1{p^*}-\frac1\zeta$; then $\frac1{p_{m+1}}<\frac1{\rho_{m+1}}<\frac1{p_{m+1}}+\frac1q=\frac1{r_{m+1}}$ because $\frac1{p^*}-\frac1q=\frac1s<\frac1\zeta$. So the results of Sections \ref{sec:sparse} and \ref{sec:neg} hold with these $\rho_j$ and this $\zeta$.

\emph{Case $\alpha\ge0$.} Let $Q\in\cD$. For $v\in\C^{n_j}$ let $\rho_{j,Q}(v):=(\avint_{3Q}\abs{\pair{f_j,v}}^{\rho_j})^{1/\rho_j}$. This is a seminorm on $\C^{n_j}$, and so there is a positive semidefinite matrix $B_{j,Q}$ with $\abs{B_{j,Q}v}\le\rho_{j,Q}(v)\le C\abs{B_{j,Q}v}$ for all $v$. The vectors in the kernel of $B_{j,Q}$ are orthogonal to $f_j(y)$ for a.e.\ $y\in3Q$. Hence $f_j(y)$ is in the range of $B_{j,Q}$, and $\one_{3Q}f_j=B_{j,Q}\varphi_j$ with a function $\varphi_j$ whose values are in this range. For unit vectors $e$ in the range, $e=B_{j,Q}v$, we have $\langle\pair{\varphi_j,e}\rangle_{\rho_j,3Q}=\rho_{j,Q}(v)\le C$, and therefore $\langle\varphi_j\rangle_{\rho_j,3Q}\le C$. 
We apply Proposition \ref{prop:loc}(ii) and Lemma \ref{lem:NQ} for $Q$ to $\varphi_1,\dots,\varphi_m$ and multiply by $\mathbf B_Q:=\bigotimes_jB_{j,Q}$. Since $\widetilde S(\one_{3R}\vec f)=\mathbf B_Q\widetilde S(\one_{3R}\vec\varphi)$ for $R\subseteq Q$, we get disjoint dyadic cubes $R\in\mathcal F_Q$ with total measure at most $\frac12\abs Q$ and
\[
 \one_Q\widetilde S(\one_{3Q}\vec f)-\sum_{R\in\mathcal F_Q}\one_R\widetilde S(\one_{3R}\vec f)=\mathbf B_Qa_Q,\qquad\langle a_Q\rangle_{\zeta,Q}\le C\,N_S(C)\abs Q^\alpha .
\]
Now $\abs{\pair{\mathbf B_Qa_Q,g_1\otimes\dots\otimes g_m}}\le\abs{a_Q}\prod_j\abs{B_{j,Q}g_j}\le\abs{a_Q}\prod_j\rho_{j,Q}(g_j)$. By H\"older's inequality with the exponents $m\zeta$ and $(m\zeta)'$
\begin{equation}\label{aQg}
\begin{aligned}
 \int_Q\abs{\pair{\mathbf B_Qa_Q,g_1\otimes\dots\otimes g_m}}^{1/m}&\le\abs Q\langle a_Q\rangle_{\zeta,Q}^{1/m}\Big(\avint_Q\prod_{j=1}^m\rho_{j,Q}(g_j)^{\frac{(m\zeta)'}m}\Big)^{1/(m\zeta)'}\\
 &\le C\langle a_Q\rangle_{\zeta,Q}^{1/m}\,\abs Q\,A_{3Q}^{\vec\rho,\zeta}(\vec f,\vec g).
\end{aligned}
\end{equation}
As in Section \ref{sec:T1a} we partition $\R^d$ into cubes $Q'\in\cD$ such that $3Q'$ contains the supports of all $f_j$, and iterate in every $Q'$. This gives a sparse family $\mathcal S_0\subseteq\cD$ with $\widetilde S(\vec f)=\sum_{Q\in\mathcal S_0}\mathbf B_Qa_Q$ a.e., and so the left-hand side in the proposition is at most $C\,N_S(C)^{1/m}\sum_{Q\in\mathcal S_0}\abs Q^{1+\frac\alpha m}A_{3Q}^{\vec\rho,\zeta}(\vec f,\vec g)$.

It remains to pass from $3Q$, $Q\in\mathcal S_0$, to sparse families with the given parameter $\eta$. We may take the sum over a finite subfamily of $\mathcal S_0$. We have $A_{3Q}^{\vec\rho,\zeta}\le CA_{(3Q)^\sharp}^{\vec\rho,\zeta}$, and by the remarks after Lemma \ref{lem:num} with $\epsilon=1-\eta$ the cubes $(3Q)^\sharp$ belong to at most $C$ sparse families with the parameter $\eta$, where every cube occurs at most $C$ times.

\emph{Case $\alpha<0$.} Let $\frac1\kappa=-\alpha$ as in Section \ref{sec:neg}. Now $\frac1\sigma:=\frac1{\sigma_+}=1+\frac\alpha m$, so $\frac1{m\kappa}+\frac1\sigma=1$ and $(\abs Q^{1+\frac\alpha m})^\sigma=\abs Q$. We follow Section \ref{sec:T1b}, with the functions $\varphi_j$ from the first case in place of $\one_{3Q}A_{j,Q}f_j$ and with $\mathbf B_Q$ in place of $\mathbf A_Q^{-1}$. For large $k$ we get a sparse family $\mathcal S_0$ of cubes $Q\in\cD$ with $\ell(Q)>2^{-k}$ and
\[
 \widetilde S(\vec f)=\sum_{Q\in\mathcal S_0}\mathbf B_Qa_Q+L_k(\vec f),\qquad\langle a_Q\rangle_{\zeta,Q}\le C\,N_Q\abs Q^\alpha .
\]
By \eqref{aQg}, H\"older's inequality for sums and Proposition \ref{prop:ellk}
\begin{align*}
 \int\Big|\Big\langle\sum_{Q\in\mathcal S_0}\mathbf B_Qa_Q,\bigotimes_jg_j\Big\rangle\Big|^{1/m}&\le C\sum_{Q\in\mathcal S_0}N_Q^{1/m}\abs Q^{1+\frac\alpha m}A_{3Q}^{\vec\rho,\zeta}(\vec f,\vec g)\\
 &\le C\,N_S(C)^{1/m}\Big(\sum_{Q\in\mathcal S_0}\abs Q\,A_{3Q}^{\vec\rho,\zeta}(\vec f,\vec g)^\sigma\Big)^{1/\sigma},
\end{align*}
and we pass to sparse families with the parameter $\eta$ as before.

We estimate $L_k(\vec f)$ on a bounded set $E_0$ on which the functions $g_j$ are bounded. By Section \ref{sec:T1b} $L_k(\vec f)-c_k\bigotimes_j\E_kf_j\to0$ in $L^{p^*}$ for $k\to\infty$, and $c_k$ is bounded in $L^a(B)$ for every ball $B$, uniformly in $k$, with some $a>p^*$. For the cubes $P\in\cD$ of side $2^{-k}$ let $c_P:=\langle c_k\rangle_{p^*,P}$. We use \eqref{ckest} for the functions $\sum_Pc_P^{\kappa/p_j}\one_P$, $1\le j\le m$, where the sums are over finitely many $P$. Since $\frac1{p^*}=\frac1\kappa+\sum_j\frac1{p_j}$, we get $(\sum_P\abs P\,c_P^\kappa)^{1/\kappa}\le C\,N_S(1)$. Let $H:=\one_{E_0}\prod_j\abs{\pair{f_j,g_j}}^{1/m}$. As $\frac1m\le p^*$, H\"older's inequality gives
\[
 \int\abs{c_k}^{1/m}\,\E_kH\le\sum_P\abs P\,c_P^{1/m}\langle H\rangle_P\le\Big(\sum_P\abs P\,c_P^\kappa\Big)^{\frac1{m\kappa}}\Big(\sum_P\abs P\langle H\rangle_P^\sigma\Big)^{1/\sigma}\le C\,N_S(1)^{1/m}\Norm H_{L^\sigma}.
\]
On $E_0$ the functions $\prod_j\abs{\pair{\E_kf_j,g_j}}^{1/m}$ and $\E_kH$ are uniformly bounded and tend to $H$ a.e. Since $c_k$ is bounded in $L^a(B)$ for a ball $B\supseteq E_0$ and $a>\frac1m$, it follows that
\[
 \limsup_{k\to\infty}\int_{E_0}\abs{\pair{L_k(\vec f),g_1\otimes\dots\otimes g_m}}^{1/m}=\limsup_{k\to\infty}\int_{E_0}\abs{c_k}^{1/m}\,\E_kH\le C\,N_S(1)^{1/m}\Norm H_{L^\sigma}.
\]
By Lebesgue's differentiation theorem $H\le\sup_{Q\ni x}A_Q^{\vec\rho,\zeta}(\vec f,\vec g)$ a.e.\ on $E_0$. So by Lemma \ref{lem:num}, for the numbers $A_Q^{\vec\rho,\zeta}(\vec f,\vec g)^\sigma$, we have $\Norm H_{L^\sigma}\le C\sup_{\mathcal S}(\sum_{Q\in\mathcal S}\abs Q\,A_Q^{\vec\rho,\zeta}(\vec f,\vec g)^\sigma)^{1/\sigma}$. Letting $E_0$ increase to $\R^d$ we obtain the claim.
\end{proof}

\subsection{Proof of Theorem \ref{thmopt}: sufficiency}\label{sec:suff}
\begin{proof}[Proof of Theorem \ref{thmopt}, \textup{(c)}$\Rightarrow$\textup{(a)} and \textup{(c)}$\Rightarrow$\textup{(b)}]
Let the sparse condition hold and let $T$ satisfy (1). We fix a strictly admissible $\vec p$ with $\frac1{p^*}<m$. By Proposition \ref{infexp}(i) we have $N_T(t)<\infty$ for all $t$. By Proposition \ref{prop:vecsp}, \eqref{fracsp} and the definition \eqref{introtarget} of the quasi-norm of $\mathbf Y$ we have
\begin{equation}\label{SXY}
 \Norm{\widetilde S(\vec f)}_{\mathbf Y}\le C\,N_S(C)\prod_{j=1}^m\Norm{f_j}_{\mathbf X_j}\qquad(f_j\in\mathbf X_j)
\end{equation}
for every $m$-linear $S$ with $N_S(t)<\infty$ for all $t$, where $C$ does not depend on $S$. Indeed, by Lemma \ref{lem:ext}(i) it is enough to consider functions in $L^\infty_c$. For $S=T$ this proves (a).

Let $T$ also satisfy (2). By Proposition \ref{infexp}(ii) $T$ is compact from $L^{\vec p}$ to $L^{p^*}$. So $T$ satisfies the assumptions of Proposition \ref{keyprop}. Let $\mathcal H$ be the set of all $\widetilde T(\vec f)$ with $f_j\in\mathbf X_j\cap L^\infty_c$ and $\Norm{f_j}_{\mathbf X_j}\le1$. We verify the conditions in Proposition \ref{crit}. The condition (c) there holds by Lemma \ref{Xtensor}(ii), and (b) follows from \eqref{SXY} for $S=\one_AT$ and Proposition \ref{keyprop}. For (a) let $G$ be a bounded set of positive measure with $\one_Ge_i\in\mathbf Y_j'$ for all $i$ and $j$. By \eqref{satur} these sets cover $\R^d$. Let $f_j\in\mathbf X_j\cap L^\infty_c$ with $f_j\ne0$ and $\Norm{f_j}_{\mathbf X_j}\le1$, and let $\vec w$, $p_{m+1}$ and $C_G$ be as in Lemma \ref{lem:fw} for $F_j=\abs{f_j}$. Let $h$ be a coordinate of $\widetilde T(\vec f)$ and $\frac1\theta:=\frac1{p^*}+\frac1{p_{m+1}}$. With $\varepsilon_k(\cdot)$ from Proposition \ref{keyprop} H\"older's inequality gives
\[
 \Norm{\one_GO_kh}_{L^\theta}\le\Norm{O_kh}_{L^{p^*}_w}\Norm{\one_Gw^{-1}}_{L^{p_{m+1}}}\le\varepsilon_k(C)\Big(\prod_{j=1}^m\Norm{f_j}_{L^{p_j}_{w_j}}\Big)\Norm{\one_Gw^{-1}}_{L^{p_{m+1}}}\le C_G\,\varepsilon_k(C)\to0 ,
\]
and in the same way $\Norm{\one_Gh}_{L^\theta}\le C_G\,N_T(C)$. This is (a) in Proposition \ref{crit} with $\tau=\theta$. So $\mathcal H$ is relatively compact in $\mathbf Y$.
\end{proof}

Let (c) in Theorem \ref{thmopt} hold, and define $\widetilde T(\vec f)$ for all $f_j\in\mathbf X_j$ as in Section \ref{sec:ext}. By Lemma \ref{lem:ext} the operator $\widetilde T:\vec{\mathbf X}\to\mathbf Y$ is bounded if $T$ satisfies (1), and compact if $T$ satisfies (1) and (2). This is the last claim of Theorem \ref{thmopt}. The statements in Theorems \ref{thmA}, \ref{thmone} and \ref{thmoneoff}, and in Theorem \ref{thmD} if some of the $p_j$ are infinite, have the same meaning.

\subsection{Proof of Theorem \ref{thmopt}: necessity}\label{sec:nec}
Let $\vec p$ be a strictly admissible tuple with $\frac1{p^*}<m$. Let $\rho_j^k$ decrease to $r_j$ and $\zeta_k\in(\frac1m,s)$ increase to $s$ as $k\to\infty$, with $\rho_j^k>r_j$. We use test operators that are dominated by sums over sparse families. Operators of this kind are used in \cite[Section 11.8]{KLN} for families of functions and $\alpha\le0$. As there, we use numbers $\lambda_Q$ for $\alpha<0$ and a factor that increases with the number of smaller cubes, so that at every point the sum over the cubes is controlled by its largest term. Here the bounds have to be uniform if the exponents tend to $r_j$ and $s$, and the kernels are chosen such that all terms in the proof of Lemma \ref{lem:TS}(ii) are nonnegative; random signs are used only for the series of such operators at the end of the proof. For $k\in\N$ let $\mathcal T_k$ be the set of all operators $T=\sum_{Q\in\mathcal S}T_Q$ of the following form. $\mathcal S$ is a finite sparse family of cubes of one of the lattices in Section \ref{sec:sdom}, and
\[
 T_Q(h_1,\dots,h_m)(x)=\one_Q(x)\int_{Q^m}K_Q(x,y_1,\dots,y_m)\prod_{j=1}^mh_j(y_j)\ud y_1\cdots\ud y_m
\]
with a bounded kernel $K_Q$ such that
\begin{equation}\label{TQ}
 \abs{T_Q(h_1,\dots,h_m)}\le\lambda_Q\,\psi_Q\,\one_Q\prod_{j=1}^m\langle h_j\rangle_{\rho_j^k,Q}\qquad\text{for all scalar }h_j\in L^\infty_c ,
\end{equation}
where $\psi_Q\ge0$ are measurable functions with $\langle\psi_Q\rangle_{\zeta_k,Q}\le1$, and $\lambda_Q>0$ are numbers such that
\begin{equation}\label{lamQ}
 \lambda_Q=\abs Q^\alpha\ \text{ for all }Q\in\mathcal S\quad\text{if }\alpha\ge0,\qquad\sum_{Q\in\mathcal S}\abs Q\,\lambda_Q^{1/\abs\alpha}\le1\quad\text{if }\alpha<0 .
\end{equation}

\begin{lemma}\label{lem:TS}\leavevmode
\begin{enumerate}[label=(\roman*)]
\item Every $T\in\mathcal T_k$ is bounded from $L^{\vec p}_{\vec w}$ to $L^{p^*}_w$ for all scalar $\vec w\in A_{\vec p,(\vec r,s_\alpha)}$, and compact from $L^{\vec p}$ to $L^{p^*}$. For every $t$ there are $k(t)$ and $C(t)$ such that $N_T(t)\le C(t)$ for all $T\in\mathcal T_k$ and all $k\ge k(t)$.
\item Suppose that for some $k$ and $D$ we have $\Norm{\widetilde T(\vec f)}_{\mathbf Y}\le D\prod_j\Norm{f_j}_{\mathbf X_j}$ for all $T\in\mathcal T_k$ and all $f_j\in\mathbf X_j\cap L^\infty_c$. Then the sparse condition holds.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) Let $T\in\mathcal T_k$. As $T$ is a finite sum and the kernels are bounded, the first claim follows from $w_j^{-1}\in L^{t_j}(Q)\subseteq L^{p_j'}(Q)$ and $w\in L^q(Q)\subseteq L^{p^*}(Q)$. The functions $K_Q$ can be approximated in $L^a(Q^{m+1})$, for every $a<\infty$, by finite sums of products of bounded functions of the single variables. For large $a$ the corresponding operators have finite rank and converge to $T_Q$ in the norm of the operators from $L^{\vec p}$ to $L^{p^*}$, and so $T$ is compact.

Let $[\vec w]\le t$. By Lemma \ref{basic}(ii) there is $\delta=\delta(t)>0$ with
\[
 \langle w\rangle_{(1+\delta)q,Q}\prod_j\langle w_j^{-1}\rangle_{(1+\delta)t_j,Q}\le C(t)\qquad\text{for all cubes }Q .
\]
If $k$ is large, depending on $t$, then $\frac1{\tilde p_j}:=\frac1{\rho_j^k}-\frac1{(1+\delta)t_j}>\frac1{p_j}+c(t)$ and $\frac1{\zeta_k}+\frac1{(1+\delta)q}<\frac1{p^*}-c(t)$ with $c(t)>0$, because $\frac1{r_j}=\frac1{p_j}+\frac1{t_j}$ and $\frac1{p^*}=\frac1s+\frac1q$. Let $\theta:=\frac12\min(1,p^*)$, $B:=(p^*/\theta)'$ and $\frac1b:=1-\frac\theta{\zeta_k}-\frac\theta{(1+\delta)q}$; so $b<B$. Let $g\ge0$ with $\Norm g_{L^B}\le1$. Since $\theta\le1$, \eqref{TQ} and H\"older's inequality give
\begin{align*}
 \int\abs{T(h_1,\dots,h_m)}^\theta w^\theta g&\le\sum_{Q\in\mathcal S}\lambda_Q^\theta\Big(\prod_j\langle h_j\rangle_{\rho_j^k,Q}^\theta\Big)\int_Q\psi_Q^\theta w^\theta g\\
 &\le C(t)\sum_{Q\in\mathcal S}\abs Q\,\lambda_Q^\theta\Big(\prod_j\langle h_jw_j\rangle_{\tilde p_j,Q}^\theta\Big)\langle g\rangle_{b,Q} .
\end{align*}
We have $\frac1B+\theta\sum_j\frac1{p_j}=1-\frac\theta{p^*}+\theta\big(\frac1{p^*}+\alpha\big)=1+\theta\alpha$. By \eqref{lamQ} and H\"older's inequality for sums, with the additional exponent $\frac1{\theta\abs\alpha}$ for the numbers $\lambda_Q^\theta$ if $\alpha<0$, the last sum is at most
\[
 \prod_j\Big(\sum_{Q\in\mathcal S}\abs Q\langle h_jw_j\rangle_{\tilde p_j,Q}^{p_j}\Big)^{\theta/p_j}\Big(\sum_{Q\in\mathcal S}\abs Q\langle g\rangle_{b,Q}^B\Big)^{1/B}\le C(t)\prod_j\Norm{h_j}_{L^{p_j}_{w_j}}^\theta ,
\]
because $\mathcal S$ is sparse, $\tilde p_j<p_j$ and $b<B$. The supremum over $g$ gives the claim.

(ii) Fix $\zeta\in(\zeta_k,s)$ and write $\rho_j:=\rho_j^k$. Let $\mathcal S$ be a finite family of cubes of one of the lattices with \eqref{strong} for $\epsilon:=\min(\frac12,1-\eta)$; then $\mathcal S$ is sparse. For $Q\in\mathcal S$ we count the smaller cubes of $\mathcal S$ inside $Q$ at every point: let $n_Q:=\sum_{R\in\mathcal S,\,R\subsetneq Q}\one_R$ on $Q$. By \eqref{strong} the set $\{n_Q\ge i\}$ has measure at most $2^{-i}\abs Q$. So for small $\delta_0>0$, depending on $\zeta_k$, $\zeta$ and $m$, there is $c_0>0$ with
\begin{equation}\label{psi0}
 \langle c_02^{m\delta_0n_Q}\psi\rangle_{\zeta_k,Q}\le\langle\psi\rangle_{\zeta,Q}\qquad\text{for all }\psi .
\end{equation}
Let $f_j\in\mathbf X_j\cap L^\infty_c$ and $g_j\in\mathbf Y_j'$. For $v\in\C^{n_j}$ let $\rho_{j,Q}(v):=(\avint_Q\abs{\pair{f_j,v}}^{\rho_j})^{1/\rho_j}$, and let $\Phi_Q(x):=\prod_j\rho_{j,Q}(g_j(x))$. Then $A_Q^{\vec\rho,\zeta}(\vec f,\vec g)=\langle\Phi_Q^{1/m}\rangle_{\tau,Q}$ with $\frac1\tau+\frac1{m\zeta}=1$. By duality there are bounded functions $\psi_Q^0\ge0$ with
\begin{equation}\label{dualQ}
 \langle\psi_Q^0\rangle_{\zeta,Q}\le1\qquad\text{and}\qquad\avint_Q(\psi_Q^0\Phi_Q)^{1/m}\ge\tfrac12\min\big(A_Q^{\vec\rho,\zeta}(\vec f,\vec g),N\big),
\end{equation}
where $N$ is an arbitrary number. For $x,y\in Q$ let $z:=\pair{f_j(y),g_j(x)}$ and
\[
 \varphi_{j,Q}(x,y):=\rho_{j,Q}(g_j(x))^{1-\rho_j}\,\abs z^{\rho_j-2}\,\overline z\quad\text{if }z\ne0,\qquad\varphi_{j,Q}(x,y):=0\quad\text{if }z=0 .
\]
Then $\langle\varphi_{j,Q}(x,\cdot)\rangle_{\rho_j',Q}\le1$ and $\avint_Q\pair{f_j(y),g_j(x)}\varphi_{j,Q}(x,y)\ud y=\rho_{j,Q}(g_j(x))$ for a.e.\ $x\in Q$. The function $\varphi_{j,Q}$ is bounded: since $f_j$ is bounded, $v\mapsto\Norm{\pair{f_j,v}}_{L^\infty(Q)}$ is a seminorm on $\C^{n_j}$ that vanishes for the same $v$ as $\rho_{j,Q}$, and so it is at most $C_{Q,f_j}\rho_{j,Q}(v)$. With numbers $\lambda_Q$ as in \eqref{lamQ} let $T:=\sum_{Q\in\mathcal S}T_Q$ with
\[
 T_Q(h_1,\dots,h_m)(x):=c_0\lambda_Q\,2^{m\delta_0n_Q(x)}\psi_Q^0(x)\one_Q(x)\prod_{j=1}^m\avint_Qh_j(y)\varphi_{j,Q}(x,y)\ud y .
\]
By \eqref{psi0} and H\"older's inequality $T\in\mathcal T_k$, and
\[
 \pair{\widetilde T(\vec f),g_1\otimes\dots\otimes g_m}=c_0\sum_{Q\in\mathcal S}\lambda_Q\,2^{m\delta_0n_Q}\psi_Q^0\,\Phi_Q\,\one_Q .
\]
All terms are nonnegative. The cubes of $\mathcal S$ that contain a point $x$ form a chain, on which $n_Q(x)$ takes the values $0,1,2,\dots$, each of them once. So $\sum_{Q\ni x}2^{-\delta_0n_Q(x)}\le C$, and hence
\[
 \sum_{Q\in\mathcal S}\one_Q(\lambda_Q\psi_Q^0\Phi_Q)^{1/m}\le C\sup_{Q\in\mathcal S}\one_Q\big(\lambda_Q2^{m\delta_0n_Q}\psi_Q^0\Phi_Q\big)^{1/m}\le C\,\pair{\widetilde T(\vec f),g_1\otimes\dots\otimes g_m}^{1/m} .
\]
We integrate and use the assumption and \eqref{introtarget}. With \eqref{dualQ} we get, for all $N$, a bound for the sum with $\min(A_Q^{\vec\rho,\zeta}(\vec f,\vec g),N)$ in place of $A_Q^{\vec\rho,\zeta}(\vec f,\vec g)$, and therefore
\[
 \sum_{Q\in\mathcal S}\abs Q\,\lambda_Q^{1/m}A_Q^{\vec\rho,\zeta}(\vec f,\vec g)\le C\,D^{1/m}\prod_{j=1}^m\Norm{f_j}_{\mathbf X_j}^{1/m}\Norm{g_j}_{\mathbf Y_j'}^{1/m} .
\]
If $\alpha\ge0$, this is \eqref{fracsp} for the family $\mathcal S$. Let $\alpha<0$. The estimate, for any fixed choice of the $\lambda_Q$, shows that the numbers $a_Q:=A_Q^{\vec\rho,\zeta}(\vec f,\vec g)$ are finite. We may omit the cubes with $a_Q=0$. With $\Sigma:=\sum_{Q\in\mathcal S}\abs Qa_Q^{\sigma_+}$ we take $\lambda_Q:=(a_Q^{\sigma_+}/\Sigma)^{\abs\alpha}$, so that \eqref{lamQ} holds. Since $\frac1{\sigma_+}=1-\frac{\abs\alpha}m$, the left-hand side is now $\Sigma^{-\abs\alpha/m}\sum_{Q\in\mathcal S}\abs Qa_Q^{\sigma_+}=\Sigma^{1/\sigma_+}$, and this is \eqref{fracsp}. By monotone convergence \eqref{fracsp} also holds for these $\mathcal S$ and all $f_j\in\mathbf X_j$, $g_j\in\mathbf Y_j'$. By the remarks after Lemma \ref{lem:num} it follows for all finite sparse families, with $Q^\sharp$ in place of $Q$, and then for all sparse families.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thmopt}, \textup{(a)}$\Rightarrow$\textup{(c)} and \textup{(b)}$\Rightarrow$\textup{(c)}]
Suppose that (c) does not hold. Then for every $k$ there is no $D$ as in Lemma \ref{lem:TS}(ii). So we can choose $T_k\in\mathcal T_k$ such that the norm of $\widetilde{T_k}$, as an operator from the product of the spaces $\mathbf X_j\cap L^\infty_c$ to $\mathbf Y$, is at least $8^k$ or infinite. For $\omega=(\omega_k)\in\{-1,1\}^\N$ let $T_\omega:=\sum_k\omega_k2^{-k}T_k$. For every scalar $\vec w\in A_{\vec p,(\vec r,s_\alpha)}$ the series converges in the operator norm from $L^{\vec p}_{\vec w}$ to $L^{p^*}_w$: every term is bounded, and the norms of $T_k$ are bounded for $k\ge k([\vec w])$, by Lemma \ref{lem:TS}(i). For the same reason $T_\omega$ is compact from $L^{\vec p}$ to $L^{p^*}$. So $T_\omega$ satisfies (1) and (2), and by (a) or (b) the operator $\widetilde{T_\omega}$ is bounded from the product of the spaces $\mathbf X_j\cap L^\infty_c$ to $\mathbf Y$ for every $\omega$, since relatively compact sets are bounded. We show that this is not true if the $\omega_k$ are independent random signs. For every $k$ choose $\vec f^{\,k}=(f_1^k,\dots,f_m^k)$ with $f_j^k\in\mathbf X_j\cap L^\infty_c$, $\Norm{f_j^k}_{\mathbf X_j}\le1$ and $\Norm{\widetilde{T_k}(\vec f^{\,k})}_{\mathbf Y}\ge\frac12\,8^k$. If $\omega$ and $\omega'$ differ only in the $k$-th place, then $T_\omega-T_{\omega'}=\pm2^{1-k}T_k$. So
\begin{equation}\label{signk}
 \Norm{\widetilde{T_\omega}(\vec f^{\,k})}_{\mathbf Y}\ge c\,4^k
\end{equation}
holds for at least one of $\omega$ and $\omega'$, with $c>0$ depending only on $m$. Hence for every $k$ the probability of \eqref{signk} is at least $\frac12$. (The set of these $\omega$ is measurable: $\widetilde{T_\omega}(\vec f^{\,k})$ depends continuously on $\omega$ in $L^{p^*}$, and by Lemma \ref{Xtensor}(ii) balls in $\mathbf Y$ are closed under convergence a.e.) Therefore the probability that \eqref{signk} holds for infinitely many $k$ is also at least $\frac12$. For such $\omega$ the norm of $\widetilde{T_\omega}$ is infinite, a contradiction.
\end{proof}

\subsection{Proofs of Theorems \ref{thmA}, \ref{thmnec}, \ref{thmeq} and \ref{thmD}}\label{sec:pA}
\begin{proof}[Proof of Theorems \ref{thmA} and \ref{thmnec}]
For $\alpha=0$ the conditions \eqref{offlim} are \eqref{introlim}, and by Lemma \ref{lem:spmax} the sparse condition for $\mathbf Y_j=\mathbf X_j$ is the maximal condition. So Theorem \ref{thmnec} is the case $\alpha=0$, $\mathbf Y_j=\mathbf X_j$ of Theorem \ref{thmopt}. Together with Lemma \ref{lem:ext} it contains Theorem \ref{thmA}.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thmD}]
First let $p_j<\infty$ for all $j$. Then $\vec p$ is strictly admissible and \eqref{exps} holds, with $s_\alpha$ in place of $s$. By Proposition \ref{infexp}(i) $T$ is bounded from $L^{\vec p}_{\vec w}$ to $L^{p^*}_w$ for all scalar $\vec w\in A_{\vec p,(\vec r,s_\alpha)}$, and $N_T(t)<\infty$ for all $t$. So (a) follows from Theorem \ref{T1}. If $T$ also satisfies (2), then $T$ is compact from $L^{\vec p}$ to $L^{p^*}$ by Proposition \ref{infexp}(ii), and (b) follows from Theorem \ref{T2}.

Now let $\frac1{p^*}<m$. Then $s>\frac1m$ and $\alpha>-m$, because $\frac1s<\frac1{p^*}<m$ and $-\alpha\le\frac1{p^*}$. So \eqref{offlim} holds. Since $0<\frac1{p^*}<m$, there are real numbers $\alpha_j$ with $\sum_j\alpha_j=\alpha$ and $\frac1{p_j^*}:=\frac1{p_j}-\alpha_j\in(0,1)$ for all $j$. By Proposition \ref{prop:Leb}(ii) the pairs $\mathbf X_j=L^{p_j}_{V_j}$, $\mathbf Y_j=L^{p_j^*}_{V_j}$ satisfy the sparse condition, and by Lemma \ref{Xtensor}(iii) $\mathbf Y=L^{p^*}_{\mathbf V}$ with equivalent quasi-norms. So the claims follow from Theorem \ref{thmopt} and Lemma \ref{lem:ext}.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thmeq}]
(a)$\Rightarrow$(c) is Theorem \ref{thmA}, (c)$\Rightarrow$(b) follows from Proposition \ref{prop:Leb}(ii) and Lemma \ref{Xtensor}(iii), because $\frac1p<\sum_j\frac1{r_j}\le m$, and (b)$\Rightarrow$(a) is trivial. Since $\theta<s$ and $\sum_j\frac1{r_j}>\frac1s$, there is $\vec p>\vec r$ with $p_j<\infty$ and $\theta<p<s$. In this proof $\vec p$ denotes such a tuple, and $\frac1{t_j}:=\frac1{r_j}-\frac1{p_j}$, $\frac1q:=\frac1p-\frac1s$. So (d) follows from (b) and Theorem \ref{thmS}(a).

Let (d) hold, and let $\vec w\in A_{\vec p,(\vec r,s)}$ be scalar. By Lemma \ref{basic}(ii) there is $\delta>0$ with
\[
 \langle w\rangle_{(1+\delta)q,Q}\prod_j\langle w_j^{-1}\rangle_{(1+\delta)t_j,Q}\le C\qquad\text{for all }Q .
\]
As $\frac1{r_j}=\frac1{p_j}+\frac1{t_j}$ and $1-\frac\theta s=(1-\frac\theta p)+\frac\theta q$, there are $\rho_j>r_j$ and $\rho_{m+1}>(s/\theta)'$ with $\frac1{\rho_j}>\frac1{p_j}+\frac1{(1+\delta)t_j}$ and $\frac1{\rho_{m+1}}>1-\frac\theta p+\frac\theta{(1+\delta)q}$. Let $f_j\in L^\infty_c$, and let $g=hw^\theta$ with a bounded function $h$ that vanishes outside $\{w\le N,\abs x\le N\}$ for some $N$. With these $\rho_j$ the sums in (d) are at most
\[
 C\sum_{Q\in\mathcal S}\abs Q\Big(\prod_{j=1}^m\langle f_jw_j\rangle_{\tilde p_j,Q}^\theta\Big)\langle h\rangle_{a,Q}\le C\prod_{j=1}^m\Norm{f_j}_{L^{p_j}_{w_j}}^\theta\Norm h_{L^{(p/\theta)'}}\qquad\text{with }\tilde p_j<p_j,\ a<(p/\theta)' .
\]
Letting $N\to\infty$ and taking the supremum over $h$ we get (a).
\end{proof}

The endpoints $p_j=r_j$ and $p^*=s$ are allowed in the assumptions on $T$ in Theorems \ref{thmA}, \ref{thmopt} and \ref{thmD}, but they cannot be included in the conclusion in general: already for $m=1$ and $\alpha=0$ in the full range, singular integrals are not bounded on $L^1$ and $L^\infty$. So these spaces do not satisfy the maximal condition.

\subsection{Compactness on one tuple of spaces: proofs of Theorems \ref{thmone} and \ref{thmoneoff}}\label{sec:one}
Theorem \ref{thmone} is the case $\alpha=0$, $\mathbf U_j=\mathbf Z_j$ of Theorem \ref{thmoneoff}, by Lemma \ref{lem:spmax}. To prove the latter we show that $T$ is compact from $L^{\vec p}$ to $L^{p^*}$ for strictly admissible $\vec p$. By Proposition \ref{infexp}(i) we have $N_T(t)<\infty$ for all $t$, for all strictly admissible exponents. Let $\mathcal S_\delta$ be as in Proposition \ref{keyprop}. We begin with a consequence of Proposition \ref{crit}.

\begin{lemma}\label{lem:meas}
Let $T$ satisfy the assumption \textup{(1)} in Theorem \ref{thmopt}, and let $\vec p$ be strictly admissible. Suppose that the following two conditions are satisfied.
\begin{enumerate}[label=(\alph*)]
\item For every ball $B$ and every $\epsilon>0$ there are sets $E_1,\dots,E_m\subseteq B$ with $\abs{B\setminus E_j}\le\epsilon$ such that the set of all $T(a_1,\dots,a_m)$ with $\abs{a_j}\le\one_{E_j}$ is relatively compact with respect to convergence in measure on every ball.
\item $\sup_{A\in\mathcal S_\delta}\Norm{\one_AT}_{L^{\vec p}\to L^{p^*}}\to0$ as $\delta\to0$.
\end{enumerate}
Then $T$ is compact from $L^{\vec p}$ to $L^{p^*}$.
\end{lemma}
\begin{proof}
Let $\mathcal H$ be the set of all $T(\vec f)$ with $f_j\in L^\infty_c$ and $\Norm{f_j}_{L^{p_j}}\le1$. We first show that $\mathcal H$ is relatively compact with respect to convergence in measure on every ball $B_0$. Let $\lambda,N\ge1$, and let $E_j\subseteq B(0,N)$ be sets as in (a) with $\lambda^{p_j}\abs{B(0,N)\setminus E_j}\le\lambda^{-p_j}$. We decompose
\[
 f_j=\one_{\{\abs{f_j}\le\lambda\}\cap E_j}f_j+\one_{\{\abs{f_j}>\lambda\}}f_j+\one_{\{\abs{f_j}\le\lambda,\ \abs x>N\}}f_j+\one_{\{\abs{f_j}\le\lambda\}\cap B(0,N)\setminus E_j}f_j
\]
and expand $T(\vec f)$. The first functions are bounded by $\lambda\one_{E_j}$. So the terms in which only these occur form a relatively compact set with respect to convergence in measure on $B_0$. In all other terms there is an index $j$ with one of the other three functions. The second function has norm at most $\lambda^{1-p_j/\tilde p_j}$ in $L^{\tilde p_j}$ for $\tilde p_j<p_j$. If $\tilde p_j$ is close to $p_j$, then the exponents with $\tilde p_j$ in place of $p_j$ are strictly admissible, and $T$ is bounded for them. The third function has norm at most $N^{-\beta}$ in $L^{p_j}_{w_j}$ with $w_j(x):=(1+\abs x)^{-\beta}$, and for small $\beta>0$ the tuple with $w_j$ in the $j$-th place and $1$ in the other places is in $A_{\vec p,(\vec r,s_\alpha)}$. The fourth function has norm at most $\lambda^{-1}$ in $L^{p_j}$. So for large $\lambda$ and $N$ all these terms are small in measure on $B_0$, uniformly in $\vec f$, and the claim follows.

By (b) the set $\mathcal H$ satisfies the condition (b) in Proposition \ref{crit} for the space $L^{p^*}$, and (c) holds there for balls. In the second part of the proof of that proposition the condition (a) is only used to obtain compactness in measure on balls, which we have just proved. So $\mathcal H$ is relatively compact in $L^{p^*}$.
\end{proof}

For $\alpha<0$ the condition (b) is always satisfied.

\begin{proposition}\label{prop:negtr}
Let $\alpha<0$, let $T$ satisfy the assumption \textup{(1)} in Theorem \ref{thmopt}, and let $\vec p$ be strictly admissible.
\begin{enumerate}[label=(\roman*)]
\item We have $\sup_{A\in\mathcal S_\delta}\Norm{\one_AT}_{L^{\vec p}\to L^{p^*}}\to0$ as $\delta\to0$.
\item The operator $T$ is compact from $L^{\vec p}$ to $L^{p^*}$ if and only if for every ball $B$ the set of all $T(a_1,\dots,a_m)$ with $\abs{a_j}\le\one_B$ is relatively compact with respect to convergence in measure on every ball.
\end{enumerate}
\end{proposition}
\begin{proof}
(i) Let $\kappa:=\frac1{\abs\alpha}$, and let $\cD$, $\zeta$ and the local constants $N_Q=N_Q(T)$ be as in Section \ref{sec:T1b} for $\vec W=(1,\dots,1)$; so $\zeta>p^*$. By Proposition \ref{prop:ellk} the sums of $N_Q^\kappa$ over sparse families in $\cD$ are bounded. Hence Lemma \ref{lem:num}, for the lattice $\cD$ and the numbers $N_Q^\kappa/\abs Q$, shows that the function $F(x):=\sup_{Q\ni x}N_Q^\kappa/\abs Q$ is integrable. Let $c>0$. We claim that for every measurable set $A$, every sparse family $\mathcal S\subseteq\cD$ with the parameter $\frac12$ and every $\epsilon\in(0,1)$
\begin{equation}\label{carlA}
 \sum_{Q\in\mathcal S}N_Q^\kappa\Big(\frac{\abs{A\cap Q}}{\abs Q}\Big)^c\le C\epsilon^c+\frac2\epsilon\int_AF .
\end{equation}
The cubes with $\abs{A\cap Q}\le\epsilon\abs Q$ contribute at most $C\epsilon^c$. Let $\mathcal S'$ be a finite set of cubes $Q\in\mathcal S$ with $\abs{A\cap Q}>\epsilon\abs Q$. For $\lambda>0$ let $P_1,P_2,\dots$ be the maximal cubes among the $Q\in\mathcal S'$ with $N_Q^\kappa/\abs Q>\lambda$. They are disjoint and contained in $\{F>\lambda\}$. As $\mathcal S$ is sparse, the total measure of the cubes $Q\in\mathcal S'$ with $N_Q^\kappa/\abs Q>\lambda$ is at most
\[
 2\sum_i\abs{P_i}\le\frac2\epsilon\sum_i\abs{A\cap P_i}\le\frac2\epsilon\abs{A\cap\{F>\lambda\}} .
\]
Integration over $\lambda$ gives \eqref{carlA}. Since $F$ is integrable, $\int_AF\to0$ uniformly in $A\in\mathcal S_\delta$ as $\delta\to0$. So the left-hand side of \eqref{carlA} tends to zero, uniformly in $\mathcal S$ and in $A\in\mathcal S_\delta$. The same is true for the local constants that belong to other strictly admissible exponents.

Let $f_j\in L^\infty_c$ be scalar functions with $\Norm{f_j}_{L^{p_j}}\le1$. For large $k$ we use the decomposition $T(\vec f)=\sum_{Q\in\mathcal S}a_Q+L_k(\vec f)$ in Section \ref{sec:T1b} with $\langle a_Q\rangle_{\zeta,Q}\le C\,N_Q\abs Q^\alpha\prod_j\langle f_j\rangle_{\rho_j,3Q}$. If $p^*\le1$, then $\langle\one_Aa_Q\rangle_{p^*,Q}\le(\abs{A\cap Q}/\abs Q)^{\frac1{p^*}-\frac1\zeta}\langle a_Q\rangle_{\zeta,Q}$, and as there
\[
 \Big\|\one_A\sum_{Q\in\mathcal S}a_Q\Big\|_{L^{p^*}}\le C\Big(\sum_{Q\in\mathcal S}N_Q^\kappa\Big(\frac{\abs{A\cap Q}}{\abs Q}\Big)^{\kappa\left(\frac1{p^*}-\frac1\zeta\right)}\Big)^{1/\kappa}.
\]
For $p^*>1$ one gets the same estimate, with another positive exponent, by duality: for $g\in L^{(p^*)'}$ the mean of $\one_A\abs{a_Q}\abs g$ over $Q$ is at most $(\abs{A\cap Q}/\abs Q)^c\langle a_Q\rangle_{\zeta,Q}\langle g\rangle_{a,Q}$ with some $c>0$ and $a<(p^*)'$. So these sums are small by \eqref{carlA}.

By Section \ref{sec:T1b} $L_k(\vec f)-c_k\prod_j\E_kf_j\to0$ in $L^{p^*}$ as $k\to\infty$, where $c_k=T(\one_{3P},\dots,\one_{3P})$ on the cubes $P\in\cD$ of side $2^{-k}$. By H\"older's inequality with $\frac1{p^*}=\frac1\kappa+\sum_j\frac1{p_j}$
\[
 \Big\|\one_Ac_k\prod_j\E_kf_j\Big\|_{L^{p^*}}\le\Big(\sum_P\abs P\langle\one_Ac_k\rangle_{p^*,P}^\kappa\Big)^{1/\kappa}.
\]
Choose a strictly admissible $\vec u$ with $u_j>p_j$ for all $j$, and in the definition of the local constants $N_P^{\vec u}$ for these exponents take the further exponent so large that the number $\theta$ there is larger than $p^*$; this is possible since $u^*>p^*$. The functions $\one_{3P}$ and $\one_P$ satisfy \eqref{nor}, so $\langle c_k\rangle_{\theta,P}\le N_P^{\vec u}\abs P^\alpha$. With H\"older's inequality and $\alpha\kappa=-1$ we get
\[
 \abs P\langle\one_Ac_k\rangle_{p^*,P}^\kappa\le(N_P^{\vec u})^\kappa\Big(\frac{\abs{A\cap P}}{\abs P}\Big)^{\kappa\left(\frac1{p^*}-\frac1\theta\right)} .
\]
The cubes $P$ are disjoint. So the sum over $P$ is small by \eqref{carlA} for these local constants, uniformly in $k$. This proves (i).

(ii) If $T$ is compact, then the condition is satisfied, because convergence in $L^{p^*}$ implies convergence in measure. The converse follows from (i) and Lemma \ref{lem:meas} with $E_j=B$.
\end{proof}
The commutators with functions in $L^{1/\abs\alpha}(\R^d)$ in Proposition \ref{prop:neg} satisfy the condition in (ii), but the operator $(f_1,\dots,f_m)\mapsto\phi f_1\cdots f_m$ with $\phi\in L^{1/\abs\alpha}(\R^d)$ does not, unless $\phi=0$.

\begin{proof}[Proof of Theorem \ref{thmoneoff}]
Let $\vec p$ be strictly admissible. We verify the conditions in Lemma \ref{lem:meas}. Let $v_j\in\C^{k_j}$ be unit vectors; for $\alpha\ge0$ we take the vectors in \eqref{relone}. By \eqref{satur} for every ball $B$ and every $\epsilon>0$ there are sets $E_j\subseteq B$ with $\one_{E_j}v_j\in\mathbf Z_j$ and $\abs{B\setminus E_j}\le\epsilon$. If $\abs{a_j}\le\one_{E_j}$, then the norm of $a_jv_j$ in $\mathbf Z_j$ is at most $\Norm{\one_{E_j}v_j}_{\mathbf Z_j}$. So the functions $T(a_1,\dots,a_m)\,v_1\otimes\dots\otimes v_m$ belong to a relatively compact subset of $\mathbf U$. By \eqref{locm} and \eqref{satur} convergence in $\mathbf U$ implies convergence in measure on every ball, and (a) in Lemma \ref{lem:meas} follows. The condition (b) there holds for $\alpha<0$ by Proposition \ref{prop:negtr}(i), and for $\alpha\ge0$ by Proposition \ref{prop:one} below. So $T$ is compact from $L^{\vec p}$ to $L^{p^*}$ and satisfies the assumption (2) in Theorem \ref{thmopt}. The last claim follows from Theorem \ref{thmopt} and Lemma \ref{lem:ext}.
\end{proof}

\begin{proposition}\label{prop:one}
Let $\alpha\ge0$ in Theorem \ref{thmoneoff}. Then $\sup_{A\in\mathcal S_\delta}\Norm{\one_AT}_{L^{\vec p}\to L^{p^*}}\to0$ as $\delta\to0$ for every strictly admissible $\vec p$.
\end{proposition}

We fix a strictly admissible $\vec p$. Since $\alpha\ge0$, we have $p^*\ge p$ and $\frac1{p^*}<m$. We use the compactness of $\widetilde T$ only for functions that are supported in a single cube, and \eqref{supNQ}. Let $\rho_j$ and $\zeta$ be the exponents in the sparse condition for the pairs $(\mathbf Z_j,\mathbf U_j)$, and let $v_j$ be the vectors in \eqref{relone}. So we can use Lemma \ref{nu} for these pairs, with
\[
 \mu_j(G)=\Norm{\one_Gv_j}_{\mathbf Z_j'},\qquad\nu_j(G)=\Norm{\one_Gv_j}_{\mathbf U_j'} .
\]
Constants $C$ may depend on $T$ and on the spaces $\mathbf Z_j,\mathbf U_j$, but not on $Q$, $\delta$ and $A$.

\begin{lemma}\label{lem:lift}
For every $\eta\in(0,1)$ there is $C_\eta$ such that for every cube $Q$ there are sets $R_1,\dots,R_m\subseteq Q$ with $\abs{R_j}\le\eta\abs Q$ and with the following property. For every scalar function $a$ with $\abs a\le\one_{Q\setminus R_j}$ there is $f\in\mathbf Z_j\cap L^\infty_c$ with
\[
 \pair{f,v_j}=a\qquad\text{and}\qquad\Norm f_{\mathbf Z_j}\le C_\eta\,\frac{\abs Q}{\mu_j(Q)} .
\]
\end{lemma}
\begin{proof}
Let $E\subseteq Q$ with $\abs E\ge\eta\abs Q$. By the definition of $\mu_j(E)$, Lemma \ref{nu}(i), multiplication with a bounded scalar function and truncation there is a bounded $f\in\mathbf Z_j$ that vanishes outside $E$ with $\Norm f_{\mathbf Z_j}\le1$, $\phi:=\pair{f,v_j}\ge0$ and $\int\phi\ge\frac12\mu_j(E)\ge2c_\eta\,\mu_j(Q)$. Let $\lambda:=c_\eta\,\mu_j(Q)/\abs Q$ and $E':=\{\phi\ge\lambda\}$. Then $\int_{E'}\phi\ge c_\eta\,\mu_j(Q)$. On the other hand, by H\"older's inequality and Lemma \ref{nu}(ii)
\[
 \int_{E'}\phi\le\abs{E'}^{1/\rho_j'}\abs Q^{1/\rho_j}\langle\phi\rangle_{\rho_j,Q}\le C\Big(\frac{\abs{E'}}{\abs Q}\Big)^{1/\rho_j'}\mu_j(Q).
\]
So $\abs{E'}\ge c_\eta'\abs Q$. If $\abs a\le\one_{E'}$, then the function $(a/\phi)f$ satisfies $\pair{(a/\phi)f,v_j}=a$, and its norm is at most $\lambda^{-1}$.

We apply this first to $E=Q$ and get a set $E_1$, then to $E=Q\setminus E_1$ and get a set $E_2$, and so on, until the remaining set $R_j=Q\setminus(E_1\cup\dots\cup E_l)$ has measure less than $\eta\abs Q$. Then $l\le1/c_\eta'$, and the lemma follows by addition.
\end{proof}

\begin{lemma}\label{lem:onecube}
There are numbers $\varepsilon(\delta)$ with $\varepsilon(\delta)\to0$ as $\delta\to0$ such that
\[
 \langle\one_AT(a_1,\dots,a_m)\rangle_{\frac1m,Q}\le\varepsilon(\delta)\abs Q^\alpha
\]
for all cubes $Q$, all $A\in\mathcal S_\delta$ and all scalar functions with $\abs{a_j}\le\one_Q$.
\end{lemma}
\begin{proof}
\emph{Step 1.} For a cube $Q$, a set $A$ and $H\in\mathbf U$ let
\[
 \Phi_{Q,A}(H):=\prod_{j=1}^m\nu_j(Q)^{-1}\Big(\int_{A\cap Q}\abs{\pair{H,v_1\otimes\dots\otimes v_m}}^{1/m}\Big)^m .
\]
Testing \eqref{introtarget} with the functions $\one_{A\cap Q}v_j/\nu_j(Q)$ we see that $\Phi_{Q,A}(H)\le\Norm H_{\mathbf U}$. Let $\mathcal K$ be the set of all $\widetilde T(\vec f)$ with $f_j\in\mathbf Z_j\cap L^\infty_c$ and $\Norm{f_j}_{\mathbf Z_j}\le1$. We claim that
\begin{equation}\label{omone}
 \omega(\delta):=\sup\{\Phi_{Q,A}(H):\ H\in\mathcal K,\ Q\text{ a cube},\ A\in\mathcal S_\delta\}\to0\qquad(\delta\to0).
\end{equation}
Since $\Phi_{Q,A}^{1/m}$ is subadditive and at most $\Norm\cdot_{\mathbf U}^{1/m}$, and since $\mathcal K$ is relatively compact, it is enough to consider a single $H=\widetilde T(\vec f)\in\mathcal K$. Then $\pair{H,v_1\otimes\dots\otimes v_m}=h:=T(\phi_1,\dots,\phi_m)$ with $\phi_j:=\pair{f_j,v_j}\in L^\infty_c$, and we may assume that $\phi_j\ne0$ for all $j$.

Choose a strictly admissible $\vec u$ with $\frac1s<\frac1{u^*}<\frac1\zeta$, where $\frac1{u^*}:=\sum_j\frac1{u_j}-\alpha$. Let $0<\epsilon<1$, $\beta_j:=(1-\epsilon)d\big(\frac1{r_j}-\frac1{u_j}\big)$ and $\beta:=\sum_j\beta_j=(1-\epsilon)d\big(\sum_j\frac1{r_j}-\alpha-\frac1{u^*}\big)$. The tuple of the weights $w_j(x):=(1+\abs x)^{\beta_j}$ is in $A_{\vec u,(\vec r,s_\alpha)}$. As $T$ is bounded for this tuple, the function $h_\beta(x):=(1+\abs x)^\beta h(x)$ is in $L^{u^*}$. Let $\frac1b:=m-\frac1{u^*}$. Since $\alpha\ge0$ and $\beta<d\big(\sum_j\frac1{r_j}-\alpha-\frac1{u^*}\big)\le\frac db$, for every cube $Q$ with centre $c_Q$ and $L:=1+\ell(Q)+\abs{c_Q}$ we have $\langle(1+\abs\cdot)^{-\beta}\rangle_{b,Q}\le CL^{-\beta}$. So by H\"older's inequality
\[
 \Big(\int_{A\cap Q}\abs h^{1/m}\Big)^m\le\Norm{\one_Ah_\beta}_{L^{u^*}}\Norm{\one_Q(1+\abs\cdot)^{-\beta}}_{L^b}\le C\Norm{\one_Ah_\beta}_{L^{u^*}}\abs Q^{m-\frac1{u^*}}L^{-\beta} .
\]
By Lemma \ref{nu}(iii), with a constant that depends on $\vec f$, and since $\abs Q\le L^d$ and $\frac1\zeta>\frac1{u^*}$,
\[
 \Phi_{Q,A}(H)\le C\Norm{\one_Ah_\beta}_{L^{u^*}}\abs Q^{\frac1\zeta-\frac1{u^*}}L^{-\beta+d\left(\sum_j\frac1{\rho_j}-\alpha-\frac1\zeta\right)}\le C\Norm{\one_Ah_\beta}_{L^{u^*}}L^{-\beta+d\left(\sum_j\frac1{\rho_j}-\alpha-\frac1{u^*}\right)} .
\]
As $\rho_j>r_j$, the exponent of $L$ is negative if $\epsilon$ is small. So $\Phi_{Q,A}(H)\le C\Norm{\one_Ah_\beta}_{L^{u^*}}$. Since $u^*<\infty$, this tends to zero uniformly in $A\in\mathcal S_\delta$ as $\delta\to0$, and \eqref{omone} is proved.

\emph{Step 2.} Let $\eta\in(0,1)$, and let $Q$ and $a_1,\dots,a_m$ be as in the lemma. Let $R_j$ be the sets in Lemma \ref{lem:lift}. We write $a_j=\one_{Q\setminus R_j}a_j+\one_{R_j}a_j$ and expand $T(a_1,\dots,a_m)$. For the first term let $f_j$ be the functions in Lemma \ref{lem:lift} with $\pair{f_j,v_j}=\one_{Q\setminus R_j}a_j$. Then \eqref{omone} and \eqref{relone} for $E=Q$ give
\begin{align*}
 \Big\langle\one_AT(\one_{Q\setminus R_1}a_1,\dots,\one_{Q\setminus R_m}a_m)\Big\rangle_{\frac1m,Q}&=\abs Q^{-m}\Big(\prod_{j=1}^m\nu_j(Q)\Big)\Phi_{Q,A}\big(\widetilde T(\vec f)\big)\\
 &\le C_\eta^m\,\omega(\delta)\prod_{j=1}^m\frac{\nu_j(Q)}{\mu_j(Q)}\le C\,C_\eta^m\,\omega(\delta)\abs Q^\alpha .
\end{align*}
In all other terms there is an index $j$ with the function $\one_{R_j}a_j$, whose norm in $L^{p_j}$ is at most $(\eta\abs Q)^{1/p_j}$. As $p^*>\frac1m$, $T$ is bounded from $L^{\vec p}$ to $L^{p^*}$ and $\frac1p-\frac1{p^*}=\alpha$, the average of these terms over $Q$ with the exponent $\frac1m$ is at most $C\eta^c\abs Q^\alpha$ with $c>0$. So the left-hand side in the lemma is at most $C(C_\eta^m\omega(\delta)+\eta^c)\abs Q^\alpha$ for every $\eta$, and the claim follows.
\end{proof}

\begin{proof}[Proof of Proposition \ref{prop:one}]
Let $\cD$, $p_{m+1}$, $\theta$ and the exponents of the local constants be as in Section \ref{sec:locdec}, such that \eqref{supNQ} holds for $\vec W=(1,\dots,1)$. By \eqref{supNQ} it is enough to show that the local constants $N_Q(\one_AT)$, $Q\in\cD$, are at most $C\varepsilon^c$ for some $c>0$, where $\varepsilon:=\varepsilon(\delta)$ is the number in Lemma \ref{lem:onecube} and $\varepsilon\le1$; we may assume $\varepsilon>0$.

Let $S:=\one_AT$, $Q\in\cD$, and let $\varphi_1,\dots,\varphi_m,G$ satisfy \eqref{nor}. We may assume that none of these functions is zero. By Lemma \ref{lem:NQ}, Lemma \ref{lem:w} and Remark \ref{rem:w} there are $\kappa>0$, $C_1$ and a tuple $(u_1,\dots,u_{m+1})$ with constant at most $C_1$ such that
\[
 \int(\abs{\varphi_j}/u_j)^{(1+\kappa)p_j}\le C\abs Q\quad(1\le j\le m),\qquad\int(\abs G/u_{m+1})^{(1+\kappa)p_{m+1}}\le C\abs Q .
\]
If we multiply $\varphi_j$ and $u_j$, $j\le m$, by the same constant and divide $G$ and $u_{m+1}$ by the product of these constants, then these properties and $S(\varphi_1,\dots,\varphi_m)G$ do not change. So we may assume that $\langle u_j\rangle_{t_j,3Q}=1$ for $j\le m$, and then $\langle u_{m+1}\rangle_{q,3Q}\le C_1$. Let $w_j:=u_j^{-1}$ for $j\le m$, so that $w=u_{m+1}$. With $\frac1v:=\frac1\theta-\frac1{(1+\kappa)p_{m+1}}>\frac1{p^*}$ we have
\begin{equation}\label{SwG}
 \Big(\avint_Q\abs{S(\varphi_1,\dots,\varphi_m)G}^\theta\Big)^{1/\theta}\le C\,\langle S(\varphi_1,\dots,\varphi_m)w\rangle_{v,Q} .
\end{equation}

Let $\lambda\ge1$ and $\varphi_j^\lambda:=\one_{\{\abs{\varphi_j}\le\lambda\}}\varphi_j$. By H\"older's inequality $\langle\varphi_j\rangle_{b_j,3Q}\le\langle\varphi_jw_j\rangle_{(1+\kappa)p_j,3Q}\langle u_j\rangle_{t_j,3Q}\le C$ for $\frac1{b_j}:=\frac1{(1+\kappa)p_j}+\frac1{t_j}$. So the set $\{\abs{\varphi_j}>\lambda\}$ has measure at most $C\lambda^{-b_j}\abs Q$, and H\"older's inequality gives $\Norm{(\varphi_j-\varphi_j^\lambda)w_j}_{L^{p_j}}\le C\lambda^{-c}\abs Q^{1/p_j}$. The norm of $S$ from $L^{\vec p}_{\vec w}$ to $L^{p^*}_w$ is at most $N_T(C)$, and $\frac1p-\frac1{p^*}=\alpha$, $v<p^*$. So all terms in the expansion of $S(\varphi_1,\dots,\varphi_m)$ with at least one of the functions $\varphi_j-\varphi_j^\lambda$ contribute at most $C\lambda^{-c}\abs Q^\alpha$ to the right-hand side of \eqref{SwG}. For the remaining term $h:=S(\varphi_1^\lambda,\dots,\varphi_m^\lambda)$ we have $\langle h\rangle_{\frac1m,3Q}\le C\lambda^m\varepsilon\abs Q^\alpha$ by Lemma \ref{lem:onecube} for the cube $3Q$, and $\langle hw\rangle_{p^*,Q}\le C\abs Q^\alpha$. We split $Q$ into the sets where $\abs h\le\varepsilon^{1/2}\abs Q^\alpha$ and where $\abs h>\varepsilon^{1/2}\abs Q^\alpha$. By Chebyshev's inequality the second one has measure at most $C\lambda\varepsilon^{\frac1{2m}}\abs Q$. As $v<p^*\le q$,
\[
 \langle hw\rangle_{v,Q}\le C\varepsilon^{1/2}\abs Q^\alpha\langle w\rangle_{q,Q}+C\big(\lambda\varepsilon^{\frac1{2m}}\big)^{\frac1v-\frac1{p^*}}\langle hw\rangle_{p^*,Q}\le C\Big(\varepsilon^{1/2}+\big(\lambda\varepsilon^{\frac1{2m}}\big)^{\frac1v-\frac1{p^*}}\Big)\abs Q^\alpha .
\]
With $\lambda:=\varepsilon^{-\frac1{4m}}$ the right-hand side of \eqref{SwG} is at most $C\varepsilon^c\abs Q^\alpha$. By the definition of the local constants this gives $N_Q(S)\le C\varepsilon^c$, and the proposition is proved.
\end{proof}

The following example shows that the condition \eqref{relone} in Theorem \ref{thmoneoff} cannot be omitted. Let $m=1$, $r_1=1$, $s=\infty$ and $\alpha=0$, let $R_1$ be the first Riesz transform on $\R^d$ and $b(x):=\sin x_1$. Since $b$ is bounded, $[R_1,b]$ satisfies (1). It is compact from $L^2(\R^d)$ to $L^2_w$ with $w(x):=(1+\abs x)^{-1}$, because its kernel is at most $C\min(\abs{x-y}^{1-d},\abs{x-y}^{-d})$. Indeed, for every $N$ the part of the kernel with $\abs x\le N$ and $\abs{x-y}<\delta$ gives an operator of norm at most $C\delta$ on $L^2(\R^d)$, the rest of the kernel for $\abs x\le N$ is square integrable, and the part of the norm in $L^2_w$ over $\{\abs x>N\}$ is at most $CN^{-1}\Norm f_{L^2}$. The spaces $\mathbf Z_1=L^2(\R^d)$ and $\mathbf U_1=L^2_w$ satisfy (c), because $L^2(\R^d)$ satisfies the maximal condition and $\Norm g_{L^2}\le\Norm g_{\mathbf U_1'}$. But $[R_1,b]$ is not compact on $L^2(\R^d)$, because it is not zero and commutes with the translations by multiples of $2\pi$ in the first variable. For $m=1$ and $0<\alpha<1$ the same argument applies to $[I_\beta,b]$ with the fractional integral $I_\beta$, $\beta=\alpha d$, and to the spaces $L^p(\R^d)$, $L^{p^*}_w$ and $L^{p^*}(\R^d)$, where $\frac1{p^*}=\frac1p-\alpha>0$ and $p>1$. Here the part of the kernel with $\abs{x-y}<\delta$ is at most $C\delta\abs{x-y}^{\beta-d}$, the rest of the kernel for $\abs x\le N$ belongs to $L^{p^*}(\{\abs x\le N\};L^{p'}(\R^d))$, because $\alpha<\frac1p$, and (c) follows from Proposition \ref{prop:Leb}(ii).

\subsection{The exponents in the sparse condition}\label{sec:fracex}
If $\alpha>0$, then the exponents $\rho_j$ and $\zeta$ in \eqref{fracsp} cannot be replaced by $r_j$ and $s$ in general.

\begin{proposition}\label{prop:fracex}
Let \eqref{offlim} hold with $\alpha>0$. There are Banach function spaces $\mathbf X_j$ of scalar functions and Lebesgue spaces $\mathbf Y_j=L^{p_j^*}(\R^d)$, $1<p_j^*<\infty$, $1\le j\le m$, with the following properties.
\begin{enumerate}[label=(\roman*)]
\item The estimate \eqref{fracsp} holds with $\rho_j=r_j$ and $\zeta=s$.
\item There is an $m$-linear operator $T$ that satisfies \textup{(1)} and \textup{(2)} in Theorem \ref{thmopt}, but there is no $C$ with $\Norm{T(\vec f)}_{\mathbf Y}\le C\prod_j\Norm{f_j}_{\mathbf X_j}$ for all $f_j\in L^\infty_c$. So \eqref{fracsp} does not hold for any $\rho_j>r_j$ and $\zeta\in(\frac1m,s)$.
\end{enumerate}
\end{proposition}
\begin{proof}
\emph{The spaces.} Let $\vec p$ be strictly admissible. Since $\alpha>0$ and $p_j>1$, we have $\sum_j\frac1{p_j}-\alpha=\frac1{p^*}\in(0,m)$. So there are real numbers $\alpha_j$ with $\sum_j\alpha_j=\alpha$ and $0<\frac1{p_j^*}:=\frac1{p_j}-\alpha_j<1$ for all $j$. Let $\frac1{t_j}:=\frac1{r_j}-\frac1{p_j}$. Fix $0<\epsilon\le\alpha$ with $\epsilon<\frac1{p_1}$, and let $\frac1u:=\frac1{p_1}-\epsilon$. For $k\in\N$, $k\ge1$, let $Q^k$ be cubes of measure $1$ such that the cubes $3Q^k$ are pairwise disjoint, and let $N_k$ be the $d$-th power of an integer with $N_k^\epsilon\eqsim2^{k/t_1}$. Divide $Q^k$ into $N_k$ cubes $R_{k,i}$ of the same size, and let $Q_{k,i}\subseteq R_{k,i}$ be the cube with the same centre and with measure $2^{-k}\abs{R_{k,i}}=2^{-k}N_k^{-1}$. Let $G_k:=\bigcup_iQ_{k,i}$ and $G:=\bigcup_kG_k$. So $\abs{G_k}=2^{-k}$. Let
\[
 \Norm f_{\mathbf X_1}^{p_1}:=\Norm{f\one_{G^c}}_{L^{p_1}}^{p_1}+\sum_k\Big(\sum_{i\le N_k}\Norm{f\one_{Q_{k,i}}}_{L^{p_1}}^u\Big)^{p_1/u},
\]
$\mathbf X_j:=L^{p_j}$ for $j\ge2$, and $\mathbf Y_j:=L^{p_j^*}$ for all $j$.

\emph{Proof of \textup{(i)}.} In this part we write $A_Q$ for $A_Q^{\vec\rho,\zeta}$ with $\rho_j=r_j$ and $\zeta=s$, and $\frac1\tau:=1-\frac1{ms}$. We begin with Lebesgue spaces. For every sparse family, also if it has a smaller parameter than $\eta$,
\begin{equation}\label{Lsp}
 \sum_{Q\in\mathcal S}\abs Q^{1+\frac\alpha m}A_Q(\vec f,\vec g)\le C\prod_{j=1}^m\Norm{f_j}_{L^{p_j}}^{1/m}\Norm{g_j}_{L^{(p_j^*)'}}^{1/m}.
\end{equation}
Indeed, with $h:=\prod_j\abs{g_j}^{1/m}$ and $\frac1\kappa:=\sum_j\frac1{m(p_j^*)'}=1-\frac1{mp^*}$ we have $A_Q(\vec f,\vec g)=\prod_j\langle f_j\rangle_{r_j,Q}^{1/m}\langle h\rangle_{\tau,Q}$, $r_j<p_j$ and $\tau<\kappa$. As $1+\frac\alpha m=\sum_j\frac1{mp_j}+\frac1\kappa\ge1$, \eqref{Lsp} follows from H\"older's inequality for the sums $\sum_Q\abs Q\langle f_j\rangle_{r_j,Q}^{p_j}$ and $\sum_Q\abs Q\langle h\rangle_{\tau,Q}^\kappa$.

Since $\langle f+f'\rangle_{r_1,Q}^{1/m}\le\langle f\rangle_{r_1,Q}^{1/m}+\langle f'\rangle_{r_1,Q}^{1/m}$, it remains to consider functions $f_1$ with $f_1=0$ on $G^c$. Let $a_{k,i}:=\Norm{f_1\one_{Q_{k,i}}}_{L^{p_1}}$, and let $A_k$ be the norm of $(a_{k,i})_i$ in $\ell^u$; so $\Norm{f_1}_{\mathbf X_1}^{p_1}=\sum_kA_k^{p_1}$.

\emph{Small cubes.} Consider first the cubes $Q\in\mathcal S$ that meet some $Q_{k,i}$ with $\ell(Q)\le\ell(R_{k,i})$. Then $Q\subseteq3R_{k,i}\subseteq3Q^k$, and this holds for all $Q_{k',i'}$ that $Q$ meets; there are at most $C$ of them, and $k'=k$. We split $f_1$ on $Q$ accordingly. By \eqref{Lsp}, applied for every $(k,i)$ to the cubes $Q\subseteq3R_{k,i}$, the sum over the small cubes is at most
\[
 C\sum_{k,i}\Big(a_{k,i}\prod_{j\ge2}\Norm{f_j\one_{3R_{k,i}}}_{L^{p_j}}\prod_{j\ge1}\Norm{g_j\one_{3R_{k,i}}}_{L^{(p_j^*)'}}\Big)^{1/m}\le C\prod_{j=1}^m\Norm{f_j}_{\mathbf X_j}^{1/m}\Norm{g_j}_{\mathbf Y_j'}^{1/m}.
\]
Here we used H\"older's inequality for sums, which is possible because $\frac1u+\sum_{j\ge2}\frac1{p_j}+\sum_{j\ge1}(1-\frac1{p_j^*})=m+\alpha-\epsilon\ge m$, the bounded overlap of the sets $3R_{k,i}$, and $\sum_{k,i}a_{k,i}^u\le(\sum_kA_k^{p_1})^{u/p_1}$.

\emph{Large cubes.} If $\ell(Q)>\ell(R_{k,i})$ for all $Q_{k,i}$ that $Q$ meets, then these $R_{k,i}$ are contained in $3Q$. Let $F$ be equal to $\langle f_1\rangle_{r_1,R_{k,i}}$ on $R_{k,i}$, and $F:=0$ outside of the cubes $Q^k$. Then $\langle f_1\rangle_{r_1,Q}\le C\langle F\rangle_{r_1,3Q}$. By H\"older's inequality
\[
 \Norm{F\one_{R_{k,i}}}_{L^{p_1}}=\abs{R_{k,i}}^{-1/t_1}\Norm{f_1\one_{Q_{k,i}}}_{L^{r_1}}\le\abs{R_{k,i}}^{-1/t_1}\abs{Q_{k,i}}^{1/t_1}a_{k,i}=2^{-k/t_1}a_{k,i},
\]
and therefore $\Norm{F\one_{Q^k}}_{L^{p_1}}\le2^{-k/t_1}N_k^\epsilon A_k\le CA_k$, because $\frac1{p_1}-\frac1u=\epsilon$. So $\Norm F_{L^{p_1}}\le C\Norm{f_1}_{\mathbf X_1}$, and \eqref{Lsp} for $F,f_2,\dots,f_m$ and the cubes $3Q$ gives the bound for the sum over the large cubes.

\emph{Proof of \textup{(ii)}.} Let
\[
 T(h_1,\dots,h_m):=\sum_kk\,2^{k/r_1'}\Big(\int_{G_k}h_1\Big)\Big(\prod_{j=2}^m\int_{Q^k}h_j\Big)\one_{Q^k}.
\]
Let $\vec w\in A_{\vec p,(\vec r,s_\alpha)}$ be scalar. By Lemma \ref{basic}(ii) there is $\delta>0$ with $\int_{G_k}w_1^{-t_1}\le C2^{-\delta t_1k}\int_{Q^k}w_1^{-t_1}$. H\"older's inequality with $1=\frac1{r_1'}+\frac1{p_1}+\frac1{t_1}$ gives
\[
 2^{k/r_1'}\int_{G_k}\abs{h_1}\le\Norm{h_1w_1}_{L^{p_1}}\Big(\int_{G_k}w_1^{-t_1}\Big)^{1/t_1}\le C2^{-\delta k}\Norm{h_1w_1}_{L^{p_1}}\langle w_1^{-1}\rangle_{t_1,Q^k}.
\]
Moreover $\int_{Q^k}\abs{h_j}\le\Norm{h_jw_j}_{L^{p_j}}\langle w_j^{-1}\rangle_{t_j,Q^k}$ and $\Norm{\one_{Q^k}w}_{L^{p^*}}\le\langle w\rangle_{q,Q^k}$, because $p_j'\le t_j$ and $p^*\le q$. So the $k$-th term of the series has at most the norm $Ck2^{-\delta k}$ from $L^{\vec p}_{\vec w}$ to $L^{p^*}_w$. Hence $T$ is bounded, and it is compact as a limit in norm of operators of finite rank.

Now let $f_1:=2^{k/r_1}\one_{G_k}$ and $f_j:=\one_{Q^k}$ for $j\ge2$. Then $T(\vec f)=k\one_{Q^k}$ and
\[
 \Norm{f_1}_{\mathbf X_1}=2^{k/r_1}(2^{-k}N_k^{-1})^{1/p_1}N_k^{1/u}=2^{k/t_1}N_k^{-\epsilon}\le C .
\]
With $g_j:=\one_{Q^k}$ we have $\Norm{g_j}_{\mathbf Y_j'}=1$ and so $\Norm{\one_{Q^k}}_{\mathbf Y}\ge1$. For $k\to\infty$ we see that $T$ is not bounded from $\vec{\mathbf X}$ to $\mathbf Y$. By Theorem \ref{thmopt} the estimate \eqref{fracsp} does not hold for any $\rho_j>r_j$ and $\zeta\in(\frac1m,s)$. This can also be seen directly from the family $\{Q^k\}$ and these functions $f_j,g_j$, because $\langle f_1\rangle_{\rho_1,Q^k}=2^{k(\frac1{r_1}-\frac1{\rho_1})}$.
\end{proof}
\subsection{Exponents $r_j<1$}\label{sec:rone}
In \eqref{introlim} we assume that $r_j\ge1$. The following proposition shows that for compactness this is a natural restriction, if the bounds in the assumption (1) of Theorem \ref{thmA} depend only on the constant of the weights. If $\widetilde T$ is compact for matrix weights $V_1,\dots,V_m$, then $T$ is compact for the scalar weights $v_j=\abs{V_je_1}$, so the proposition can also be applied to the assumption (2) there. It is not used in the rest of the paper.

\begin{proposition}\label{prop:rone}
Let $r_1,\dots,r_m\in(0,\infty)$ and $s\in(0,\infty]$ with $\sum_j\frac1{r_j}>\frac1s$, and let $r_i<1$ for some $i$. Let $T$ be an $m$-linear operator on scalar functions with the following properties, where $\vec p,\vec p_0\ge\vec r$ and $p,p_0\le s$.
\begin{enumerate}[label=(\arabic*)]
\item $T$ is bounded from $L^{\vec p}_{\vec w}$ to $L^p_w$ for all scalar $\vec w\in A_{\vec p,(\vec r,s)}$, with a bound that is an increasing function of $[\vec w]_{\vec p,(\vec r,s)}$.
\item $T$ is compact from $L^{\vec p_0}_{\vec v}$ to $L^{p_0}_v$ for one tuple of scalar weights $\vec v$.
\end{enumerate}
Then $T=0$.
\end{proposition}
\begin{proof}
Let $i=1$. By extrapolation \cite[Theorem 2.2]{Nie1}, see also \cite[Theorem 1.2]{KLN}, $T$ is bounded from $L^{\vec u}$ to $L^u$ for all $\vec u>\vec r$ with $u<s$. We fix such a $\vec u$ with $u_1<1$ and $u_j<\infty$, and let $K$ be the norm. Let $f_j\in L^\infty_c$ be such that $v_j$ is bounded on the support of $f_j$; these functions are dense in $L^{u_j}$. Let $\epsilon_n$ be the Rademacher functions in the first coordinate of $\R^d$. By (2) there is a subsequence $(\epsilon_{n_l})$ such that $h_l:=T(\epsilon_{n_l}f_1,f_2,\dots,f_m)$ converges a.e.\ to a function $h$. The means $\frac1N\sum_{l\le N}\epsilon_{n_l}f_1$ tend to zero in $L^2$ as $N\to\infty$, and they are uniformly bounded with a common bounded support. So they tend to zero in $L^{u_1}$, and $\frac1N\sum_{l\le N}h_l\to0$ in $L^u$. Hence $h=0$. Since $\Norm{(1+\epsilon_n)f_1}_{L^{u_1}}\to2^{1-1/u_1}\Norm{f_1}_{L^{u_1}}$, Fatou's lemma gives
\[
 \Norm{T(f_1,\dots,f_m)}_{L^u}\le\liminf_{l\to\infty}\Norm{T((1+\epsilon_{n_l})f_1,f_2,\dots,f_m)}_{L^u}\le2^{1-1/u_1}K\prod_j\Norm{f_j}_{L^{u_j}} .
\]
So $K\le2^{1-1/u_1}K$, and $K=0$ because $u_1<1$.
\end{proof}

\section{Applications}\label{sec:app}
\subsection{Weighted bounds for commutators}\label{sec:wb}
Let $T$ be an $m$-linear operator on scalar functions, let $\vec b=(b_1,\dots,b_m)$ be complex valued functions in $\operatorname{BMO}(\R^d)$ and let $\gamma\in\{0,1,2,\dots\}^m$. We define
\[
 [T,\vec b]_\gamma(f_1,\dots,f_m):=\sum_{\delta\le\gamma}\Big(\prod_{j=1}^m\binom{\gamma_j}{\delta_j}(-1)^{\delta_j}b_j^{\gamma_j-\delta_j}\Big)\,T\big(b_1^{\delta_1}f_1,\dots,b_m^{\delta_m}f_m\big),
\]
which means formally that $\prod_j(b_j(x)-b_j(y_j))^{\gamma_j}$ is inserted in the kernel of $T$. Here $f_j\in L^\infty_c$, and $T$ is extended by continuity to $L^{\vec p}$ for some finite exponents, so that the terms are defined also for unbounded $b_j$. If $\gamma$ is the $i$-th unit vector $e_i$ and $b_i=b$, this is the commutator
\[
 [T,b]_i(f_1,\dots,f_m):=b\,T(f_1,\dots,f_m)-T(f_1,\dots,bf_i,\dots,f_m),
\]
as usual. Complex valued functions can be reduced to real valued ones. Let $b_j=u_j+\mathrm iv_j$ with real valued $u_j,v_j$. Since the numbers $0,1,\dots,\gamma_j$ are distinct, there are constants $c_{j,l}$, depending only on $\gamma_j$, with $(X+\mathrm iY)^{\gamma_j}=\sum_{l=0}^{\gamma_j}c_{j,l}(X+lY)^{\gamma_j}$ as polynomials in $X,Y$. The multiplications by $u_j,v_j$ and the operations $f_j\mapsto u_jf_j$, $f_j\mapsto v_jf_j$ commute with each other, so the definition gives
\begin{equation}\label{cpl}
 [T,\vec b]_\gamma=\sum_{l_1=0}^{\gamma_1}\cdots\sum_{l_m=0}^{\gamma_m}c_{1,l_1}\cdots c_{m,l_m}\,[T,(u_1+l_1v_1,\dots,u_m+l_mv_m)]_\gamma .
\end{equation}

It is well known that bounds for commutators follow from weighted bounds for $T$ by a Cauchy integral argument; for multilinear operators see \cite[Theorem 4.13]{BMMST}, \cite[Theorem 2.22]{LMO} and, on Banach function spaces, \cite[Theorem 1.6]{Cao}. We need a version for the classes $A_{\vec p,(\vec r,s)}$ and all $p^*\in(0,\infty)$.

\begin{theorem}\label{thm:comm}
Let the exponents be as in \eqref{exps}, and let $T$ be an $m$-linear operator that is bounded from $L^{\vec p}_{\vec w}$ to $L^{p^*}_w$ for every scalar tuple $\vec w\in A_{\vec p,(\vec r,s)}$. Then the same is true for $[T,\vec b]_\gamma$, for all $b_j\in\operatorname{BMO}(\R^d)$ and all $\gamma$, and
\[
 \Norm{[T,\vec b]_\gamma}_{L^{\vec p}_{\vec w}\to L^{p^*}_w}\le C\prod_j\Norm{b_j}_{\operatorname{BMO}}^{\gamma_j},
\]
where $0^0:=1$, and $C$ depends only on $d,m$, the exponents, $\gamma$, an upper bound for $[\vec w]$ and the function $N_T$.
\end{theorem}
\begin{proof}
By \eqref{cpl} we may assume that the $b_j$ are real valued. By Theorem \ref{T0} $N_T$ is finite. We may assume $\Norm{b_j}_{\operatorname{BMO}}=1$ for all $j$; if some $b_j$ is constant, then the commutator vanishes or does not depend on $b_j$. Let $[\vec w]\le t$. For $\zeta\in\C^m$ put $w_j^\zeta:=w_je^{\operatorname{Re}\zeta_jb_j}$ and $w^\zeta:=\prod_jw_j^\zeta$. By (F1) in Section \ref{secosc}, H\"older's inequality and the John--Nirenberg inequality there are $\varepsilon>0$ and $t'$, depending only on $t$, $d,m$ and the exponents, such that $[\vec w^{\,\zeta}]\le t'$ if $\abs{\zeta_j}\le\varepsilon$ for all $j$; here one uses that the averages of the $b_j$ over a ball cancel.

Assume first that the $b_j$ are bounded, and let $f_j\in L^\infty_c$ be such that $w_j^{\pm1}$ is bounded on $\supp f_j$. Consider
\[
 F_\zeta:=e^{\sum_j\zeta_jb_j}\,T\big(e^{-\zeta_1b_1}f_1,\dots,e^{-\zeta_mb_m}f_m\big).
\]
Expanding the exponentials and using that $T$ is bounded from $L^{\vec p}$ to $L^{p^*}$ we see, as in the proof of Lemma \ref{interp}, that $\zeta\mapsto F_\zeta(x)$ is an entire function on $\C^m$ for a.e.\ $x$, and that $\partial_\zeta^\gamma F_\zeta(x)|_{\zeta=0}=[T,\vec b]_\gamma(\vec f)(x)$. Let $D_\varepsilon:=\{\zeta:\abs{\zeta_j}\le\varepsilon\}$. By Cauchy's estimates in every variable, and since $\abs{F_\zeta(x)}^{p^*}$ is subharmonic in each of the variables $\zeta_1,\dots,\zeta_m$,
\[
 \abs{[T,\vec b]_\gamma(\vec f)(x)}^{p^*}\le C\sup_{\zeta\in D_{\varepsilon/2}}\abs{F_\zeta(x)}^{p^*}\le C\avint_{D_\varepsilon}\abs{F_\zeta(x)}^{p^*}\ud\zeta .
\]
Moreover
\[
 \Norm{F_\zeta}_{L^{p^*}_w}=\Norm{T(e^{-\zeta_1b_1}f_1,\dots,e^{-\zeta_mb_m}f_m)}_{L^{p^*}_{w^\zeta}}\le N_T(t')\prod_j\Norm{e^{-\zeta_jb_j}f_j}_{L^{p_j}_{w_j^\zeta}}=N_T(t')\prod_j\Norm{f_j}_{L^{p_j}_{w_j}}
\]
for $\zeta\in D_\varepsilon$. Multiply the previous inequality by $w^{p^*}$ and integrate. This proves the claim for bounded $b_j$, with a constant that does not depend on $\Norm{b_j}_\infty$.

In general let $b_j^N:=\max(-N,\min(b_j,N))$, whose norm in $\operatorname{BMO}$ is at most $C$. For $f_j$ as above $(b_j^N)^{\delta_j}f_j\to b_j^{\delta_j}f_j$ in $L^{p_j}$, so a subsequence of $[T,\vec b^N]_\gamma(\vec f)$ converges to $[T,\vec b]_\gamma(\vec f)$ a.e. Now use Fatou's lemma and density.
\end{proof}

Together with the extrapolation theorems we get the following corollary.

\begin{corollary}\label{cor:comm}
Theorem \ref{thmcomm} holds. More generally, let $T$ satisfy the assumption \textup{(1)} in the setting of Theorem \ref{thmopt}, where we suppose that \textup{(c)} holds, or in the setting of Theorem \ref{thmD}, and let $b_1,\dots,b_m\in\operatorname{BMO}(\R^d)$. Then the extension of $[T,\vec b]_\gamma$ is bounded from $\vec{\mathbf X}$ to $\mathbf Y$ and from $L^{\vec p}_{\vec V}$ to $L^{p^*}_{\mathbf V}$, respectively, with norm at most $C\prod_j\Norm{b_j}_{\operatorname{BMO}}^{\gamma_j}$, where $C$ does not depend on $\vec b$. If also \textup{(2)} holds for $[T,\vec b]_\gamma$ in place of $T$, then this extension is compact.
\end{corollary}
\begin{proof}
Let $\vec u$ be strictly admissible and $S:=[T,\vec b]_\gamma$. By Proposition \ref{infexp}(i) and Theorem \ref{thm:comm}, for the exponents $\vec u$, the operator $S$ satisfies (1) for $\vec u$, and $N_S(t)\le C(t)\prod_j\Norm{b_j}_{\operatorname{BMO}}^{\gamma_j}$. So we can apply Theorems \ref{thmopt} and \ref{thmD} to $S$, and it remains to prove the bounds for the norms. In the setting of Theorem \ref{thmopt} we take $\vec u$ with $\frac1{u^*}<m$, and the bound is \eqref{SXY}. In the setting of Theorem \ref{thmD} let first $p_j<\infty$ for all $j$. Then we take $\vec u=\vec p$ and use Theorem \ref{T1}. Otherwise $\frac1{p^*}<m$, and by the proof of Theorem \ref{thmD} the claim is contained in the setting of Theorem \ref{thmopt}. Theorem \ref{thmcomm} is the case $\alpha=0$, $\mathbf Y_j=\mathbf X_j$ of Theorem \ref{thmopt}.
\end{proof}
By Proposition \ref{prop:Leb}(ii) and Lemma \ref{Xtensor}(iii) the results below for spaces that satisfy the maximal condition contain those for $\mathbf X_j=L^{p_j}_{V_j}$ and $\mathbf X=L^p_{\mathbf V}$, where $\vec p>\vec r$, $p<s$ and $\vec V\in A_{\vec p,(\vec r,s)}$.

\subsection{Commutators of multilinear operators}\label{sec:multi}
The next lemma reduces iterated commutators to those of first order.

\begin{lemma}\label{lem:iter}
Let $T$ be as in Theorem \ref{thm:comm} and $1\le i\le m$. Suppose that $[T,b]_i$ is compact from $L^{\vec p}$ to $L^{p^*}$ for all real $b\in C_c^\infty(\R^d)$. Then $[T,\vec b]_\gamma$ is compact from $L^{\vec p}$ to $L^{p^*}$ for all $b_1,\dots,b_m\in\operatorname{CMO}$ and all $\gamma$ with $\gamma_i\ge1$.
\end{lemma}
\begin{proof}
By \eqref{cpl} we may assume that the $b_j$ are real valued. Assume first that $b_j\in C_c^\infty(\R^d)$ for all $j$. For $1\le l\le m$ and the unit vector $e_l$ the definition gives
\[
 [T,\vec b]_{\gamma+e_l}(f_1,\dots,f_m)=b_l\,[T,\vec b]_\gamma(f_1,\dots,f_m)-[T,\vec b]_\gamma(f_1,\dots,b_lf_l,\dots,f_m).
\]
Multiplication by $b_l$ is bounded on $L^{p_l}$ and on $L^{p^*}$. So if $[T,\vec b]_\gamma$ is compact, then so is $[T,\vec b]_{\gamma+e_l}$, and the claim follows by induction, starting with $\gamma=e_i$.

In general we choose real $b_j^{(k)}\in C_c^\infty(\R^d)$ that converge to $b_j$ in $\operatorname{BMO}(\R^d)$. The operator $[T,\vec b]_\gamma$ is a homogeneous polynomial of degree $\gamma_j$ in $b_j$. By Theorem \ref{thm:comm} with $\vec w=(1,\dots,1)$ and the polarisation formula, the corresponding multilinear map in the functions $b_j$ is bounded with respect to the norm of $\operatorname{BMO}(\R^d)$ and the operator norm. Therefore $[T,\vec b^{(k)}]_\gamma\to[T,\vec b]_\gamma$ in the operator norm, and limits of compact operators are compact.
\end{proof}

We now list some operators to which the results apply, and prove a more precise version of Theorem \ref{thmapp}. For more information about these operators and for their history we refer to \cite[Section 5]{COY} and \cite[Section 6]{Cao}. Here $m$-linear Calder\'on--Zygmund operators are defined as in \cite[Section 5.1]{COY}: for one tuple of exponents $p_j\in(1,\infty)$ the operator is bounded from $L^{\vec p}$ to $L^p$, and the modulus of continuity of its kernel satisfies a Dini condition. Let $T_\sigma$ be the $m$-linear pseudo-differential operator with symbol $\sigma(x,\xi)$, $\xi\in(\R^d)^m$, where $\sigma\in S^\nu_{\rho_0,\delta_0}$ means that $\abs{\partial_x^a\partial_\xi^{a'}\sigma(x,\xi)}\le C_{a,a'}(1+\abs\xi)^{\nu-\rho_0\abs{a'}+\delta_0\abs a}$ for all multi-indices $a,a'$. If $\sigma$ does not depend on $x$, then $T_\sigma$ is a Fourier multiplier; we write $\sigma\in\mathcal W^\theta$ if $\sigma$ is bounded and the norms of $\Phi\,\sigma(2^l\,\cdot)$ in the Sobolev space $W^{\theta,2}(\R^{md})$ are bounded uniformly for all integers $l$, where $\Phi$ is a smooth function supported in an annulus around zero whose dyadic dilates sum up to one on $\R^{md}\setminus\{0\}$. The bilinear Bochner--Riesz mean $B^\lambda$ is the multiplier with symbol $(1-\abs{\xi_1}^2-\abs{\xi_2}^2)_+^\lambda$. For $\Omega\in L^\rho(S^{2d-1})$ with mean zero let $T_\Omega$ be the bilinear singular integral with kernel $\Omega(z/\abs z)\abs z^{-2d}$, $z=(x-y_1,x-y_2)$.

\begin{theorem}\label{thm:list}
Let $T$, $\vec r$ and $s$ be as in one of the following cases.
\begin{enumerate}[label=(\alph*)]
\item $T$ is an $m$-linear Calder\'on--Zygmund operator, and $r_j=1$, $s=\infty$.
\item $T=T_\sigma$ with $\sigma\in S^\nu_{\rho_0,\delta_0}$, $0\le\rho_0,\delta_0\le1$ and $\nu<-md(1-\rho_0)$, and $r_j=1$, $s=\infty$.
\item $m=2$, $d\ge2$ and $T=B^{d-1/2}$, and $r_j=1$, $s=\infty$.
\item $T=T_\sigma$ is a Fourier multiplier with $\sigma\in\mathcal W^\theta$ and $\frac{md}2<\theta\le md$; $1\le r_j<2$ with $\sum_j\frac1{r_j}=\frac \theta d$, and $s=\infty$.
\item $m=2$ and $T=T_\Omega$ with $\Omega\in L^\rho(S^{2d-1})$, $\frac43<\rho\le\infty$. If $\rho=\infty$, then $r_j=1$, $s=\infty$, and otherwise
\[
 \max\Big\{\frac{24d+3\rho-4}{8d+3\rho-4},\frac{24d+\rho}{8d+\rho}\Big\}<r_1,r_2,s'<3 .
\]
\end{enumerate}
Let $\gamma\ne0$, let $b_1,\dots,b_m\in\operatorname{CMO}$, and let $\mathbf X_1,\dots,\mathbf X_m$ be directional Banach function spaces that satisfy the maximal condition for these $\vec r$ and $s$. Then the extension of $[T,\vec b]_\gamma$ is compact from $\vec{\mathbf X}$ to $\mathbf X$.
\end{theorem}
\begin{proof}
The conditions \eqref{introlim} are satisfied; in case (e) with $\rho<\infty$ note that $\frac1{r_1}+\frac1{r_2}>\frac23>\frac1s$. We use that for some $\vec p>\vec r$ with $p<s$ and finite $p_j$ the following is known: $T$ is bounded from $L^{\vec p}_{\vec w}$ to $L^p_w$ for all scalar $\vec w\in A_{\vec p,(\vec r,s)}$, and $[T,b]_i$ is compact from $L^{\vec p}$ to $L^p$ for all real $b\in C_c^\infty(\R^d)$ and all $i$. For (a) see \cite[Theorem 5.1 and (5.1)]{COY}, and for (b) see \cite[Theorems 2.22 and 2.23]{CIRXY}. In case (c) the boundedness is due to Jotsaroop, Shrivastava and Shuin \cite[Theorem 1.6]{JSS}, and the compactness is \cite[Theorem 5.15]{COY}.

In case (d) the boundedness is due to Jiao \cite[Theorem 1.1]{Jiao}; for $m=1$ and integer $\theta$ see also \cite[Theorem 1]{KW}. For the compactness let $\sigma_l:=\Phi\,\sigma(2^l\,\cdot)$ and $\mu_j:=\frac d{r_j}\in(\frac d2,d]$; so $\sum_j\mu_j=\theta$ and $\prod_j(1+\abs{\xi_j}^2)^{\mu_j/2}\le(1+\abs\xi^2)^{\theta/2}$. Therefore the functions $\sigma_l$ are also bounded in the Sobolev space with the product weight $\prod_j(1+\abs{\xi_j}^2)^{\mu_j/2}$ on the Fourier side, and Zhou and Li \cite[Theorem 2]{ZL} proved that $[T,b]_i$ is compact from $L^{\vec p}$ to $L^p$ if $r_j<p_j<\infty$ and $p>1$; see also \cite[Theorem 5.9]{COY} and, for $m=2$, \cite{Hu}.

In case (e) with $\rho=\infty$ we take $\vec p=(2,2)$. The boundedness was proved by Chen, He and Song \cite[Theorem 1.1]{CHS}. If $\rho<\infty$, we take $\vec p=(3,3)$, $p=\frac32$; this is possible because of $r_1,r_2,s'<3$. The boundedness for these exponents is contained in a result of Grafakos, Wang and Xue \cite[Corollary 1.2]{GWX}. In these two cases the compactness was proved in \cite[(5.49) and (5.50)]{COY}, respectively. By Lemma \ref{lem:iter} the operator $[T,\vec b]_\gamma$ is compact from $L^{\vec p}$ to $L^p$. Now apply Corollary \ref{cor:comm}.
\end{proof}

For bilinear Calder\'on--Zygmund operators the compactness of first order commutators without weights goes back to B\'enyi and Torres \cite{BT}. For Banach function spaces of scalar functions the cases (a)--(c), (d) with $r_j>1$ and (e) with $\rho<\infty$ are contained in \cite[Theorem 1.9]{Cao}; the details are given there for commutators of first order, see \cite[Theorems 6.9, 6.12 and 6.10]{Cao}. For $m=1$, matrix weighted Lebesgue spaces, kernels with a H\"older condition and commutators of first order the compactness in case (a) is contained in \cite[Theorem B]{LLSW}, where also two matrix weights and matrix valued symbols are considered; that such a result can be proved by the method of \cite{LS} is mentioned in \cite[Remark 5.4]{LS}.

The next corollary is an application of Theorems \ref{thmone} and \ref{thmoneoff}. It shows that for commutators, too, the compactness does not depend on the choice of the spaces, if they satisfy the conditions in these theorems.

\begin{corollary}\label{cor:onecomm}
Let $T$ satisfy the assumption \textup{(1)} in Theorem \ref{thmopt}, let $b_1,\dots,b_m\in\operatorname{BMO}(\R^d)$ and $\gamma\in\{0,1,2,\dots\}^m$, and let $S$ be the extension of $[T,\vec b]_\gamma$. Let $\mathbf Z_j,\mathbf U_j$ be directional Banach function spaces over $\C^{k_j}$ which for $\alpha\ge0$ satisfy \textup{(c)} in Theorem \ref{thmopt} and \eqref{relone}, and suppose that the set of all $S(\vec f)$ with $f_j\in\mathbf Z_j\cap L^\infty_c$ and $\Norm{f_j}_{\mathbf Z_j}\le1$ is relatively compact in the target space $\mathbf U$ for $\mathbf U_1,\dots,\mathbf U_m$. Then $S$ is compact from $\vec{\mathbf X}$ to $\mathbf Y$ for all directional Banach function spaces $\mathbf X_j,\mathbf Y_j$ that satisfy \textup{(c)} in Theorem \ref{thmopt}, where $\mathbf Y$ is the target space for $\mathbf Y_1,\dots,\mathbf Y_m$, and from $L^{\vec p}_{\vec V}$ to $L^{p^*}_{\mathbf V}$ for all $\vec p$ and $\vec V$ as in Theorem \ref{thmD}.

In particular, let $T$ satisfy the assumption \textup{(1)} in Theorem \ref{thmA}. If $S$ is compact on one tuple of directional Banach function spaces that satisfy the maximal condition for $\vec r$ and $s$, then it is compact on all of them.
\end{corollary}
\begin{proof}
By Proposition \ref{infexp}(i) and Theorem \ref{thm:comm} the operator $[T,\vec b]_\gamma$ satisfies (1) in Theorem \ref{thmopt} for strictly admissible exponents. So Theorem \ref{thmoneoff} shows that it satisfies (2), and we use Theorems \ref{thmopt} and \ref{thmD}. The second part is the case $\alpha=0$, $\mathbf U_j=\mathbf Z_j$, $\mathbf Y_j=\mathbf X_j$.
\end{proof}
For example, the corollary applies to all operators in Theorem \ref{thm:list}, and with $\alpha=\frac\beta d$ to the operators $I_\beta$ below. By Proposition \ref{prop:Leb}(iii) and the condition after Theorem \ref{thmoneoff} one can take the weak Lebesgue spaces $\mathbf Z_j=L^{p_j,\infty}$ and $\mathbf U_j=L^{p_j^*,\infty}$ of scalar functions with exponents as in that proposition. The target space is $L^{p^*,\infty}$ with equivalent quasi-norms: one estimate follows from multiples of the functions $g_j=\one_E$ with $E\subseteq\{\abs h>\lambda\}$ in \eqref{introtarget}, and the other one from H\"older's inequality, since every function in $L^{p^*,\infty}$ is a product of functions in the spaces $L^{p_j^*,\infty}$. So if one of these commutators is compact between weak Lebesgue spaces with such exponents, then it is compact on all matrix weighted Lebesgue spaces in Theorem \ref{thmD}.

We turn to multilinear fractional integrals. For $0<\beta<md$ let
\[
 I_\beta(f_1,\dots,f_m)(x):=\int_{(\R^d)^m}\frac{f_1(y_1)\cdots f_m(y_m)}{(\abs{x-y_1}^2+\dots+\abs{x-y_m}^2)^{(md-\beta)/2}}\ud y_1\cdots\ud y_m .
\]

\begin{theorem}\label{thm:fracmain}
Let $\gamma\ne0$, let $b_1,\dots,b_m\in\operatorname{CMO}$, let $0<\beta<md$, and let $1<p_j\le\infty$ be such that $\frac1{p^*}:=\sum_j\frac1{p_j}-\frac\beta d>0$. Then the extension of $[I_\beta,\vec b]_\gamma$ is compact from $L^{\vec p}_{\vec V}$ to $L^{p^*}_{\mathbf V}$ for all matrix weights with
\[
 \sup_Q\Big(\avint_Q\prod_{j=1}^m\Big(\avint_Q\Norm{V_j(x)V_j(y)^{-1}}^{p_j'}\ud y\Big)^{p^*/p_j'}\ud x\Big)^{1/p^*}<\infty .
\]
\end{theorem}

For the proof we need the compactness without weights. We give a short argument, which covers all $1<p_j<\infty$ and all $p^*<\infty$. For $m=2$ and $p^*\ge1$ this is due to B\'enyi, Dami\'an, Moen and Torres \cite[Theorem 2.1]{BDMT}; for general $m$ and $p^*$ see also \cite[Theorem 5.6 and the proof of Theorem 5.8]{COY}.

\begin{lemma}\label{lem:frac}
Let $0<\beta<md$, $1<p_j<\infty$ and $\frac1{p^*}:=\sum_j\frac1{p_j}-\frac\beta d>0$. Then $[I_\beta,b]_i$ is compact from $L^{\vec p}$ to $L^{p^*}$ for all $b\in C_c^\infty(\R^d)$ and $1\le i\le m$.
\end{lemma}
\begin{proof}
The factorisation of the kernel below is the one in the proof of \cite[Theorem 2.1]{BDMT}. Let $\supp b\subseteq B$ for a ball $B$, and let $\theta=\theta(x,\vec y):=(\sum_j\abs{x-y_j}^2)^{1/2}$. The kernel of the commutator is $(b(x)-b(y_i))\theta^{\beta-md}$. For $0<\eta<\frac12$ and $R>1$ choose a continuous function $\varphi$ on $(0,\infty)$ with $0\le\varphi\le1$, $\varphi=1$ on $[2\eta,R]$ and $\varphi=0$ outside $[\eta,2R]$, and let $S_{\eta,R}$ be the operator with kernel $\varphi(\theta)(b(x)-b(y_i))\theta^{\beta-md}$. This kernel is continuous. If it does not vanish, then $\theta\le2R$, and $x\in B$ or $y_i\in B$; so it has compact support. Hence it can be approximated uniformly by finite sums of products $g_0(x)g_1(y_1)\cdots g_m(y_m)$ of continuous functions with supports in a fixed ball. The corresponding operators have finite rank and converge to $S_{\eta,R}$ in norm, so $S_{\eta,R}$ is compact.

It remains to estimate the difference. Since $\abs{b(x)-b(y_i)}\le C\min(1,\theta)$, the kernel of $[I_\beta,b]_i-S_{\eta,R}$ is bounded by
\[
 C\eta\,\theta^{\beta-md}+C\,\one_B(x)\one_{\{\theta>R\}}\theta^{\beta-md}+C\,\one_B(y_i)\one_{\{\theta>R\}}\theta^{\beta-md}.
\]
The first term gives an operator of norm at most $C\eta$, because $I_\beta$ is bounded from $L^{\vec p}$ to $L^{p^*}$: with $\beta_j:=\frac\beta{p_j}\big(\sum_l\frac1{p_l}\big)^{-1}\in(0,\frac d{p_j})$ we have $\theta^{\beta-md}\le\prod_j\abs{x-y_j}^{\beta_j-d}$, and one can use the Hardy--Littlewood--Sobolev inequality in every variable and H\"older's inequality. For the second term we decompose $\{\theta>R\}$ into dyadic annuli and use H\"older's inequality; it yields at most
\[
 C\,\one_B(x)\sum_{l\ge0}(2^lR)^{\beta-md}\prod_j(2^lR)^{d/p_j'}\Norm{f_j}_{L^{p_j}}\le C\,\one_B(x)\,R^{-d/p^*}\prod_j\Norm{f_j}_{L^{p_j}} .
\]
For the third term let $\varepsilon>0$ be so small that $\frac1a:=\frac1{p_i}+\frac\varepsilon d<1$. We have $\frac{\beta+\varepsilon}d<\sum_l\frac1{p_l}+\frac\varepsilon d=\frac1a+\sum_{j\ne i}\frac1{p_j}<m$, because $\frac1{p^*}>0$. Moreover $\theta^{\beta-md}\le R^{-\varepsilon}\theta^{\beta+\varepsilon-md}$ if $\theta>R$. As $I_{\beta+\varepsilon}$ maps $L^a\times\prod_{j\ne i}L^{p_j}$ to $L^{p^*}$, with $L^a$ in the $i$-th place, and $\Norm{\one_Bf_i}_{L^a}\le C\Norm{f_i}_{L^{p_i}}$, we get an operator of norm at most $CR^{-\varepsilon}$. So $S_{\eta,R}\to[I_\beta,b]_i$ in norm as $\eta\to0$ and $R\to\infty$.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:fracmain}]
We choose $1<p_{0,j}<\infty$ with $\frac\beta d<\sum_j\frac1{p_{0,j}}<\min(m,1+\frac\beta d)$ and let $\frac1{p_0^*}:=\sum_j\frac1{p_{0,j}}-\frac\beta d$; so $1<p_0^*<\infty$. Moen \cite[Theorem 3.5]{Moe} proved that $I_\beta$ is bounded from $L^{\vec p_0}_{\vec w}$ to $L^{p_0^*}_w$ for all scalar weights with
\[
 \sup_Q\Big(\avint_Qw^{p_0^*}\Big)^{1/p_0^*}\prod_{j=1}^m\Big(\avint_Qw_j^{-p_{0,j}'}\Big)^{1/p_{0,j}'}<\infty ,
\]
which is the class $A_{\vec p_0,(\vec r,s_\alpha)}$ in Theorem \ref{thmD} with $r_j=1$, $s=\infty$, $\alpha=\frac\beta d$. By Lemmas \ref{lem:frac} and \ref{lem:iter} the operator $[I_\beta,\vec b]_\gamma$ is compact from $L^{\vec p_0}$ to $L^{p_0^*}$. Now apply Theorem \ref{thm:comm} and Theorem \ref{thmD}.
\end{proof}

For $m=2$, scalar weights and finite $p_j$ with $\frac1{p_1}+\frac1{p_2}<1$, results of this type for weighted Lebesgue spaces and $\gamma\in\{(1,0),(0,1),(1,1)\}$ are contained in \cite[Theorems 6.9 and 7.3]{HL2} (with $b_1=b_2$ in the case of $I_\beta$), and for first order commutators the restriction on the $p_j$ was removed in \cite{COY}. Without weights, and also for weights that satisfy separate conditions, it was shown before for $m=2$ and target exponents larger than $1$ that the commutator is compact if and only if $b\in\operatorname{CMO}$, by Chaffee and Torres \cite[Theorem 3.1]{ChTo} for commutators of first order and by Wang, Zhou and Teng \cite[Theorem 1.2]{WZT} for iterated ones. For $m=1$ and matrix weights bounds for fractional integrals are proved in \cite[Theorem 1.4]{IM}, see also \cite{YYZ}, and for their iterated commutators in \cite{CULM}. For directional Banach function spaces Theorem \ref{thmopt} gives the following result.

\begin{corollary}\label{cor:fracdir}
Let $0<\beta<md$, and let $\mathbf X_j,\mathbf Y_j$ be directional Banach function spaces over $\C^{n_j}$. Suppose that there are $\rho_j>1$, $\zeta\in(\frac1m,\infty)$ and $C$ such that for all sparse families $\mathcal S$ and all $f_j\in\mathbf X_j$, $g_j\in\mathbf Y_j'$
\[
 \sum_{Q\in\mathcal S}\abs Q^{1+\frac\beta{md}}A_Q^{\vec\rho,\zeta}(\vec f,\vec g)\le C\prod_{j=1}^m\Norm{f_j}_{\mathbf X_j}^{1/m}\Norm{g_j}_{\mathbf Y_j'}^{1/m} .
\]
Let $\mathbf Y$ be the target space for $\mathbf Y_1,\dots,\mathbf Y_m$, and let $\gamma\ne0$. Then the extension of $[I_\beta,\vec b]_\gamma$ is bounded from $\vec{\mathbf X}$ to $\mathbf Y$ for all $b_1,\dots,b_m\in\operatorname{BMO}(\R^d)$, and it is compact if $b_1,\dots,b_m\in\operatorname{CMO}$.
\end{corollary}
\begin{proof}
This is (c) in Theorem \ref{thmopt} for $r_j=1$, $s=\infty$ and $\alpha=\frac\beta d\in(0,m)$. Let $\vec p_0$ be as in the proof of Theorem \ref{thm:fracmain}. As we have seen there, $I_\beta$ is bounded from $L^{\vec p_0}_{\vec w}$ to $L^{p_0^*}_w$ for all scalar $\vec w\in A_{\vec p_0,(\vec r,s_\alpha)}$, and if $b_j\in\operatorname{CMO}$, then $[I_\beta,\vec b]_\gamma$ is compact from $L^{\vec p_0}$ to $L^{p_0^*}$. Now apply Corollary \ref{cor:comm} in the setting of Theorem \ref{thmopt}.
\end{proof}
The boundedness of $I_\beta$ itself follows in the same way. For matrix weights, and for directional spaces $\mathbf X_j$, $\mathbf Y_j$ that are related by multiplication with functions in Lebesgue spaces, it is proved in \cite[Theorem 13.4]{KLN}.

\subsection{Operators that are compact for all scalar weights}
If compactness is already known for all scalar weights, then Theorems \ref{thmA} and \ref{thmD} take the following simple form.

\begin{corollary}\label{cor:up}
Let $\vec r,s,\alpha$ and $\vec p$ be as in Theorem \ref{thmD}, and let $\vec p_0$ satisfy \eqref{admC}. If an $m$-linear operator $T$ is compact from $L^{\vec p_0}_{\vec w}$ to $L^{p_0^*}_w$ for all scalar tuples $\vec w\in A_{\vec p_0,(\vec r,s_\alpha)}$, then $\widetilde T$ is compact from $L^{\vec p}_{\vec V}$ to $L^{p^*}_{\mathbf V}$ for all tuples of matrix weights $\vec V\in A_{\vec p,(\vec r,s_\alpha)}$. If $\alpha=0$ and \eqref{introlim} holds, then $\widetilde T$ is also compact from $\vec{\mathbf X}$ to $\mathbf X$ for all directional Banach function spaces that satisfy the maximal condition for $\vec r$ and $s$.
\end{corollary}

An example is provided by the bilinear operators studied by Cao, Liu, Si and Yabuta \cite{CLSY}. They proved that a bilinear operator $T$ with a standard Calder\'on--Zygmund kernel is compact from $L^{p_1}_{w_1}\times L^{p_2}_{w_2}$ to $L^p_w$ for all $1<p_1,p_2\le\infty$ with $\frac1p=\frac1{p_1}+\frac1{p_2}>0$ and all scalar $\vec w\in A_{\vec p}$ if and only if the kernel is a compact Calder\'on--Zygmund kernel, $T$ has the weak compactness property, and $T(1,1)$, $T^{*1}(1,1)$, $T^{*2}(1,1)$ belong to $\operatorname{CMO}$; see \cite[Theorem 1.1]{CLSY}, also for the definitions. For the compactness without weights see also \cite[Theorem 1.1]{JLi}, and \cite{FGW} for $m$-linear operators and a condition in terms of wavelets.

\begin{corollary}\label{cor:compactCZ}
Let $T$ be a bilinear operator with a compact Calder\'on--Zygmund kernel and the weak compactness property, and let $T(1,1)$, $T^{*1}(1,1)$ and $T^{*2}(1,1)$ belong to $\operatorname{CMO}$. Then $\widetilde T$ is compact from $\mathbf X_1\times\mathbf X_2$ to $\mathbf X$ for all directional Banach function spaces that satisfy the maximal condition for $r_1=r_2=1$, $s=\infty$.
\end{corollary}

By \cite[Theorems 1.15--1.18]{CLSY} this applies to bilinear paraproducts with symbols in $\operatorname{CMO}$, both to continuous ones and to dyadic ones that are defined with smooth wavelets, to bilinear pseudo-differential operators with symbols in $S^0_{1,\delta_0}$, $0\le\delta_0<1$, for which the constants in the symbol estimates can be replaced by bounded functions of $(x,\xi)$ that tend to zero at infinity, and to the commutators of Lipschitz functions with bilinear pseudo-differential operators whose symbols satisfy the same condition for $S^1_{1,0}$. For Banach function spaces of scalar functions see \cite[Theorem 6.15]{Cao}.

\subsection{Further applications}\label{sec:furtherproofs}
We state and prove the results (2)--(4) of Section \ref{sec:further}.

\emph{Rough singular integrals.} Let $1<\rho\le\infty$, and let $\Omega\in L^\rho(S^{md-1})$ have mean value zero. Let $T_\Omega$ be the $m$-linear singular integral with kernel $K(\vec y)=\Omega(\vec y/\abs{\vec y})\abs{\vec y}^{-md}$, evaluated at $(x-y_1,\dots,x-y_m)$.

\begin{proposition}\label{prop:rough}
Let $\gamma\ne0$ and $b_1,\dots,b_m\in\operatorname{CMO}$. Let $m=1$, $\rho<\infty$, $r_1=\rho'$ and $s=\infty$, or let $m\ge2$ and let $r_1,\dots,r_m,s\in(1,\infty)$ satisfy $\sum_{j\le m}\frac1{r_j}>\frac1s$ and, with $r_{m+1}:=s'$,
\[
 \sum_{j\in I}\frac1{r_j}+\frac{\abs I-1}\rho<\abs I\qquad\text{for all nonempty }I\subseteq\{1,\dots,m+1\};
\]
for $d=1$ the last condition is not needed for $I=\{1,\dots,m+1\}$. (These are the assumptions of \cite[Theorems 6.7 and 6.10]{Cao}, with $q=\rho$ there.) Then the extension of $[T_\Omega,\vec b]_\gamma$ is compact from $\vec{\mathbf X}$ to $\mathbf X$ for all directional Banach function spaces that satisfy the maximal condition for these $r_j$ and $s$.
\end{proposition}
\begin{proof}
Let $m=1$ and $\rho'<p<\infty$. For scalar weights, $w\in A_{p,(\rho',\infty)}$ means that $w^p$ is in the Muckenhoupt class \eqref{usualA} with $a=p/\rho'$. For these weights $T_\Omega$ is bounded on $L^p_w$ by \cite[Theorem 8.1]{HL}, and $[T_\Omega,b]_1$ is compact on $L^p$ for real $b\in C_c^\infty(\R^d)$ by \cite[Section 8]{HL}. The claim follows from Lemma \ref{lem:iter} and Corollary \ref{cor:comm}.

Let $m\ge2$. We follow the strategy of \cite[Section 5]{COY} and \cite[Theorem 6.10]{Cao}. Choose $p_j\in(r_j,\infty)$ with $p<s$. By \cite[Theorems 1.2 and 2.2]{CDY}, see also \cite[Theorem 6.7]{Cao}, $T_\Omega$ is bounded from $L^{\vec p}_{\vec w}$ to $L^p_w$ for all scalar $\vec w\in A_{\vec p,(\vec r,s)}$. By Lemma \ref{lem:iter} and Corollary \ref{cor:comm} it is enough to show that $[T_\Omega,b]_i$ is compact from $L^{\vec p}$ to $L^p$ for $b\in C_c^\infty(\R^d)$. Since $p_j>r_j$, the assumptions on $r_1,\dots,r_m$ imply that
\begin{equation}\label{rH}
 \sum_{j\in I}\frac1{p_j}+\frac{\abs I-1}\rho<\abs I\qquad\text{for all nonempty }I\subseteq\{1,\dots,m\},
\end{equation}
and this remains true for a large finite $\rho$ if $\rho=\infty$. Under this condition Dosidis and Slav\'ikov\'a \cite[Section 2]{DS} wrote $T_\Omega=\sum_{k=-\infty}^\infty T_k$, where $\Norm{T_k}_{L^{\vec p}\to L^p}\le C2^{-\varepsilon\abs k}$ with $\varepsilon>0$, and $T_k$ has the kernel $K_k(\vec y)=\sum_{l=-\infty}^\infty2^{-lmd}K_k^0(2^{-l}\vec y)$. Here $K_k^0$ is the convolution of an integrable function with compact support and a Schwartz function whose Fourier transform is supported in an annulus. So $\abs{\partial^\nu K_k^0(\vec y)}\le C_{k,\nu,N}(1+\abs{\vec y})^{-N}$ for all $N$, and summing over $l$ we get $\abs{\partial^\nu K_k(\vec y)}\le C_{k,\nu}\abs{\vec y}^{-md-\abs\nu}$. The partial sums of the multipliers $\sum_l\widehat{K_k^0}(2^l\,\cdot)$ are uniformly bounded and converge pointwise on $\R^{md}\setminus\{0\}$, so $K_k$ is the kernel of $T_k$ away from the diagonal. Since \eqref{rH} also holds for some exponents with $\sum_j\frac1{p_j}<1$, $T_k$ is an $m$-linear Calder\'on--Zygmund operator. By Theorem \ref{thm:list}(a) $[T_k,b]_i$ is compact from $L^{\vec p}$ to $L^p$. As $b$ is bounded, $\sum_{\abs k\le N}[T_k,b]_i\to[T_\Omega,b]_i$ in the operator norm as $N\to\infty$, and so $[T_\Omega,b]_i$ is compact.
\end{proof}
By Definition \ref{def:max} the maximal condition for given $\vec r$ and $s$ implies the one for some larger $r_j$ and some smaller $s$. So the proposition also holds for $s=\infty$ and $r_1=\dots=r_m=\rho'$, for all $m\ge1$ and $1<\rho\le\infty$, where $\rho'=1$ if $\rho=\infty$. For $m=2$ the proposition contains the case (e) in Theorem \ref{thm:list}, whose proof does not depend on \cite{CDY}.

For $m\ge2$, scalar functions and commutators of first order the proposition is \cite[Theorem 6.10]{Cao}. Weighted bounds for $T_\Omega$ with $m\ge2$, $r_j=\rho'$ and $s=\infty$ were proved by Park \cite{Park}. For $m=1$ Laukkarinen and Sinko \cite[Theorem 5.2]{LS} proved the compactness on $L^p_W$ for $W^{\rho'}\in A_{p/\rho'}$ and $\Omega\in L^{\rho+\varepsilon}(S^{d-1})$; these weights are contained in $A_{p,(\rho',\infty)}$ by the Cordes inequality $\Norm{A^\theta B^\theta}\le\Norm{AB}^\theta$ for positive definite $A,B$ and $0\le\theta\le1$. As explained in \cite[Remark 5.3]{LS}, the case $\Omega\in L^\rho(S^{d-1})$ is not covered there, because matrix $A_p$ weights in general do not have the self-improvement property of scalar ones. This case is included in Proposition \ref{prop:rough}, since we need the weighted bounds for $T_\Omega$ only for scalar weights.

\emph{Operators with values in a Hilbert space.} Let $H$ be a separable complex Hilbert space with an inner product that is linear in the first argument, and let $T$ be an $m$-linear operator that maps scalar functions to $H$-valued functions, for instance $T(\vec f)(x)=(T_\tau(\vec f)(x))_{\tau>0}$ with $H=L^2((0,\infty),\frac{\mathrm d\tau}\tau)$ in the case of square functions. The extension $\widetilde T$ is defined as before, and $\mathbf X(H)$, or $\mathbf Y(H)$, is defined by \eqref{introtarget} with the norm of $\pair{h,g_1\otimes\dots\otimes g_m}$ in $H$ in place of the absolute value. The following proposition is a version of the sufficiency part of Theorem \ref{thmopt} for such operators, and for $\alpha=0$ and $\mathbf Y_j=\mathbf X_j$ it is a version of Theorem \ref{thmA}.

\begin{proposition}\label{prop:H}
Let \eqref{offlim} hold, let the pairs $(\mathbf X_j,\mathbf Y_j)_j$ satisfy \textup{(c)} in Theorem \ref{thmopt}, let $\mathbf Y$ be the target space for $\mathbf Y_1,\dots,\mathbf Y_m$, and let $\vec p$ be strictly admissible with $\frac1{p^*}<m$. Suppose that $T$ is bounded from $L^{\vec p}_{\vec w}$ to $L^{p^*}_w(H)$ for all scalar $\vec w\in A_{\vec p,(\vec r,s_\alpha)}$. Then $\widetilde T$ is bounded from $\vec{\mathbf X}$ to $\mathbf Y(H)$. If $T$ is compact from $L^{\vec p}_{\vec v}$ to $L^{p^*}_v(H)$ for one scalar tuple $\vec v\in A_{\vec p,(\vec r,s_\alpha)}$, then $\widetilde T$ is compact from $\vec{\mathbf X}$ to $\mathbf Y(H)$.
\end{proposition}
\begin{proof}
Let $N_T(t)$ be the supremum of the norms of $T$ for $[\vec w]\le t$. It is finite by Theorem \ref{T0}, which is also true for operators with values in $H$. For a measurable function $u$ with values in the unit ball of $H$ let $T_u(\vec f)(x):=\pair{T(\vec f)(x),u(x)}_H$. These are $m$-linear operators on scalar functions with $N_{T_u}\le N_T$. So \eqref{SXY} gives $\Norm{\widetilde{T_u}}_{\vec{\mathbf X}\to\mathbf Y}\le C\,N_T(C)$ with $C$ independent of $u$. For given $f_j$ and $g_j$ put $h:=\pair{\widetilde T(\vec f),g_1\otimes\dots\otimes g_m}$, which has values in $H$, and choose $u:=h/\Norm h_H$ where $h\ne0$, and $u:=0$ elsewhere. Then $\pair{\widetilde{T_u}(\vec f),g_1\otimes\dots\otimes g_m}=\Norm h_H$, and we obtain
\begin{equation}\label{Hbd}
 \Norm{\widetilde T}_{\vec{\mathbf X}\to\mathbf Y(H)}\le C\,N_T(C).
\end{equation}

Let $T$ be compact for $\vec v$, and let $P_k$ be the orthogonal projection of $H$ onto the span of the first $k$ vectors of an orthonormal basis $(e_l)$. Let $R_k:=(1-P_k)T$. As $\Norm{(1-P_k)h}_{L^{p^*}_v(H)}\to0$ for every $h\in L^{p^*}_v(H)$, uniformly on relatively compact sets, the norm $\kappa_k$ of $R_k$ for the weights $\vec v$ tends to zero. We claim that $N_{R_k}(t)\to0$ for every $t$. Indeed, the operators $\pair{R_k(\cdot),u}_H$ satisfy the bounds $N_T$ and have norm at most $\kappa_k$ for the weights $\vec v$. We apply Lemma \ref{interp} with $\mathcal O$ the identity ($A=\R^d$) twice, as in the proof of Proposition \ref{keyprop}. So these norms for $[\vec w]\le t$ are at most $C(t)\kappa_k^{\theta(t)}$ with $\theta(t)>0$, uniformly in $u$, and the claim follows by the choice of $u$ as above. By \eqref{Hbd} for $R_k$ we have $\widetilde{R_k}\to0$ in the operator norm from $\vec{\mathbf X}$ to $\mathbf Y(H)$. The operators $\pair{T(\cdot),e_l}_H$ satisfy the assumptions (1) and (2) in Theorem \ref{thmopt}, so their extensions are compact from $\vec{\mathbf X}$ to $\mathbf Y$, and hence $\widetilde{P_kT}$ is compact. The space $\mathbf Y(H)$ is complete by the proof of Lemma \ref{Xtensor}(ii), which is also valid for functions with values in $\bigotimes_j\C^{n_j}\otimes H$. Therefore $\widetilde T$ is compact.
\end{proof}
Since $\pair{[T,\vec b]_\gamma,u}_H=[T_u,\vec b]_\gamma$, Theorem \ref{thm:comm} shows in the same way that the commutators of such an operator with functions in $\operatorname{BMO}(\R^d)$ are bounded from $\vec{\mathbf X}$ to $\mathbf Y(H)$, and that they are compact if they are compact from $L^{\vec p}$ to $L^{p^*}(H)$ for the exponents in the proposition. For scalar weights and $1<p_j<\infty$ see \cite[Theorem 1.5]{XYY} for the compactness of commutators of multilinear Calder\'on--Zygmund operators with values in a Banach space.

The compactness of $T$ into $L^{p^*}_v(H)$ is a stronger condition than the compactness of all operators $\pair{T(\cdot),e_l}_H$, even if in addition the functions $\Norm{T(\vec f)}_H$ with $\Norm{f_j}_{L^{p_j}_{v_j}}\le1$ form a relatively compact set in $L^{p^*}_v$. So in Proposition \ref{prop:H} it cannot be replaced by this weaker property. To see this let $m=1$, $r_1=1$, $s=\infty$ and $\alpha=0$, let $H$ have infinite dimension, let $\varphi_l$, $l\in\N$, be the Rademacher functions in the first coordinate of $\R^d$, multiplied by $\one_Q$ with $Q:=[0,1]^d$, and let $Tf:=\one_Q\sum_l\big(\int_{\R^d}f\varphi_l\big)e_l$. By Khintchine's inequality and duality $\Norm{Tf}_H\le C_a\one_Q\Norm{\one_Qf}_{L^a}$ for every $a>1$. So by H\"older's inequality and the reverse H\"older inequality $T$ is bounded from $L^p_w$ to $L^p_w(H)$ for all $1<p<\infty$ and all scalar $w\in A_{p,(1,\infty)}$. The operators $\pair{T(\cdot),e_l}_H$ have rank one, and $\Norm{Tf}_H$ is a multiple of $\one_Q$ for every $f$. But $\Norm{T\varphi_l-T\varphi_k}_{L^2(H)}=\sqrt2$ for $l\ne k$, so $T$ is not compact from $L^2(\R^d)$ to $L^2(H)$.

\emph{Symbols in $L^\kappa(\R^d)$.} The next result is an application of Theorem \ref{thmD} with $\alpha<0$.

\begin{proposition}\label{prop:neg}
Let $T$ be an $m$-linear Calder\'on--Zygmund operator, $1\le i\le m$, $1<\kappa<\infty$ and $b\in L^\kappa(\R^d)$. Let $\kappa'<p_i\le\infty$, $1<p_j\le\infty$ for $j\ne i$, $\frac1p:=\sum_j\frac1{p_j}>0$ and $\frac1{p^*}:=\frac1p+\frac1\kappa$. Then the extension of $[T,b]_i$ is compact from $L^{\vec p}_{\vec V}$ to $L^{p^*}_{\mathbf V}$ for all matrix weights with
\[
 \sup_Q\Big(\avint_Q\prod_{j=1}^m\Big(\avint_Q\Norm{V_j(x)V_j(y)^{-1}}^{t_j}\ud y\Big)^{p/t_j}\ud x\Big)^{1/p}<\infty,\qquad t_j=p_j'\ (j\ne i),\quad\frac1{t_i}=\frac1{p_i'}-\frac1\kappa .
\]
\end{proposition}
\begin{proof}
In Theorem \ref{thmD} let $r_i:=\kappa'$, $r_j:=1$ for $j\ne i$, $s:=\kappa$ and $\alpha:=-\frac1\kappa$. Then $\frac1q=\frac1{p^*}-\frac1s=\frac1p$, and $A_{\vec p,(\vec r,s_\alpha)}$ is the class in the proposition. Moreover $\frac1\kappa<\frac1{p^*}<m$. Choose $r_j<p_{0,j}<\infty$ with $\sum_j\frac1{p_{0,j}}+\frac1\kappa<1$, let $\frac1{p_0}:=\sum_j\frac1{p_{0,j}}$ and $\frac1{p_0^*}:=\frac1{p_0}+\frac1\kappa$, and let $\vec w\in A_{\vec p_0,(\vec r,s_\alpha)}$ be scalar. The bound is proved as in \cite[Proposition 3.1]{HLTY}. Let $\frac1a:=\frac1{p_{0,i}}+\frac1\kappa<1$. For $f_i\in L^\infty_c$ we have $bf_i\in L^a$, and $T(f_1,\dots,bf_i,\dots,f_m)$ is defined by the bounded extension of $T$ to $L^a$ in the $i$-th variable. By H\"older's inequality $\vec w$ is in the class $A_{\vec p_0,((1,\dots,1),\infty)}$, and also in the class of this kind for the exponents $\vec p_0$ with $p_{0,i}$ replaced by $a$. So $T$ satisfies the weighted bounds for both tuples of exponents \cite{LOPTT}, \cite[(5.1)]{COY}, and
\begin{align*}
 \Norm{b\,T(\vec f)}_{L^{p_0^*}_w}&\le\Norm b_{L^\kappa}\Norm{T(\vec f)}_{L^{p_0}_w}\le C\Norm b_{L^\kappa}\prod_j\Norm{f_j}_{L^{p_{0,j}}_{w_j}},\\
 \Norm{T(f_1,\dots,bf_i,\dots,f_m)}_{L^{p_0^*}_w}&\le C\Norm{bf_i}_{L^a_{w_i}}\prod_{j\ne i}\Norm{f_j}_{L^{p_{0,j}}_{w_j}}\le C\Norm b_{L^\kappa}\prod_j\Norm{f_j}_{L^{p_{0,j}}_{w_j}} .
\end{align*}
Hence $[T,b]_i$ is bounded from $L^{\vec p_0}_{\vec w}$ to $L^{p_0^*}_w$, with norm at most $C\Norm b_{L^\kappa}$. For $\vec w=(1,\dots,1)$ and real $b\in C_c^\infty(\R^d)$ it is compact. To see this let $b_1\in C_c^\infty(\R^d)$ be real with $b_1=1$ on $\supp b$. Then
\[
 [T,b]_i(\vec f)=b_1\,[T,b]_i(\vec f)+[T,b_1]_i(f_1,\dots,bf_i,\dots,f_m),
\]
because $(1-b_1)b=0$ and $b_1b=b$ show that both $(1-b_1)[T,b]_i(\vec f)$ and the last term are equal to $(b_1-1)T(f_1,\dots,bf_i,\dots,f_m)$. By Theorem \ref{thmapp} $[T,b]_i$ is compact from $L^{\vec p_0}$ to $L^{p_0}$, and $b_1\in L^\kappa(\R^d)$; so the first term is compact from $L^{\vec p_0}$ to $L^{p_0^*}$. Also $f_i\mapsto bf_i$ is bounded from $L^{p_{0,i}}$ to $L^a$, and by Theorem \ref{thmapp} $[T,b_1]_i$ is compact to $L^{p_0^*}$ for the exponents $\vec p_0$ with $p_{0,i}$ replaced by $a$. So $[T,b]_i$ is compact from $L^{\vec p_0}$ to $L^{p_0^*}$ for real $b\in C_c^\infty(\R^d)$. Since its norm is at most $C\Norm b_{L^\kappa}$, linearity and density give the same for all $b\in L^\kappa(\R^d)$. Now apply Theorem \ref{thmD}.
\end{proof}
Without weights and for $p_j<\infty$ this is due to Hyt\"onen, Li, Tao and Yang \cite[Theorem 3.2]{HLTY}; for iterated commutators see \cite[Theorem 3.5]{HLTY}. For $m=1$, scalar weights and a condition of Bloom type see \cite[Theorem 1.7]{HO}.

\subsection{Weights and spaces characterised by commutators}\label{sec:char}
Hunt, Muckenhoupt and Wheeden \cite{HMW} proved that the Hilbert transform is bounded on $L^p_w$, $1<p<\infty$, if and only if $w\in A_{p,(1,\infty)}$; for matrix weights and multilinear operators see \cite[Section 6.4]{KN}. We show that this class, also for matrix weights, is characterised by the compactness of commutators, and that the conditions on the spaces in our theorems are necessary even if one considers only commutators. Let $C_0(\R^d)$ be the space of all continuous functions $b:\R^d\to\C$ that tend to zero at infinity. Since $C_c^\infty(\R^d)$ is dense in $C_0(\R^d)$, we have $C_0(\R^d)\subseteq\operatorname{CMO}$.

We consider an $m$-linear operator $T$ and a number $0\le\beta<md$. If $\beta>0$, then $T=I_\beta$. If $\beta=0$, then $T$ is an $m$-linear Calder\'on--Zygmund operator whose kernel $K$ is \emph{non-degenerate} as in \cite{KLN} (for $m=1$ see also \cite{Hyt}): there is $c_K\in(0,1)$ such that for all $z\in\R^d$ and $\rho>0$ there is $z'$ with $\rho\le\abs{z-z'}\le c_K^{-1}\rho$ and
\begin{equation}\label{ndg}
 \abs{K(z',z,\dots,z)}\ge c_K\rho^{\beta-md},\qquad\abs{K(z,z',\dots,z')}\ge c_K\rho^{\beta-md} .
\end{equation}
The kernel of $I_\beta$ also satisfies \eqref{ndg}. Examples for $m=1$ are the Hilbert transform, all Riesz transforms and the Ahlfors--Beurling operator.

\begin{theorem}\label{thm:charw}
Let $T$ and $\beta$ be as above, let $1<p_j\le\infty$ be such that $\frac1{p^*}:=\sum_j\frac1{p_j}-\frac\beta d>0$, let $W_1,\dots,W_m$ be arbitrary matrix weights, and let $\gamma\in\{0,1,2,\dots\}^m$, $\gamma\ne0$. For a function $b$ we write $[T,b]_\gamma$ for the commutator $[T,\vec b]_\gamma$ with $\vec b=(b,\dots,b)$. The following are equivalent.
\begin{enumerate}[label=(\alph*)]
\item We have
\begin{equation}\label{charcl}
 \sup_Q\Big(\avint_Q\prod_{j=1}^m\Big(\avint_Q\Norm{W_j(x)W_j(y)^{-1}}^{p_j'}\ud y\Big)^{p^*/p_j'}\ud x\Big)^{1/p^*}<\infty .
\end{equation}
\item For all $b_1,\dots,b_m\in\operatorname{CMO}$ the extension of $[T,\vec b]_\gamma$ is compact from $L^{\vec p}_{\vec W}$ to $L^{p^*}_{\mathbf W}$.
\item For every $b\in C_0(\R^d)$ there is $C_b$ with
\[
 \Norm{\widetilde{[T,b]_\gamma}(\vec f)}_{L^{p^*}_{\mathbf W}}\le C_b\prod_{j=1}^m\Norm{f_j}_{L^{p_j}_{W_j}}\qquad\text{for all }f_j\in L^{p_j}_{W_j}\cap L^\infty_c .
\]
\end{enumerate}
\end{theorem}

For $\beta=0$ the condition \eqref{charcl} means that $\vec W\in A_{\vec p}$. In (b) we mean that the set of all $\widetilde{[T,\vec b]_\gamma}(\vec f)$ with $f_j\in L^\infty_c$ and $\Norm{f_j}_{L^{p_j}_{W_j}}\le1$ is relatively compact. If (a) holds, then the operator is defined and compact on the whole spaces, see Section \ref{sec:ext}.

For $m=1$ a necessary condition for the boundedness of the commutators of all Riesz transforms with one fixed function and arbitrary matrix weights is given in \cite{IPT}. We are not aware of a reference for the characterisation of the class \eqref{charcl} by the commutators with all functions $b\in\operatorname{CMO}$, even for scalar weights.

In (c) the space $C_0(\R^d)$ cannot be replaced by $C_c^\infty(\R^d)$. For example, let $d=m=1$, let $T=H$ be the Hilbert transform, and let $w(x)^p:=\abs x^{-1}(1+\log\frac1{\abs x})^{-2}$ for $\abs x<1$ and $w(x):=1$ for $\abs x\ge1$. Then $w^p$ and $w^{-p'}$ are locally integrable, but $w$ is not in $A_{p,(1,\infty)}$, as one sees from the intervals $(-r,r)$, $r\to0$. For $b\in C_c^\infty(\R)$ the kernel of $[H,b]$ is at most $C\min(1,\abs{x-y}^{-1})$ and vanishes if $b(x)=b(y)=0$, and therefore $[H,b]$ is bounded on $L^p_w$.

\begin{proof}
(a)$\Rightarrow$(b): For $\beta=0$ this is Theorem \ref{thm:list}(a) together with Proposition \ref{prop:Leb}(ii) and Lemma \ref{Xtensor}(iii), and for $\beta>0$ it is Theorem \ref{thm:fracmain}. (b)$\Rightarrow$(c) is clear.

(c)$\Rightarrow$(a): As usual we compare two separated cubes, see also \cite[Section 6.4]{KN}.

\emph{Step 1: a uniform bound.} For $N\in\N$ let $\mathcal B_N$ be the set of all $b\in C_0(\R^d)$ for which the estimate in (c) holds with $C_b=N$. Let $b_k\in\mathcal B_N$ converge uniformly to $b$. Since $T$ is bounded from $L^{\vec u}$ to $L^{u^*}$ for some $1<u_j<\infty$ with $\frac1{u^*}=\sum_j\frac1{u_j}-\frac\beta d>0$, we have $\widetilde{[T,b_k]_\gamma}(\vec f)\to\widetilde{[T,b]_\gamma}(\vec f)$ a.e.\ for a subsequence, if $f_j\in L^\infty_c$. By Fatou's lemma $b\in\mathcal B_N$, so $\mathcal B_N$ is closed. By Baire's theorem some $\mathcal B_N$ contains a ball in $C_0(\R^d)$ with centre $b_0$ and radius $\varepsilon_0>0$. Since $b\mapsto[T,b]_\gamma$ is a homogeneous polynomial of degree $n:=\abs\gamma$, we have
\[
 [T,b]_\gamma=\frac1{n!}\sum_{k=0}^n(-1)^{n-k}\binom nk[T,b_0+kb]_\gamma .
\]
We use this for $\Norm b_\infty\le\varepsilon_0/n$. By homogeneity (c) holds with $C_b=C_*\Norm b_\infty^n$ for some constant $C_*$.

\emph{Step 2: two separated cubes.} Let $Q$ be a cube with centre $z$, let $A\ge1$ be large, and let $Q'$ be the cube with $\ell(Q')=\ell(Q)$ whose centre is the point $z'$ in \eqref{ndg} for $\rho=A\ell(Q)$. Let $\kappa:=K(z',z,\dots,z)$. For $x\in Q'$ and $y_1,\dots,y_m\in Q$ the regularity of the kernel gives
\begin{equation}\label{charreg}
 \abs{K(x,y_1,\dots,y_m)-\kappa}\le\omega(A)\abs\kappa,\qquad\omega(A)\to0\quad(A\to\infty),
\end{equation}
where $\omega$ depends only on $T$.

Let $E:=\{x:\abs x\le L,\ \Norm{W_j(x)}+\Norm{W_j(x)^{-1}}\le L\text{ for all }j\}$, where $L$ is so large that $\abs{Q\cap E}\ge\frac12\abs Q$ and $\abs{Q'\cap E}\ge\frac12\abs{Q'}$. For $P\in\{Q,Q'\}$ let
\[
 \rho_{j,P}(v):=\Big(\frac1{\abs P}\int_{P\cap E}\abs{W_j^{-1}v}^{p_j'}\Big)^{1/p_j'}\quad(v\in\C^{n_j}),\qquad\rho_{j,P}(v)\le\abs{B_{j,P}v}\le\sqrt{n_j}\,\rho_{j,P}(v),
\]
with positive definite matrices $B_{j,P}$. Constants do not depend on $Q$ and $L$. Clearly
\begin{equation}\label{charZ}
 \Big(\frac1{\abs P}\int_{P\cap E}\Norm{W_j^{-1}B_{j,P}^{-1}}^{p_j'}\Big)^{1/p_j'}\le\sum_{k=1}^{n_j}\rho_{j,P}(B_{j,P}^{-1}e_k)\le n_j .
\end{equation}
For $1\le l\le n_j$ there is a bounded function $f_{j,l}$ that vanishes outside $Q\cap E$, with
\begin{equation}\label{charf}
 \avint_Qf_{j,l}=B_{j,Q}e_l,\qquad\Norm{f_{j,l}}_{L^{p_j}_{W_j}}\le C\abs Q^{1/p_j},\qquad\avint_Q\abs{B_{j,Q}^{-1}f_{j,l}}\le C .
\end{equation}
Indeed, let $\mathcal K$ be the convex set of all averages $\avint_Qf$ of bounded functions $f$ that vanish outside $Q\cap E$ with $\Norm f_{L^{p_j}_{W_j}}\le\abs Q^{1/p_j}$. Since $W_j$ and $W_j^{-1}$ are bounded on $E$, duality gives $\sup\{\abs{\pair{u,v}}:u\in\mathcal K\}=\rho_{j,Q}(v)$ for all $v$. As $\abs{\pair{B_{j,Q}e_l,v}}\le\abs{B_{j,Q}v}\le\sqrt{n_j}\,\rho_{j,Q}(v)$, the vector $B_{j,Q}e_l$ belongs to $2\sqrt{n_j}\,\mathcal K$. This gives $f_{j,l}$ with the first two properties, and by H\"older's inequality $\avint_Q\abs{\pair{f_{j,l},B_{j,Q}^{-1}e_k}}\le2\sqrt{n_j}\,\rho_{j,Q}(B_{j,Q}^{-1}e_k)\le2\sqrt{n_j}$ for all $k$.

Let $b\in C_c^\infty(\R^d)$ with $0\le b\le1$, $b=1$ on $Q'$ and $b=0$ on $Q$. If all $f_j$ vanish outside $Q$, then $\widetilde{[T,b]_\gamma}(\vec f)=\widetilde T(\vec f)$ on $Q'$, because $b\,f_j=0$ for all $j$. For $\vec l=(l_1,\dots,l_m)$ let $e_{\vec l}:=e_{l_1}\otimes\dots\otimes e_{l_m}$, $\mathbf B_Q:=B_{1,Q}\otimes\dots\otimes B_{m,Q}$ and $h_{\vec l}:=\widetilde T(f_{1,l_1},\dots,f_{m,l_m})$. By \eqref{charreg} and \eqref{charf}
\[
 h_{\vec l}(x)=\kappa\abs Q^m\,\mathbf B_Q\big(e_{\vec l}+r_{\vec l}(x)\big),\qquad\abs{r_{\vec l}(x)}\le C\omega(A)\qquad(x\in Q').
\]
We multiply by $\mathbf W(x)$ and sum over $\vec l$. If $A$ is large, depending only on $T$ and the numbers $n_j$, then
\[
 \abs\kappa\abs Q^m\,\Norm{\mathbf W(x)\mathbf B_Q}\le2\sum_{\vec l}\abs{\mathbf W(x)h_{\vec l}(x)}\qquad\text{for a.e.\ }x\in Q',
\]
because the sum of the error terms is at most $C\omega(A)\Norm{\mathbf W(x)\mathbf B_Q}$. We fix such a number $A$. By Step 1 and \eqref{charf} the norm of the right-hand side in $L^{p^*}(Q')$ is at most $C\prod_j\abs Q^{1/p_j}$. Since $\abs\kappa\abs Q^m\ge c\abs Q^{\beta/d}$, we obtain
\begin{equation}\label{charone}
 \Big(\avint_{Q'}\Norm{\mathbf W\mathbf B_Q}^{p^*}\Big)^{1/p^*}\le C,\qquad\text{and in the same way}\qquad\Big(\avint_Q\Norm{\mathbf W\mathbf B_{Q'}}^{p^*}\Big)^{1/p^*}\le C ,
\end{equation}
where we use the second inequality in \eqref{ndg}, and $b=1$ on $Q$, $b=0$ on $Q'$.

\emph{Step 3: one cube.} For $x\in Q'\cap E$ we have
\[
 \Norm{\mathbf B_{Q'}^{-1}\mathbf B_Q}=\prod_j\Norm{B_{j,Q'}^{-1}B_{j,Q}}\le\Norm{\mathbf W(x)\mathbf B_Q}\prod_j\Norm{W_j(x)^{-1}B_{j,Q'}^{-1}} .
\]
We take the average over $Q'\cap E$ of a power with the exponent $a$, $\frac1a:=\frac1{p^*}+\sum_j\frac1{p_j'}$. H\"older's inequality, \eqref{charZ} and \eqref{charone} show that $\Norm{\mathbf B_{Q'}^{-1}\mathbf B_Q}\le C$. So the second part of \eqref{charone} gives
\[
 \Big(\avint_Q\Norm{\mathbf W\mathbf B_Q}^{p^*}\Big)^{1/p^*}\le\Big(\avint_Q\Norm{\mathbf W\mathbf B_{Q'}}^{p^*}\Big)^{1/p^*}\Norm{\mathbf B_{Q'}^{-1}\mathbf B_Q}\le C .
\]
Since $\big(\frac1{\abs Q}\int_{Q\cap E}\Norm{W_j(x)W_j(y)^{-1}}^{p_j'}\ud y\big)^{1/p_j'}\le\sum_k\rho_{j,Q}(W_j(x)e_k)\le C\Norm{W_j(x)B_{j,Q}}$, we get \eqref{charcl} with $Q\cap E$ in place of $Q$ in the inner averages, and by monotone convergence, $L\to\infty$, also \eqref{charcl}.
\end{proof}

For directional spaces we consider all operators in Theorem \ref{thmopt} at the same time. We use the notation $[T,b]_\gamma$ of the previous theorem.

\begin{theorem}\label{thm:chars}
Let \eqref{offlim} hold, let $\mathbf X_j,\mathbf Y_j$ be directional Banach function spaces over $\C^{n_j}$, $1\le j\le m$, let $\mathbf Y$ be the target space for $\mathbf Y_1,\dots,\mathbf Y_m$, and let $\gamma\in\{0,1,2,\dots\}^m$, $\gamma\ne0$. We write \textup{(1)} and \textup{(2)} for the assumptions in Theorem \ref{thmopt}. The following are equivalent.
\begin{enumerate}[label=(\alph*)]
\item The condition \textup{(c)} in Theorem \ref{thmopt} holds.
\item For all $T$ that satisfy \textup{(1)} and all $b_1,\dots,b_m\in\operatorname{CMO}$ such that \textup{(2)} holds for $S:=[T,\vec b]_\gamma$, the set of all $\widetilde S(\vec f)$ with $f_j\in\mathbf X_j\cap L^\infty_c$ and $\Norm{f_j}_{\mathbf X_j}\le1$ is relatively compact in $\mathbf Y$.
\item For every $T$ that satisfies \textup{(1)} and \textup{(2)} and every $b\in C_0(\R^d)$ there is $C$ with
\[
 \Norm{\widetilde{[T,b]_\gamma}(\vec f)}_{\mathbf Y}\le C\prod_{j=1}^m\Norm{f_j}_{\mathbf X_j}\qquad\text{for all }f_j\in\mathbf X_j\cap L^\infty_c .
\]
\end{enumerate}
In particular, for $\alpha=0$ and $\mathbf Y_j=\mathbf X_j$ these statements are equivalent to the maximal condition for $\mathbf X_1,\dots,\mathbf X_m$ and these $\vec r$ and $s$.
\end{theorem}
\begin{proof}
(a)$\Rightarrow$(b) is contained in Corollary \ref{cor:comm}.

(b)$\Rightarrow$(c): Let $T$ satisfy (1) and (2), and let $b\in C_0(\R^d)$. By Proposition \ref{infexp}(ii) $T$ is compact from $L^{\vec p}$ to $L^{p^*}$ for strictly admissible $\vec p$, and so is $[T,b]_\gamma$, because $b$ is bounded. Hence (2) holds for $[T,b]_\gamma$. Now use (b) and the fact that relatively compact sets are bounded.

(c)$\Rightarrow$(a): Suppose that (a) does not hold. We use the operators $T_k$ and $T_\omega=\sum_k\omega_k2^{-k}T_k$, $\omega\in\{-1,1\}^\N$, from the proof of (a)$\Rightarrow$(c) in Theorem \ref{thmopt}, and the strictly admissible tuple $\vec p$ that is fixed in Section \ref{sec:nec}. The operators satisfy (1) and (2), and it was shown there that for some $\omega$ the operator $\widetilde{T_\omega}$ is not bounded from the product of the spaces $\mathbf X_j\cap L^\infty_c$ to $\mathbf Y$. We fix this $\omega$, write $T:=T_\omega$, and show that (c) implies the boundedness, a contradiction.

As in Step 1 of the proof of Theorem \ref{thm:charw} there is $C_*$ such that the estimate in (c) holds with $C=C_*\Norm b_\infty^{\abs\gamma}$ for all $b\in C_0(\R^d)$. Instead of Fatou's lemma we use Lemma \ref{Xtensor}(ii), and that $\Norm\cdot_{\mathbf Y}^{1/m}$ is subadditive. Let $f_j\in\mathbf X_j\cap L^\infty_c$, let $R>0$ be so large that all $f_j$ vanish outside the ball $B_R:=\{\abs x<R\}$, let $\varphi\in C_c^\infty(\R^d)$ with $0\le\varphi\le1$ and $\varphi=1$ on $B_R$, and let $b_n(x):=\varphi(x)e^{\mathrm inx_1}$ for $n\in\N$. Then $\abs{b_n}=1$ on $B_R$. We multiply $\widetilde{[T,b_n]_\gamma}(\vec f)$ by $\overline{b_n}^{\,\abs\gamma}$ and use the definition of the commutator. The term with $\delta=0$ is $\widetilde T(\vec f)$ on $B_R$, and hence
\begin{equation}\label{charosc}
 \one_{B_R}\overline{b_n}^{\,\abs\gamma}\,\widetilde{[T,b_n]_\gamma}(\vec f)=\one_{B_R}\widetilde T(\vec f)+\one_{B_R}\sum_{0\ne\delta\le\gamma}c_\delta\,\overline{b_n}^{\,\abs\delta}\,\widetilde T(b_n^{\delta_1}f_1,\dots,b_n^{\delta_m}f_m)
\end{equation}
with constants $c_\delta$. Every $T_k$ is an integral operator with a bounded kernel of compact support. So $\widetilde{T_k}(b_n^{\delta_1}f_1,\dots,b_n^{\delta_m}f_m)\to0$ in $L^{p^*}(\R^d)$ as $n\to\infty$ if $\delta\ne0$, by the Riemann--Lebesgue lemma and dominated convergence. The series $\sum_k\omega_k2^{-k}T_k$ converges in the operator norm from $L^{\vec p}$ to $L^{p^*}$, and $\Norm{b_n^{\delta_j}f_j}_{L^{p_j}}\le\Norm{f_j}_{L^{p_j}}$. Therefore the last sum in \eqref{charosc} tends to zero in $L^{p^*}(\R^d)$, and a.e.\ for a subsequence. So $\one_{B_R}\widetilde T(\vec f)$ is a limit a.e.\ of functions whose norms in $\mathbf Y$ are at most $C_*\prod_j\Norm{f_j}_{\mathbf X_j}$. By Lemma \ref{Xtensor}(ii) the same bound holds for $\one_{B_R}\widetilde T(\vec f)$, and with $R\to\infty$ for $\widetilde T(\vec f)$.
\end{proof}

In the full range one operator is enough, also for directional spaces.

\begin{theorem}\label{thm:charo}
Let $T$ be a non-degenerate $m$-linear Calder\'on--Zygmund operator, let $\mathbf X_1,\dots,\mathbf X_m$ be directional Banach function spaces with target space $\mathbf X$, and let $\gamma\in\{0,1,2,\dots\}^m$, $\gamma\ne0$. The following are equivalent.
\begin{enumerate}[label=(\alph*)]
\item The spaces $\mathbf X_1,\dots,\mathbf X_m$ satisfy the maximal condition for $\vec r=(1,\dots,1)$ and $s=\infty$.
\item For all $b_1,\dots,b_m\in\operatorname{CMO}$ the set of all $\widetilde{[T,\vec b]_\gamma}(\vec f)$ with $f_j\in\mathbf X_j\cap L^\infty_c$ and $\Norm{f_j}_{\mathbf X_j}\le1$ is relatively compact in $\mathbf X$.
\item For every $b\in C_0(\R^d)$ there is $C_b$ with $\Norm{\widetilde{[T,b]_\gamma}(\vec f)}_{\mathbf X}\le C_b\prod_j\Norm{f_j}_{\mathbf X_j}$ for all $f_j\in\mathbf X_j\cap L^\infty_c$.
\end{enumerate}
\end{theorem}
For the operator $T$ itself in place of its commutators the equivalence of (a) and (c) is contained in \cite[Theorem 1.6]{KLN}, and the last part of the proof is taken from there. The new point is that commutators give enough information, although we do not know in advance that $\widetilde T$ is bounded on these spaces. The proof shows that in (c) it is enough to consider the characteristic functions $b=\one_A$ of all measurable sets $A$, with one constant for all of them.
\begin{proof}
(a)$\Rightarrow$(b) is Theorem \ref{thm:list}(a), and (b)$\Rightarrow$(c) is clear.

(c)$\Rightarrow$(a): \emph{Step 1: bounded functions $b$.} As in the proof of Theorem \ref{thm:chars} there is $C_*$ such that (c) holds with $C_b=C_*\Norm b_\infty^{\abs\gamma}$ for all $b\in C_0(\R^d)$. The same is true for all bounded measurable $b$. Indeed, there are $b_k\in C_0(\R^d)$ with $\Norm{b_k}_\infty\le\Norm b_\infty$ and $b_k\to b$ a.e. Since $T$ is bounded from $L^{2m}\times\dots\times L^{2m}$ to $L^2$, see \cite[(5.1)]{COY}, dominated convergence shows that $\widetilde{[T,b_k]_\gamma}(\vec f)\to\widetilde{[T,b]_\gamma}(\vec f)$ in $L^2$, and a.e.\ for a subsequence, and we can use Lemma \ref{Xtensor}(ii). In the same way we see that this estimate remains true for the spaces $\mathbf X_j''$ in place of $\mathbf X_j$: by \cite[Lemma 10.3]{KLN} every $f_j\in\mathbf X_j''\cap L^\infty_c$ with norm at most $1$ is a limit a.e.\ of uniformly bounded functions in the unit ball of $\mathbf X_j$ with supports in a fixed bounded set. The target space and the maximal condition for the spaces $\mathbf X_j''$ and $\mathbf X_j$ are related as in \cite[Section 12]{KLN}: the target spaces are the same, and the maximal condition for the spaces $\mathbf X_j''$ implies the one for the spaces $\mathbf X_j$. So we may assume that $\mathbf X_j''=\mathbf X_j$.

\emph{Step 2: the operators $U_A$.} For measurable $A\subseteq\R^d$ let $A^c:=\R^d\setminus A$ and
\[
 U_A(\vec f):=\one_A\,\widetilde T(\one_{A^c}f_1,\dots,\one_{A^c}f_m)=\one_A\,\widetilde{[T,\one_A]_\gamma}(\one_{A^c}f_1,\dots,\one_{A^c}f_m) .
\]
The second equality holds because $\one_A\one_{A^c}=0$: only the term with $\delta=0$ remains. By Step 1 $\Norm{U_A(\vec f)}_{\mathbf X}\le C_*\prod_j\Norm{f_j}_{\mathbf X_j}$ for all $f_j\in\mathbf X_j\cap L^\infty_c$ and all $A$.

\emph{Step 3: the basic estimate.} We use the notation of \cite[Section 12]{KLN}. Let $\mathcal S$ be a finite family of cubes of one dyadic lattice such that for every $Q\in\mathcal S$ the smaller cubes of $\mathcal S$ cover at most half of $Q$, let $Q'$ be the cube that belongs to $Q\in\mathcal S$ and to the operator $T$, let $\alpha_Q\ge0$ be functions that vanish outside of $Q$ with $\sum_Q\alpha_Q^2\le1$, let $F_j$ and $G_j$ be convex-set valued functions with norm at most $1$ in $\mathbf X_j$ and $\mathbf X_j'$, which we may assume to be bounded and with bounded support, and let
\[
 \rho_{j,Q}(v):=\avint_Q\alpha_Q(y)\sup_{u\in F_j(y)}\abs{\pair{u,v}}\ud y,\qquad\rho_{j,Q}^A(v):=\avint_Q\one_{A^c}(y)\,\alpha_Q(y)\sup_{u\in F_j(y)}\abs{\pair{u,v}}\ud y .
\]
For a seminorm $\rho$ let $\rho(G_j)$ be the function $x\mapsto\sup_{g\in G_j(x)}\rho(g)$. In \cite[Section 12, Step 2]{KLN} the estimate
\begin{equation}\label{charkb}
 \int_{\R^d}\Big(\sum_{Q\in\mathcal S}\one_{Q'}\prod_{j=1}^m\rho_{j,Q}(G_j)^2\Big)^{\frac1{2m}}\le C
\end{equation}
is proved if $\widetilde T$ is bounded from $\prod_j(\mathbf X_j\cap L^\infty_c)$ to $\mathbf X$. The proof uses only that $\widetilde T$ is linear in every variable, this bound, and the kernel of $T$ on $Q'\times Q^m$. If the functions $f_j$ vanish on $A$, then $U_A(\vec f)=\widetilde T(\vec f)$ on $A$. So the kernel of $T$ can be used at the points $x\in A\cap Q'$, and the choice of the cubes $Q'$ does not depend on $A$. Hence we can use $U_A$ in place of $\widetilde T$ and the functions $\one_{A^c}F_j$, whose norms are at most $1$, in place of $F_j$, and get
\begin{equation}\label{charkA}
 \int_A\Big(\sum_{Q\in\mathcal S}\one_{Q'}\prod_{j=1}^m\rho_{j,Q}^A(G_j)^2\Big)^{\frac1{2m}}\le C ,
\end{equation}
where $C$ does not depend on $A$. Let $A_n:=\{x:\sin(nx_1)>0\}$. By the Riemann--Lebesgue lemma for periodic functions $\int_{A_n}h\to\frac12\int h$ for all $h\in L^1(\R^d)$, and the same is true for $A_n^c$. Hence $\rho_{j,Q}^{A_n}(v)\to\frac12\rho_{j,Q}(v)$ and $\rho_{j,Q}^{A_n^c}(v)\to\frac12\rho_{j,Q}(v)$ for all $v$, uniformly on bounded sets. Since the sets $G_j(x)$ are bounded, $\rho_{j,Q}^{A_n}(G_j)\to\frac12\rho_{j,Q}(G_j)$ a.e., and the same is true for $A_n^c$. We add \eqref{charkA} for $A_n$ and for $A_n^c$. For every $x$ one of the two integrands is present, and both converge to $\frac12\big(\sum_Q\one_{Q'}\prod_j\rho_{j,Q}(G_j)^2\big)^{1/(2m)}$. So \eqref{charkb} follows from Fatou's lemma. In the same way we get \eqref{charkb} with $Q$ and $Q'$ exchanged; then the functions $\alpha_Q$ vanish outside of $Q'$, the averages are taken over $Q'$, and the second inequality in \eqref{ndg} is used.

\emph{Step 4: conclusion.} In Steps 3--8 of \cite[Section 12]{KLN} the maximal condition is deduced from \eqref{charkb} and from the same estimate with $Q$ and $Q'$ exchanged, and the operator $T$ is not used any more. The condition there has the exponents $\rho_j=1$ and $\zeta=\infty$; by Remark \ref{rem:KLN} this is equivalent to Definition \ref{def:max}.
\end{proof}

\begin{remark}\label{rem:char}
For limited ranges and for $\alpha>0$ one operator of this kind is not enough, and this is why all operators are considered in Theorem \ref{thm:chars}. Let $\vec r$ and $s$ be as in \eqref{introlim}, but not the full range. By H\"older's inequality $A_{\vec p,(\vec r,s)}\subseteq A_{\vec p,((1,\dots,1),\infty)}$ if $\vec p>\vec r$ and $p<s$. So every $m$-linear Calder\'on--Zygmund operator satisfies the assumption (1) in Theorem \ref{thmA}, and its commutators with functions in $\operatorname{CMO}$ are compact from $L^{\vec p}$ to $L^p$ for all $1<p_1,\dots,p_m<\infty$. But the spaces $L^{p_1},\dots,L^{p_m}$ satisfy the maximal condition for $\vec r$ and $s$ only if $\vec p>\vec r$ and $p<s$, since otherwise the numbers $A_Q^{\vec\rho,\zeta}(\vec f,\vec g)$ are infinite for some functions in these spaces. For $m=1$, $r_1=1$, $s=\infty$ and $0<\alpha<1$ let $\mathbf X_1,\mathbf Y_1$ be the spaces in Proposition \ref{prop:fracex}. By the remarks after Theorem \ref{thmopt} the fractional integral $I_\beta$ with $\beta=\alpha d$ is bounded from $\mathbf X_1$ to $\mathbf Y_1''=\mathbf Y_1$, and so are its commutators with all bounded functions, but the condition (c) in Theorem \ref{thmopt} does not hold. For matrix weighted Lebesgue spaces, however, one fractional integral is enough by Theorem \ref{thm:charw}.
\end{remark}

\emph{Square functions.} Theorem \ref{thm:charw} for $\beta=0$ and Theorem \ref{thm:charo} are also true for operators with values in a separable Hilbert space $H$, for instance for square functions. As in \cite[Section 3]{XYY} we call $T$ an \emph{$m$-linear Calder\'on--Zygmund operator with values in $H$} if it is bounded from $L^{\vec u}$ to $L^u(H)$ for some $1<u_1,\dots,u_m<\infty$, and if it has a kernel $K$ with values in $H$ that satisfies the usual size and regularity estimates, with a H\"older condition and with the norm of $H$ in place of the absolute value. The operator is \emph{non-degenerate} if \eqref{ndg} with $\beta=0$ holds with the norm of $H$ in place of the absolute value.

\begin{theorem}\label{thm:charH}
Theorem \ref{thm:charw} for $\beta=0$ and Theorem \ref{thm:charo} remain true for every non-degenerate $m$-linear Calder\'on--Zygmund operator $T$ with values in $H$, if the target spaces $L^p_{\mathbf W}$ and $\mathbf X$ are replaced by $L^p_{\mathbf W}(H)$ and $\mathbf X(H)$.
\end{theorem}
Here the norm of $h$ in $L^p_{\mathbf W}(H)$ is the norm of $\abs{\mathbf Wh}$ in $L^p$, where $\mathbf W$ acts on the factor $\bigotimes_j\C^{n_j}$ of $\bigotimes_j\C^{n_j}\otimes H$.

For example, let $\psi\ne0$ be a radial Schwartz function on $\R^d$ with $\int\psi=0$, let $\psi_\tau(x):=\tau^{-d}\psi(x/\tau)$ and $H=L^2((0,\infty),\frac{\mathrm d\tau}\tau)$, and let
\[
 Tf(x):=(\psi_\tau*f(x))_{\tau>0},\qquad\Norm{Tf(x)}_H=\Big(\int_0^\infty\abs{\psi_\tau*f(x)}^2\,\frac{\mathrm d\tau}\tau\Big)^{1/2}.
\]
By Plancherel's theorem $T$ is bounded from $L^2(\R^d)$ to $L^2(\R^d;H)$, and since $\psi$ is radial, the norm of $\psi_\tau(x-y)$ in $H$ is $c\abs{x-y}^{-d}$ with a constant $c>0$; the norm of the gradient of $\psi_\tau(x-y)$ is at most $C\abs{x-y}^{-d-1}$. So a matrix weight $W$ is in $A_{p,(1,\infty)}$, $1<p<\infty$, if and only if the commutators of the Littlewood--Paley operator $T$ with all functions in $\operatorname{CMO}$ are compact from $L^p_W$ to $L^p_W(H)$. The corresponding statement for tuples $\vec W$ is true for the $m$-linear operators with the kernels $\psi_\tau(x-y_1,\dots,x-y_m)$, where $\psi\ne0$ is a radial Schwartz function on $\R^{md}$ and $\psi_\tau:=\tau^{-md}\psi(\,\cdot\,/\tau)$, if they are bounded from $L^{\vec u}$ to $L^u(H)$ for some $1<u_j<\infty$.

The compactness in the theorem is that of the $m$-linear operators with values in $H$. It implies that the functions $\Norm{\widetilde{[T,\vec b]_\gamma}(\vec f)}_H$ with $\vec f$ in the product of the unit balls form a relatively compact set in $L^p$ with the corresponding weight if all $n_j=1$; the converse is not true for general operators, see the example after Proposition \ref{prop:H}. For commutators of multilinear square functions this weaker property is proved in \cite[Corollary 1.7]{XYY} for given scalar weights. For scalar weights it also characterises the class, because it still implies the estimates in (c).

\begin{proof}[Proof of Theorem \ref{thm:charH}]
\emph{Step 1: compactness without weights.} The result of this step is also stated in \cite[Theorem 1.5]{XYY}. We include a proof, because the compactness criterion used there is formulated for scalar functions. Let $1<u_1,\dots,u_m<\infty$ and $\frac1u:=\sum_j\frac1{u_j}$. By \cite[Theorem 3.1]{XYY} $T$ is bounded from $L^{\vec u}_{\vec w}$ to $L^u_w(H)$ for all scalar weights $\vec w\in A_{\vec u,((1,\dots,1),\infty)}$; the proof is the one for scalar operators in \cite{LOPTT}. The bounds are uniform if the constants of the weights are bounded, by Theorem \ref{T0} for operators with values in $H$. Let $b\in C_c^\infty(\R^d)$ be real and $1\le i\le m$. We show that $[T,b]_i$ is compact from $L^{\vec u}$ to $L^u(H)$. Let $\theta:=(\sum_j\abs{x-y_j}^2)^{1/2}$ and let $B$ be a ball that contains the support of $b$. Since $\abs{b(x)-b(y_i)}\le C\min(1,\theta)$, the kernel $K_b:=(b(x)-b(y_i))K(x,\vec y)$ satisfies
\[
 \Norm{K_b}_H\le C\,\one_{\{\theta\le1\}}\theta^{1-md}+C\big(\one_B(x)+\one_B(y_i)\big)\one_{\{\theta>1\}}\theta^{-md} .
\]
An integral operator whose kernel is at most $\one_{\{\theta\le\eta\}}\theta^{1-md}$ is bounded pointwise by $C\eta\prod_jMf_j$, and for the other terms we have the estimates at the end of the proof of Lemma \ref{lem:frac}, which are also valid for $\beta=0$. So $K_b$ defines a bounded operator $S$ from $L^{\vec u}$ to $L^u(H)$, by an absolutely convergent integral. We have $S=[T,b]_i$. Indeed, the difference $D$ is bounded, and $D(\vec f)=0$ a.e.\ outside of $\bigcap_j\supp f_j$ for bounded $f_j$ with compact support. If $P$ is a cube, then it follows that $D(\one_Pf_1,f_2,\dots,f_m)=\one_PD(\vec f)$ a.e., and the same is true in the other variables. By linearity and density $D(\vec f)=c\,f_1\cdots f_m$ with a function $c$ with values in $H$. For a ball $B_0$ with centre $x_0$ and radius $r\le1$ we may replace $b$ by $b-b(x_0)$, and so the norms of $\one_{B_0}[T,b]_i(\one_{B_0},\dots,\one_{B_0})$ and $\one_{B_0}S(\one_{B_0},\dots,\one_{B_0})$ in $L^u(H)$ are at most $Cr\abs{B_0}^{1/u}$. Therefore $\avint_{B_0}\Norm c_H^u\le Cr^u$, and $c=0$. Now we choose $\varphi$ and define $S_{\eta,R}$ as in the proof of Lemma \ref{lem:frac}, with the kernel $\varphi(\theta)K_b$. This kernel is continuous with values in $H$ and has compact support. So it can be approximated uniformly by finite sums of products $g_0(x)g_1(y_1)\cdots g_m(y_m)\,h$ with $h\in H$, and $S_{\eta,R}$ is compact. By the estimates above $S_{\eta,R}\to[T,b]_i$ in norm as $\eta\to0$ and $R\to\infty$.

The proof of Lemma \ref{lem:iter} is also valid for operators with values in $H$. So $[T,\vec b]_\gamma$ is compact from $L^{\vec u}$ to $L^u(H)$ for all $b_1,\dots,b_m\in\operatorname{CMO}$ and all $\gamma\ne0$.

\emph{Step 2: sufficiency.} By Step 1 and the remark after Proposition \ref{prop:H} the maximal condition for $\vec r=(1,\dots,1)$ and $s=\infty$ implies the compactness of the commutators into $\mathbf X(H)$. For $\mathbf X_j=L^{p_j}_{W_j}$ we have $\mathbf X(H)=L^p_{\mathbf W}(H)$ with equivalent quasi-norms, by the proof of Lemma \ref{Xtensor}(iii), and we use Proposition \ref{prop:Leb}(ii).

\emph{Step 3: necessity for matrix weights.} Suppose that (c) in Theorem \ref{thm:charw} holds for $T$. As there we get a uniform bound: (c) holds with $C_b=C_*\Norm b_\infty^{\abs\gamma}$. For $e\in H$ with $\Norm e_H=1$ let $T_e(\vec f):=\pair{T(\vec f),e}_H$. These are scalar Calder\'on--Zygmund operators with the kernels $\pair{K,e}_H$, their size and regularity estimates do not depend on $e$, and (c) holds for $T_e$ with the same constant $C_*$. We repeat Steps 2 and 3 of the proof of Theorem \ref{thm:charw}. For the first estimate in \eqref{charone} we use the operator $T_e$ with $e:=\kappa/\Norm\kappa_H$ and $\kappa:=K(z',z,\dots,z)$. Its kernel at the point $(z',z,\dots,z)$ is $\Norm\kappa_H\ge c_K(A\ell(Q))^{-md}$, and the error in \eqref{charreg} is at most $\omega(A)\Norm\kappa_H$ with a function $\omega$ that does not depend on $e$. For the second estimate we take $e:=\kappa'/\Norm{\kappa'}_H$ with $\kappa':=K(z,z',\dots,z')$. Step 3 there does not use the operator.

\emph{Step 4: necessity for directional spaces.} In the proof of Theorem \ref{thm:charo} the Steps 1 and 2 are the same for $T$, with $L^2(H)$ in place of $L^2$ and $\mathbf X(H)$ in place of $\mathbf X$. In Step 3 we use that the arguments in \cite[Section 12, Step 2]{KLN} are also valid for operators with values in $H$: the inequality (12.1) there is stated for linear operators with values in a Hilbert space, and it is applied successively with $H,\ell^2(H),\ell^2(\ell^2(H)),\dots$; and if $\kappa_Q\in H$ is the value of the kernel at the centres of the cubes and all errors are measured in the norm of $H$, then for $x\in A\cap Q'$ the products $\prod_j\rho_{j,Q}^A(g_j(x))$ are estimated in the same way by the norms in $H$ of the functions $\pair{U_A(\cdots)(x),\bigotimes_jg_j(x)}$. This gives \eqref{charkA}, and the rest of the proof does not use the operator.
\end{proof}

\emph{The Hardy space.} The class \eqref{charcl} is also characterised by estimates in the Hardy space $H^1(\R^d)$. Let $T$ and $\beta$ be as in Theorem \ref{thm:charw}, and let $T^{*i}$ be the $m$-linear operator with
\[
 \int_{\R^d}T(h_1,\dots,h_m)\,h=\int_{\R^d}h_i\,T^{*i}(h_1,\dots,h_{i-1},h,h_{i+1},\dots,h_m)\qquad\text{for all }h_j,h\in L^\infty_c .
\]
For $f_j\in L^\infty_c(\R^d;\C^{n_j})$ and $g\in L^\infty_c(\R^d;\bigotimes_j\C^{n_j})$ with the coordinates $f_{j,l}$ and $g_{\vec l}$, $\vec l=(l_1,\dots,l_m)$, we put
\[
 \Pi_i(\vec f,g):=\sum_{\vec l}\Big(T(f_{1,l_1},\dots,f_{m,l_m})\,\overline{g_{\vec l}}-f_{i,l_i}\,T^{*i}(f_{1,l_1},\dots,\overline{g_{\vec l}},\dots,f_{m,l_m})\Big),
\]
where $\overline{g_{\vec l}}$ is in the $i$-th place. For $m=1$ this is $\pair{\widetilde Tf,g}-\pair{f,\widetilde{T^*}g}$, where $T^*$ is the operator with $\int_{\R^d}(Th)\,\overline{h'}=\int_{\R^d}h\,\overline{T^*h'}$ for all $h,h'\in L^\infty_c$. Since $T$ is bounded from $L^{\vec u}$ to $L^{u^*}$ for some $1<u_j<\infty$ and $1<u^*<\infty$, we have $\Pi_i(\vec f,g)\in L^1(\R^d)$, and by the definition of $T^{*i}$
\begin{equation}\label{hardyid}
 \int_{\R^d}b\,\Pi_i(\vec f,g)=\int_{\R^d}\pair{\widetilde{[T,b]_i}(\vec f),g}\qquad\text{for all bounded functions }b ,
\end{equation}
and by approximation also for all $b\in\operatorname{BMO}(\R^d)$.

\begin{theorem}\label{thm:charh}
Let $T$, $\beta$, $\vec p$, $p^*$ and $W_1,\dots,W_m$ be as in Theorem \ref{thm:charw}, let $p^*\ge1$ and $1\le i\le m$. Then \eqref{charcl} is equivalent to each of the following two statements.
\begin{enumerate}[label=(\alph*),start=4]
\item There is $C$ with $\Norm{\Pi_i(\vec f,g)}_{L^1(\R^d)}\le C\prod_j\Norm{f_j}_{L^{p_j}_{W_j}}\Norm g_{L^{(p^*)'}_{\mathbf W^{-1}}}$ for all $f_j$, $g$ as above.
\item There is $C$ with $\Norm{\Pi_i(\vec f,g)}_{H^1(\R^d)}\le C\prod_j\Norm{f_j}_{L^{p_j}_{W_j}}\Norm g_{L^{(p^*)'}_{\mathbf W^{-1}}}$ for all $f_j$, $g$ as above.
\end{enumerate}
If these statements hold, then every $h\in H^1(\R^d)$ is of the form
\[
 h=\sum_{k=1}^\infty\lambda_k\,\Pi_i(\vec f^{\,k},g^k),\qquad\sum_{k=1}^\infty\abs{\lambda_k}\le C\Norm h_{H^1(\R^d)},
\]
where $f_j^k$ and $g^k$ are bounded functions with compact support and $\Norm{f_j^k}_{L^{p_j}_{W_j}}\le1$, $\Norm{g^k}_{L^{(p^*)'}_{\mathbf W^{-1}}}\le1$.
\end{theorem}

So for all tuples of matrix weights in the class these sums give the same space, and outside of the class not even the estimate in (d) holds. For $\beta=0$ the following is known. Without weights and for $m=1$, (e) and the decomposition of $H^1(\R^d)$, with all Riesz transforms in place of one operator $T$, are due to Coifman, Rochberg and Weiss \cite{CRW}; for one non-degenerate operator the corresponding estimate for commutators is contained in \cite{Hyt}, and for $m\ge2$ and multilinear Riesz transforms see Li and Wick \cite{LiWi}. For $m\ge2$ and scalar weights in the multilinear class the decomposition is due to Wang, Zhu and Shu \cite{WZS}. For multilinear fractional integrals, that is, for $\beta>0$, and scalar weights it is due to Wang and Zhu \cite{WZ}. In all these results the weights are given, and we are not aware of a reference for the necessity of \eqref{charcl}.

\begin{proof}
\emph{\eqref{charcl} implies \textup{(e)}.} Let $b\in C_c^\infty(\R^d)$. By \eqref{hardyid}, H\"older's inequality and Corollary \ref{cor:comm} we have $\abs{\int b\,\Pi_i(\vec f,g)}\le C\Norm b_{\operatorname{BMO}}\prod_j\Norm{f_j}_{L^{p_j}_{W_j}}\Norm g_{L^{(p^*)'}_{\mathbf W^{-1}}}$. The dual space of $\operatorname{CMO}$ is $H^1(\R^d)$, see \cite{CW}, and $C_c^\infty(\R^d)$ is dense in $\operatorname{CMO}$. So there is a function in $H^1(\R^d)$ whose norm has the required bound and whose integrals against all $b\in C_c^\infty(\R^d)$ are those of $\Pi_i(\vec f,g)$. Hence it is equal to $\Pi_i(\vec f,g)$.

\emph{\textup{(e)} implies \textup{(d)}}, because $\Norm\cdot_{L^1(\R^d)}\le C\Norm\cdot_{H^1(\R^d)}$.

\emph{\textup{(d)} implies \eqref{charcl}.} Let $b\in C_0(\R^d)$. By \eqref{hardyid} and (d) the absolute value of $\int\pair{\widetilde{[T,b]_i}(\vec f),g}$ is at most $C\Norm b_\infty\prod_j\Norm{f_j}_{L^{p_j}_{W_j}}\Norm g_{L^{(p^*)'}_{\mathbf W^{-1}}}$ for all bounded $g$ with compact support. By duality, applied on the sets where $\abs x$, $\Norm{\mathbf W}$ and $\Norm{\mathbf W^{-1}}$ are at most $N$, we get the statement (c) in Theorem \ref{thm:charw} for the $i$-th unit vector $\gamma$.

\emph{The decomposition.} Let \eqref{charcl} hold, and let $\mathcal V$ be the set of all $\Pi_i(\vec f,g)$ with $f_j$, $g$ as above and norms at most $1$. By (e) it is a bounded subset of $H^1(\R^d)$. We show that there is $c>0$ such that for every $b\in\operatorname{BMO}(\R^d)$ there is a bounded function $h\in\mathcal V$ with compact support and
\begin{equation}\label{hardylow}
 \abs[\Big]{\int_{\R^d}bh}\ge c\,\Norm b_{\operatorname{BMO}} .
\end{equation}
Then the claim follows as in \cite{CRW}: since $\operatorname{BMO}(\R^d)$ is the dual space of $H^1(\R^d)$ and $\lambda\mathcal V=\mathcal V$ for $\abs\lambda=1$, the theorem of Hahn and Banach shows that the closed convex hull of $\mathcal V$ contains a ball of $H^1(\R^d)$ with centre $0$, and one iterates.

Let $\Norm b_{\operatorname{BMO}}=1$, and let $Q$ be a cube with $\avint_Q\abs{b-\langle b\rangle_Q}\ge\frac12$. Let $A$, $Q'$, $\kappa$ and $\omega$ be as in Step 2 of the proof of Theorem \ref{thm:charw}. We have $\omega(A)\log A\to0$ as $A\to\infty$. For $\beta>0$ we can take $\omega(A)=C/A$. For $\beta=0$ we can take $\omega(A)=C\omega_0(C/A)$ with the modulus of continuity $\omega_0$ of the kernel, and $\omega_0(t)\log\frac1t\le2\int_t^{\sqrt t}\omega_0(u)\frac{\mathrm du}u\to0$ as $t\to0$ by the Dini condition. Let $P$ be a cube that contains $Q$ and $Q'$, with $\ell(P)\le CA\ell(Q)$, and let $B_j$ be positive definite matrices with $(\avint_P\abs{W_j^{-1}v}^{p_j'})^{1/p_j'}\le\abs{B_jv}\le C(\avint_P\abs{W_j^{-1}v}^{p_j'})^{1/p_j'}$ for all $v$; these averages are finite by \eqref{charcl}. By \eqref{charcl} the averages over $P$ of $\Norm{W_j^{-1}B_j^{-1}}^{p_j'}$ and of $\prod_j\Norm{W_jB_j}^{p^*}$ are at most $C$. Let $\varepsilon\in(0,\frac14)$. There are a number $C_\varepsilon$, which depends also on $A$ but not on $b$ and $Q$, and a set $E\subseteq P$ with $\abs{P\setminus E}\le\varepsilon\abs Q$ on which $\Norm{W_j^{-1}B_j^{-1}}\le C_\varepsilon$ for all $j$ and $\prod_j\Norm{W_jB_j}\le C_\varepsilon$. As $\Norm{W_lB_l}^{-1}\le\Norm{W_l^{-1}B_l^{-1}}$, we also have $\Norm{W_jB_j}\le C_\varepsilon^m$ on $E$ for every $j$.

By the inequality of John and Nirenberg $\int_{Q\setminus E}\abs{b-\langle b\rangle_Q}\le C\varepsilon^{1/2}\abs Q$. If $\varepsilon$ is small, depending only on $d$, then $\int_{Q\cap E}\abs{b-a}\ge\frac1{16}\abs Q$ for all $a\in\C$: this is clear if $\abs{a-\langle b\rangle_Q}\ge4$, and otherwise the integral of $\abs{b-a}$ over $Q$ is at least $\frac14\abs Q$ and the part over $Q\setminus E$ is small. By duality there is a function $\varphi$ with $\abs\varphi\le1$ that vanishes outside $Q\cap E$, with $\int\varphi=0$ and $\abs{\int b\varphi}\ge\frac1{16}\abs Q$. We take
\[
 f_i:=\varphi\,B_ie_1,\qquad f_j:=\one_{Q\cap E}B_je_1\ (j\ne i),\qquad g:=\one_{Q'\cap E}\,B_1^{-1}e_1\otimes\dots\otimes B_m^{-1}e_1 .
\]
Then $\Norm{f_j}_{L^{p_j}_{W_j}}\le C\abs Q^{1/p_j}$ and $\Norm g_{L^{(p^*)'}_{\mathbf W^{-1}}}\le C\abs Q^{1-1/p^*}$, with constants that depend also on $A$ and $\varepsilon$, and the product of these norms is at most $C\abs Q^{1+\frac\beta d}$. The function $\Pi_i(\vec f,g)$ is bounded and vanishes outside $Q\cup Q'$. Since $Q$ and $Q'$ have positive distance, the kernel representation gives
\[
 \int_{\R^d}b\,\Pi_i(\vec f,g)=\int_{Q'\cap E}\int_{(Q\cap E)^m}\big(b(x)-b(y_i)\big)K(x,y_1,\dots,y_m)\,\varphi(y_i)\ud y_1\cdots\ud y_m\ud x .
\]
If we replace $K$ by $\kappa$, then because of $\int\varphi=0$ the absolute value is $\abs\kappa\abs{Q'\cap E}\abs{Q\cap E}^{m-1}\abs{\int b\varphi}\ge c\abs\kappa\abs Q^{m+1}$, where $c$ does not depend on $A$. By \eqref{charreg} the error is at most
\[
 \omega(A)\abs\kappa\abs Q^{m-1}\int_{Q'}\int_Q\abs{b(x)-b(y)}\ud y\ud x\le C\,\omega(A)\log(eA)\,\abs\kappa\abs Q^{m+1} .
\]
We fix a large $A$ for which this is at most half of the main term. Since $\abs\kappa\abs Q^{m+1}\ge c\abs Q^{1+\frac\beta d}$, we get \eqref{hardylow} after division by the norms.
\end{proof}

The proof also shows that for all matrix weights in the class \eqref{charcl} and all $b\in\operatorname{BMO}(\R^d)$ the norm of the extension of $[T,b]_i$ from $L^{\vec p}_{\vec W}$ to $L^{p^*}_{\mathbf W}$, $p^*\ge1$, is comparable to $\Norm b_{\operatorname{BMO}}$.

\begin{remark}\label{rem:charh}
Let $m=1$, let $T$ be as in Theorem \ref{thm:charo}, and let $\mathbf X=\mathbf X''$ be a directional Banach function space over $\C^n$. With Theorem \ref{thm:charo} in place of Theorem \ref{thm:charw} we see in the same way that the maximal condition for $r_1=1$ and $s=\infty$ is equivalent to the estimate $\Norm{\Pi_1(f,g)}_{L^1(\R^d)}\le C\Norm f_{\mathbf X}\Norm g_{\mathbf X'}$ for all $f\in\mathbf X\cap L^\infty_c$ and $g\in\mathbf X'\cap L^\infty_c$, and also to this estimate with $H^1(\R^d)$ in place of $L^1(\R^d)$. If it holds, then every $h\in H^1(\R^d)$ is a sum $\sum_k\lambda_k\Pi_1(f^k,g^k)$ with such functions in the unit balls and $\sum_k\abs{\lambda_k}\le C\Norm h_{H^1(\R^d)}$. For the estimate in $H^1(\R^d)$ one uses Theorem \ref{thmcomm}(a). For the last claim let $P$ be as in the proof, and let $N(v):=\Norm{\one_Pv}_{\mathbf X}$ for $v\in\C^n$. If $f\in\mathbf X\cap L^\infty_c$, $\Norm f_{\mathbf X}\le1$ and $z:=\avint_Pf$, then \eqref{introJM} gives
\[
 N(z)=\sup_{\Norm g_{\mathbf X'}\le1}\int_P\abs{\pair{z,g}}\le\sup_{\Norm g_{\mathbf X'}\le1}\abs P\avint_P\avint_P\abs{\pair{f(y),g(x)}}\ud y\ud x\le C .
\]
By \eqref{satur} these vectors $z$ span $\C^n$, so $N$ is a norm. Moreover $\Norm{\one_Pv'}_{\mathbf X'}\le C\abs P$ if $\abs{\pair{v,v'}}\le N(v)$ for all $v$; to see this multiply $f$ by a scalar function with absolute value $1$ such that $\pair{f,v'}\ge0$, and use monotone convergence for general $f$. We choose $v,v'$ with this property and $N(v)=\pair{v,v'}=1$, and take $f=\varphi v$ and $g=\one_{Q'}v'$ with $E=P$. For decompositions of $H^1(\R^d)$ with multilinear Calder\'on--Zygmund operators and Banach function spaces of scalar functions see \cite{ZTZ}.
\end{remark}

\section*{Declarations}

\subsection*{Acknowledgments} Not applicable.

\subsection*{Research ethics} Not applicable.

\subsection*{Author contributions} This has been a joint collaboration in all senses.

\subsection*{Competing interests} The authors state no conflict of interest.

\subsection*{Research funding}
S. L. was supported by the ERC Synergy grant HALF 101224275.

\subsection*{Data availability}
Not applicable.

\subsection*{AI disclosure statement}
Anthropic's AI model Claude, version Opus 5.6, accompanied this project from the beginning. We set the goals, contributed some of the references, examined ideas and possible methods together with it, and decided what is included and how it is presented. Both the mathematics and the exposition grew out of these discussions and of many rounds of revision; in addition, the model was asked to test all steps critically and to compare the bibliography with other sources. Our own verification covers only parts of the manuscript so far. The responsibility for its correctness lies entirely with us.

\end{document}